%% file: stokes-pinch-off.tex
\documentclass[11pt]{article}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{graphicx}
\usepackage[margin=1.15in]{geometry}
\usepackage{microtype}
\usepackage[hidelinks,bookmarksdepth=2]{hyperref}
\hypersetup{pdftitle={Drop Formation for Viscous Threads},
            pdfauthor={Matei P. Coiculescu}}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\newtheorem*{geometrylemma}{Lemma (Surface identities)}
\theoremstyle{definition}

\theoremstyle{remark}

\newcommand{\R}{\mathbb R}

\title{Drop Formation for Viscous Threads}
\author{Matei P. Coiculescu}
\date{December 4, 2026}

\begin{document}
\maketitle

\begin{abstract}
We consider the evolution of a periodic axisymmetric viscous thread driven by
surface tension. We prove there exists an open set of slender initial profiles
for which pinch-off occurs in finite time. As \(t\) approaches the pinch-off
time \(T_*\), the minimum radius vanishes linearly and the rescaled
interface converges to the similarity profile of the viscous thread
equation on an axial scale of order \((T_*-t)^{\beta_0}\), where
\(\beta_0\) is approximately \(0.17487\). The interface converges smoothly
and remains positive away from the pinch point.
\end{abstract}

\setcounter{tocdepth}{1}
\tableofcontents

\section{Introduction}

Let \(L>0\) and \(\mathbb T_L=\mathbb R/L\mathbb Z\). For a positive
profile \(h=h(z,t)\) write
\[
 \Omega_h=\{(x_1,x_2,z)\in\mathbb R^2\times\mathbb T_L:
                    x_1^2+x_2^2<h(z,t)^2\},
 \qquad \Sigma_h=\partial\Omega_h.
\]
Let \(\eta>0\) be the viscosity and \(\gamma>0\) the surface tension.
Write \(u=u_r(r,z,t)e_r+u_z(r,z,t)e_z\), where
\(r=(x_1^2+x_2^2)^{1/2}\), \(e_r=(x_1,x_2,0)/r\) for \(r>0\), and
\(e_z=(0,0,1)\). The pressure \(p\) is also independent of the polar
angle. We study the inertialess model of Eggers and Fontelos
\cite[Eq.~(1)]{EggersFontelos2005}. The relevant regime is
\(\eta\gg(\rho\gamma\ell)^{1/2}\), where \(\rho\) is the density and
\(\ell\) is the reference length. With velocity scale \(\gamma/\eta\)
and time scale \(\eta\ell/\gamma\), both acceleration terms carry
the small coefficient \(\mathrm{Re}=\rho\gamma\ell/\eta^2\ll1\) relative
to viscous diffusion. Setting \(\mathrm{Re}=0\) leaves the balance
between viscous diffusion and the pressure gradient. In this model the interface evolves while
\((u,p)\) is determined at each time from its current shape. With zero
exterior stress, the equations are
\begin{equation}\label{eq:stokes}
 \begin{aligned}
 -\eta\Delta u+\nabla p&=0,\qquad \nabla\cdot u=0 &&\text{in }\Omega_h,\\
 \sigma n&=-\gamma\kappa_h n &&\text{on }\Sigma_h,\\
 \int_{\Omega_h}u_z\,dx&=0 .
 \end{aligned}
\end{equation}
Here \(\sigma=-pI+2\eta D(u)\) is the fluid stress, with
\(D(u)=(\nabla u+\nabla u^{\mathsf T})/2\). The traction \(\sigma n\)
is the force per unit area exerted across the interface with outward
unit normal \(n\). In \eqref{eq:stokes} it balances the capillary stress.
We use the sum of the principal curvatures as the mean
curvature \(\kappa_h=\operatorname{div}_{\Sigma_h}n\), so \(\kappa_h\)
is positive on a straight cylinder. For the graph above,
\begin{equation}\label{eq:curvature}
 \kappa_h=\frac{1}{h\sqrt{1+h_z^2}}
                  -\frac{h_{zz}}{(1+h_z^2)^{3/2}}.
\end{equation}
The interface moves with normal speed \(u\cdot n\), which gives the graph equation
\begin{equation}\label{eq:kinematic}
 \partial_t h=u_r(h(z,t),z,t)-h_z(z,t)u_z(h(z,t),z,t).
\end{equation}
Rotations and reflections in the \((x_1,x_2)\)-plane preserve the Stokes
equations. For a rotationally symmetric graph the Stokes solution in
our symmetry class is invariant under these transformations. Rotation
invariance gives axisymmetry, and reflection through a plane containing
the \(z\)-axis gives zero swirl. Since the resulting normal speed is
independent of the polar angle, both properties persist under the graph
evolution of Proposition~\ref{hier:lwp}.

For integers \(k\ge0\) and \(0<\alpha<1\), the little H\"older space
\(c^{k,\alpha}(\mathbb T_L)\) is the closure of \(C^\infty(\mathbb T_L)\)
in \(C^{k,\alpha}(\mathbb T_L)\). We also write \(c^{k+\alpha}=c^{k,\alpha}\).
The little H\"older spaces allow smooth approximation in the full H\"older norm.
In the linearized graph equation this approximation gives continuity
at the initial time in \(c^{3,\alpha}\) and continuity of the time
derivative in \(c^{2,\alpha}\) (Lemma~\ref{evo:cmr}).

A solution of \eqref{eq:stokes} and \eqref{eq:kinematic} with initial
profile \(h_0\) is a quadruple \((h,u_r,u_z,p)\) that satisfies both
equations pointwise, with \(h>0\) and \(h(\cdot,0)=h_0\).
At each time the fields are periodic in \(z\),
and in Cartesian coordinates we require
\[
 u\in C^2(\Omega_h)\cap C^1(\overline{\Omega_h}),\qquad
 p\in C^1(\Omega_h)\cap C^0(\overline{\Omega_h}).
\]
On the time interval \(I=[0,t_b)\) we also require
\(h\in C(I;c^{3,\alpha}(\mathbb T_L))\cap C^1(I;c^{2,\alpha}(\mathbb T_L))\).
At a fixed positive \(h\in c^{3,\alpha}\), Lemma~\ref{evo:augmented}
gives a unique pair \((u,p)\) solving the weak formulation of the Stokes
equations in \(H^1(\Omega_h)\times L^2(\Omega_h)\) and in the stated
symmetry class. The condition \(\int_{\Omega_h}u_z\,dx=0\) simply
removes the freedom to add a constant to \(u_z\). Prescribing \(\sigma n\)
fixes the additive constant in \(p\). The boundary is \(C^{3,\alpha}\) and its
prescribed stress vector \(-\gamma\kappa_h n\) is \(C^{1,\alpha}\).
Lemma~\ref{an:stokes} therefore gives \((u,p)\in
C^{2,\alpha}(\overline{\Omega_h})\times C^{1,\alpha}(\overline{\Omega_h})\).
Every classical pair \((u,p)\) satisfies the same weak identity by
integration by parts, so uniqueness holds in the classical class above.

\paragraph{Related work.}
Rayleigh's linear analysis identifies the long waves that destabilize
a viscous cylinder \cite{Rayleigh1892}. Eggers and Villermaux survey
capillary instability and viscous breakup \cite[\S\S 3.2, 4.2]{EggersVillermaux2008}.
The nonlinear problem asks
whether the minimum radius reaches zero in finite time and what shape
the neck approaches on its shrinking spatial scale. Papageorgiou
derived a one-dimensional model from the Stokes equations by a
slender-thread expansion and found a similarity solution in which the
radius and the axial length shrink at different rates \cite{Papageorgiou}.
He also obtained the Stokes similarity laws by an asymptotic expansion
of the full equations near pinch-off \cite{PapageorgiouJFM1995}.
Brenner, Lister and Stone computed further similarity branches for the
inertialess model \cite[\S V]{BrennerListerStone1996}. Eggers used
volume labels to calculate the linearized spectrum and identify the
stable branch \cite[\S\S II, IV, V]{Eggers2012}. See also
\cite[Chapter~7]{EggersFontelos}.
Pozrikidis simulated the full Stokes equations for axisymmetric
periodic threads and found agreement with the similarity profile
in the vacuum case \cite{Pozrikidis1999}.

Peschka, M\"unch and Niethammer proved finite-time breakup for a class
of data in the reduced inertialess model \cite[Theorem~4.8]{PeschkaMuenchNiethammer2010}.
Their argument revisits Renardy's finite-time analysis
\cite{Renardy2001,Renardy2007} and allows decreasing transformed data
with a power-law lower bound on the decrease from the maximum.
Renardy proved self-similar
asymptotics under an a priori assumption on the axial tension
\cite{Renardy2005}. Here the period \(L\) constrains the axial tension
\(\mathcal T\) of \eqref{red:tension} through the identity
\eqref{red:period}. Theorem~\ref{thm:main} proves
that the three-dimensional free boundary approaches the stable profile
for an open set of initial data. The estimates must control the
difference between the Stokes evolution and the reduced equation while
the neck shrinks.

The mathematical theory of capillary Stokes flow includes short-time
existence near smooth, strictly star-shaped drops and stability near a ball
\cite[\S\S 6--7]{GuentherProkert1997}, global relaxation for
three-dimensional drops close to a sphere \cite{FriedmanReitich2002},
and well-posedness and smoothing for a planar fluid of infinite depth
\cite[Theorem~1.1]{MatiocProkert2023}. G\"unther and Prokert also
justified a thin-film limit in a thin-layer geometry
\cite{GuentherProkert2008}. The geometry and the exterior stress both
matter for pinch-off. For an isolated axisymmetric Stokes drop with
zero exterior stress, the integrated fluid stress cancels the
surface-tension contribution at each cross-section. Eggers and Fontelos
use this zero-tension balance to rule out pinch-off for the isolated drop
\cite{EggersFontelos2005}. With a viscous exterior, Lister and Stone's
scaling analysis and simulations give a two-fluid regime in
which both neck scales decrease linearly \cite{ListerStone1998}.
For viscous liquid bridges, McKinley and Tripathi used linear thinning
to extract viscosity from capillary breakup measurements
\cite{McKinleyTripathi2000}. Corpart, Herrada, Deblais and Bonn used
experiments and numerical simulations to study how a viscous capillary
bridge approaches similarity \cite{CorpartEtAl2025}.

\subsection{The result}

For \(2<\delta<3\), let \(f_\delta\) be the even function on \(\R\) with
values in \([1,\infty)\) determined by
\[
 |y|=(f_\delta(y)-1)^{1/2}(f_\delta(y)+2\delta-1)^{(2\delta-1)/2}.
\]
Let \(\delta_0\) be the solution of
\begin{equation}\label{eq:consistency}
 \frac{\displaystyle\int_{\R} f_{\delta_0}(y)^{-3}\,dy}
      {\displaystyle\int_{\R} f_{\delta_0}(y)^{-4}\,dy}
      =\frac{2\delta_0-1}{2(\delta_0-1)} .
\end{equation}
Proposition~\ref{sim:root} proves existence and uniqueness of \(\delta_0\).
For numerical illustration, evaluating the recurrence in its proof
by computer-assisted exact rational arithmetic gives
\begin{equation}\label{eq:delta-interval}
 2.1748717006384<\delta_0<2.1748717006661 .
\end{equation}
The proof uses the coarser bounds of Proposition~\ref{sim:root}.
Figure~\ref{fig:volume-profile} shows \(f_{\delta_0}\), the
self-similar radius profile in the rescaled volume coordinate \(y\)
with minimum one. Theorem~\ref{thm:main} shows that the rescaled radius
\(h\) of a solution of \eqref{eq:stokes} and \eqref{eq:kinematic}
converges to the Eulerian profile \(\Phi\).

\begin{figure}[!t]
 \centering
 \includegraphics[width=.75\linewidth]{figures/volume-profile.pdf}
 \caption{The radius profile \(f_{\delta_0}\) in rescaled volume
 coordinates, evaluated at the midpoint of the computer-assisted
 rational interval \eqref{eq:delta-interval} for \(\delta_0\).}
 \label{fig:volume-profile}
\end{figure}

\begin{samepage}
The exponent \(\delta_0\) governs the shrinking scale in the volume
coordinate \(s\) with \(ds=h^2\,dz\). Since \(h\) shrinks linearly
in time, the corresponding scale in \(z\) has exponent
\(\beta_0=\delta_0-2\). Write \(v_\eta=\gamma/\eta\) for the capillary
speed and \(\chi_m=1/(12(\delta_0-1))\) for the limiting ratio of the
minimum radius to \(v_\eta(T_*-t)\).\par
\end{samepage}
The self-similar pinch-off profile \(\Phi\) in Eulerian coordinates is
defined by
\begin{equation}\label{eq:eulerian-profile}
 \Phi(\xi(y))=\chi_m f_{\delta_0}(y),\qquad
 \xi(y)=\chi_m^{-2}\int_0^y f_{\delta_0}(y')^{-2}\,dy'.
\end{equation}
The coordinate \(\xi\) is increasing and maps the whole line onto
itself, since \(f_{\delta_0}(y)\sim |y|^{1/\delta_0}\) at infinity and
\(\delta_0>2\).

\begin{theorem}\label{thm:main}
Fix \(L,\eta,\gamma>0\). For each \(s\geq12\), there exists a nonempty
open set \(\mathcal U\) of positive profiles in \(H^s(\mathbb T_L)\)
with the following properties. For every \(h_0\in\mathcal U\), there
exists \(T_*<\infty\) such that, for every \(0<\alpha<1\), the problem
\eqref{eq:stokes}--\eqref{eq:kinematic} has a solution
\((h,u_r,u_z,p)\) with initial datum \(h_0\), positive \(h\), and
\[
 h\in C([0,T_*);c^{3,\alpha}(\mathbb T_L))
    \cap C^1([0,T_*);c^{2,\alpha}(\mathbb T_L))
    \cap C^\infty((0,T_*)\times\mathbb T_L).
\]
The solution is unique in the indicated time
continuity and differentiability class, and \(T_*\) is its maximal
positive existence time for each \(\alpha\).

As \(t\uparrow T_*\),
\[
 \min h(\cdot,t)=\chi_m v_\eta(T_*-t)(1+o(1)).
\]
There exist \(z_*\in\mathbb T_L\) and \(\lambda>0\) such that, for each
\(K>0\),
\[
 \sup_{|\xi|\leq K}
 \left|
 \frac{h(z_*+\lambda(T_*-t)^{\beta_0}\xi,t)}{v_\eta(T_*-t)}
                  -\Phi(\xi)
 \right|\longrightarrow 0 .
\]
On \(\mathbb T_L\setminus\{z_*\}\) the profiles converge in
\(C^\infty_{\mathrm{loc}}\) to a strictly positive limit.
\end{theorem}

\input{profile-comparison}

\paragraph{Outline of the proof.}
We change from \(z\) to a coordinate \(s\) transported by the
cross-sectional mean of \(u_z\). The volume between two labels is
\(\pi\) times their difference. At each fixed label the radius \(H(s,t)\)
satisfies the ordinary differential equation \eqref{red:radius}.
The radii are coupled through the axial tension \(\mathcal T(t)\),
which is determined by requiring that the period
\(L=\int_0^S H^{-2}\,ds\) stay fixed, where \(S\) is the period in \(s\).
With the residual \(E\) in \eqref{red:error} set to zero,
\eqref{red:radius} and \eqref{red:period} give
Papageorgiou's slender-thread law \cite{Papageorgiou}. We linearize
the coupled radius equation and tension constraint in similarity
variables about \(f_{\delta_0}\). Solving the linearized profile
equation and substituting into the constraint gives a time integral
equation for the tension perturbation with kernel \eqref{sim:kernel}.
The weighted \(L^1\) norm of this kernel is less than one
(Lemma~\ref{sim:gain-analytic}), so the perturbation of the profile
induced by a tension error feeds back a smaller tension error.

The residual \(E\) accounts for the full three-dimensional stress
and curvature. Estimating its derivatives requires control of
derivatives of \(h\) above order four. We obtain these bounds at an
arbitrary point \((z_0,t_0)\) by following the trajectory \(Z(t)\) of
the cross-sectional mean of \(u_z\) through that point. Write
\(h_0=h(z_0,t_0)\). In units with \(v_\eta=1\), the spacetime domain
in \eqref{red:window} is
\[
 \max(0,t_0-h_0)\le t\le t_0,\qquad |z-Z(t)|\le Mh_0 .
\]
Over an axial distance of order \(h_0\), a slender thread has nearly
constant radius. A cylinder with the radius at \(Z(t)\) and the same
tension provides a comparison flow whose linearized graph equation
can be solved by Fourier transform. Its large-frequency symbol gives
first-order smoothing. Thus a time interval of length \(h_0\) allows
the evolution to recover a derivative at the spatial scale \(h_0\).
The logarithmic factor \(M\) gives room to bound the errors from
localizing the comparison. If the interval reaches time zero, the
initial data supply the higher derivative bounds there. Since the
estimate of Theorem~\ref{win:statement} holds at every terminal point,
it controls derivatives throughout the evolving thread.

This derivative estimate assumes bounds on the size and spatial
H\"older seminorm of the fourth derivative. We therefore bootstrap
these bounds. In volume coordinates set \(a_4=h^3\partial_z^4h\).
For distinct labels let \(\Delta s=\operatorname{dist}_{\mathbb T_S}(s_1,s_2)\)
be their distance on the volume circle of period \(S\). We take the
H\"older exponent \(\alpha_*=1/2\) and set \(\kappa=4+\alpha_*\).
The exponent \(\omega=3-\delta_0\) gives the radius dependence of the slope
bound \(O(\varepsilon H^\omega)\), where \(\varepsilon\) measures the
initial slenderness. In \eqref{hier:natural} we bound the weighted H\"older
quotient
\[
 \frac{|a_4(s_1)-a_4(s_2)|}
 {\varepsilon^\kappa\overline H^{\,4\omega-\delta_0\alpha_*}
     (\Delta s)^{\alpha_*}},\qquad
 \overline H=\tfrac12\bigl(H(s_1)+H(s_2)\bigr),
\]
by a bootstrap. Suppose the quotient reaches its provisional upper
bound for the first time. The pointwise and evolution estimates exclude
pairs separated by many local radii at that time
(Lemma~\ref{far:lemma}). For the remaining pairs, rescaling along a
sequence of increasingly slender threads gives \eqref{far:rate} for
the normalized increment. Its spatial part is the Fourier multiplier
obtained by linearizing at the comparison cylinder. Lemma~\ref{famp:propagator}
bounds the corresponding solution operator in \(L^\infty\), uniformly
in the elapsed time. The scalar term \(c(\tau)V\), with \(c\le-1\),
supplies exponential damping. When the rescaled interval reaches
initial time, the increment starts at zero in the limit. Otherwise
the interval is long enough that damping reduces its final size
strictly below the assumed bound. This excludes a first equality and
closes the fourth derivative estimate. The bootstrap in
Section~\ref{asm:bootstrap} then yields convergence near a fixed
pinch point and smooth convergence away from it.

\paragraph{Acknowledgments.}
The author acknowledges support at New York University through a Junior
Fellowship of the Simons Society of Fellows. Simons Foundation
International funds the fellowship, and the Simons Foundation administers it.

\paragraph{Lean formalization.}
The Lean formalization of Theorem~\ref{thm:main} and the reference version
of the manuscript used for formalization are available in the public
repository.\newline
\url{https://github.com/mcoiculescu/DropFormation-Public}

\paragraph{AI disclosure.}
Claude Opus 5.5 found the first proof, which was substantially longer and
relied on interval arithmetic. The author used Astra 6.2 together with
his own mathematical ideas to shorten the manuscript to its present
length and remove the proof's dependence on interval arithmetic. The
author used Antigravity and Sol 6.2 to formalize the proof in Lean.

\input{reduction}
\input{similarity}
\input{stokes-estimates}
\input{proof-forcing}
\input{proof-evolution}
\input{proof-bootstrap}
\appendix
\input{proof-analytic-inputs}
\input{proof-elliptic}
\input{proof-window}
\input{proof-famp}
\input{proof-far}
\input{proof-hierarchy}
\input{proof-bootstrap-support}
\input{proof-exterior}

\input{references}
\end{document}

%% file: profile-comparison.tex
\paragraph{Comparison with a viscous-thread experiment.}
Figure~\ref{fig:eulerian-comparison} compares the computed profile
\(\Phi\) with a glycerin--water thread thinning in air below a nozzle
\cite[Figs.~4(a), 5(a) and 6]{RothertRichterRehberg2001}.
The experimental markers come from a frame \(3.83\,\mathrm{ms}\)
before pinch-off, in the symmetric, viscosity-dominated stage.
We estimate the neck position and radius by fitting a parabola to
the seven markers nearest the minimum. With
these values fixed, we fit one axial dilation, as allowed by
\(\lambda\) in Theorem~\ref{thm:main}. The root-mean-square difference
over the plotted markers is about \(0.62\,\mu\mathrm m\).

\begin{figure}[!htbp]
 \centering
 \includegraphics[width=\linewidth]{figures/eulerian-comparison.pdf}
 \caption{(a) The numerically evaluated Eulerian profile \(\Phi\).
 (b) The fitted curve and the 27 experimental markers extracted from
 Fig.~5(a) of \cite{RothertRichterRehberg2001}. The fitted curve is
 \(h_{\min}\Phi((z-z_c)/b)/\Phi(0)\), with \(z_c\) and \(h_{\min}\)
 estimated at the experimental neck and \(b\) fitted to the markers.}
 \label{fig:eulerian-comparison}
\end{figure}

Figure~\ref{fig:dimensionless-overlay} plots the numerical profile
from Figure~\ref{fig:eulerian-comparison}(a) divided by \(\Phi(0)\).
On the same axes we plot the experimental markers at
\(\xi=(z-z_c)/b\) and \(h/h_{\min}\), using the fitted values
from panel (b). The two overlays thus represent the same fit in
dimensional and dimensionless coordinates.

\begin{figure}[!htbp]
 \centering
 \includegraphics[width=.77\linewidth]{figures/dimensionless-overlay.pdf}
 \caption{The numerically evaluated curve \(\Phi(\xi)/\Phi(0)\) and
 the 27 experimental markers in coordinates
 \(((z-z_c)/b,h/h_{\min})\), with the fit from
 Figure~\ref{fig:eulerian-comparison}(b).}
 \label{fig:dimensionless-overlay}
\end{figure}

\begin{samepage}
The theorem gives linear thinning with coefficient \(\chi_m\simeq
0.07093\) in units of \(\gamma/\eta\). With the reported
\(\eta=99\,\mathrm{mPa\,s}\) and \(\gamma=64.6\,\mathrm{mN/m}\), this
is \(46.28\,\mathrm{mm/s}\), compared with the measured
\(45.3\,\mathrm{mm/s}\), or \(0.06942\) in dimensionless units.
The authors took \(\beta=0.175\) as a theoretical input to their
collapse analysis, consistent with \(\beta_0\simeq0.17487\).
Their nozzle experiment includes
gravity and shows a later transition to asymmetric thinning as inertia
becomes significant. We compare the earlier, viscosity-dominated
stage with Theorem~\ref{thm:main}, which takes inertia to be zero in
an axially periodic geometry.\par
\end{samepage}

%% file: reduction.tex
\section{Volume labels and axial tension}
\label{red:section}

\begin{geometrylemma}
At a fixed time, write \(w=(1+h_z^2)^{1/2}\) and parametrize
\(\Sigma_h\) by
\[
 X(\theta,z)=(h(z,t)\cos\theta,h(z,t)\sin\theta,z),
 \qquad 0\le\theta<2\pi .
\]
Here \(\theta\) is the polar angle. The outward unit normal and the
surface area in these coordinates are
\begin{equation}\label{red:geometry}
 n=\frac{e_r-h_ze_z}{w},\qquad dS=hw\,d\theta\,dz .
\end{equation}
Write \(n_z=n\cdot e_z\). For a solution of
\eqref{eq:stokes}--\eqref{eq:kinematic},
\begin{equation}\label{red:surface}
 u\cdot n=\frac{h_t}{w},\qquad
 (\sigma n)\cdot e_z=-\gamma\kappa_h n_z,\qquad
 hw\kappa_h n_z=-\partial_z(h/w),
\end{equation}
\end{geometrylemma}

\begin{proof}
The tangents \(X_\theta=h(-\sin\theta,\cos\theta,0)\) and
\(X_z=h_z e_r+e_z\) have cross product \(h(e_r-h_z e_z)\),
which points outward because its radial component is positive.
Its length is \(hw\). Thus \(hw\,d\theta\,dz\) is the area
Jacobian times the coordinate measure in angle and height.
Taking the scalar product of \eqref{red:geometry} with \(u\)
and applying \eqref{eq:kinematic} gives the first identity in
\eqref{red:surface}. The second is the \(e_z\)-component of the
boundary condition in \eqref{eq:stokes}. Finally \eqref{eq:curvature}
gives \(hh_z\kappa_h=h_z/w-hh_zh_{zz}/w^3=\partial_z(h/w)\).
Since \(n_z=-h_z/w\), this yields the last identity in \eqref{red:surface}.
\end{proof}

The intersection of the liquid with the plane at height \(z\) is
identified with \(D(z,t)=\{x'\in\mathbb R^2: |x'|<h(z,t)\}\).
The volume flux is \(Q=\int_{D(z,t)}u_z\,dx'\) and the mean vertical
velocity is \(\bar v=Q/(\pi h^2)\). Define the normalized axial tension by
\begin{equation}\label{red:tension}
 \mathcal T(z,t)=\frac{1}{\pi}\int_{D(z,t)}\sigma_{zz}\,dx'
                 +2\gamma h/w,\qquad
 \sigma_{zz}=e_z\cdot\sigma e_z=-p+2\eta\partial_z u_z .
\end{equation}
The first term is the integrated vertical normal stress on the
plane divided by \(\pi\). The term \(2\gamma h/w\) comes from the
circle of length \(2\pi h\), since the unit tangent in the direction
of increasing height is \(X_z/w\) and its vertical component is \(1/w\).
This is the sectional balance in Eggers and Fontelos
\cite[Eqs.~(2)--(5)]{EggersFontelos2005}, with the constant of
integration retained for the periodic thread.

To obtain the leading slender-thread law, take \(u_z\simeq\bar v(z,t)\)
across each disk and retain the leading terms at small slope and
small \(hh_{zz}\). Incompressibility in \eqref{eq:stokes} then gives
\(r^{-1}\partial_r(ru_r)\simeq-\partial_z\bar v\), so regularity at
the axis gives \(u_r\simeq-r\partial_z\bar v/2\). With
\(n\simeq e_r\) and \(\kappa_h\simeq h^{-1}\), the normal boundary
condition in \eqref{eq:stokes} gives
\(\sigma_{rr}=-p+2\eta\partial_r u_r\simeq-\gamma/h\), hence
\(p\simeq\gamma/h-\eta\partial_z\bar v\). Substituting into
\eqref{red:tension} with \(w\simeq1\) gives
\(\mathcal T\simeq\gamma h+3\eta h^2\partial_z\bar v\). This is the
leading tension law of Papageorgiou \cite{Papageorgiou}. Compare
\cite[Eqs.~(5)--(7)]{EggersFontelos2005} for the corresponding
pressure approximation for an isolated drop. For the exact fields set
\begin{equation}\label{red:error}
 E=\mathcal T-\gamma h-3\eta h^2\partial_z\bar v .
\end{equation}

\begin{proposition}\label{red:exact}
Consider a positive classical solution of \eqref{eq:stokes}--\eqref{eq:kinematic}
on a time interval, with \(h\) jointly \(C^1\) and
\(h(\cdot,t)\in C^2\). Then
\begin{equation}\label{red:conservation}
 \partial_z\mathcal T=0,\qquad
 \partial_t(h^2)+\partial_z(h^2\bar v)=0 .
\end{equation}
Lift the periodic fields from \(\mathbb T_L\) to \(\mathbb R\).
For a reference point \((z_0,t_0)\), there is a unique solution of
\begin{equation}\label{red:label}
 s_z=h^2,\qquad s_t+\bar v s_z=0,\qquad s(z_0,t_0)=0 .
\end{equation}
Differences in \(s\) measure volume divided by \(\pi\), and \(s\)
is constant along trajectories \(z'=\bar v(z,t)\) of the mean
vertical velocity. Each \(s(\cdot,t)\) is an increasing bijection
\(\mathbb R\to\mathbb R\), with \(s(z+L,t)=s(z,t)+S\), where
\(S=\int_0^L h^2\,dz\) is constant in time.
Write \(z=z(s,t)\) for the inverse, \(H=h\circ z\) and
\(\widehat E=E\circ z\). Then
\begin{align}
 \partial_t H &=\frac{\gamma}{6\eta}\label{red:radius}
   \left(1-\frac{\mathcal T-\widehat E}{\gamma H}\right),\\
 L &= \int_0^S H^{-2}\,ds, &
 \mathcal T &= \frac{\displaystyle\gamma\int_0^S H^{-3}\,ds+
                     \int_0^S\widehat E H^{-4}\,ds}
              {\displaystyle\int_0^S H^{-4}\,ds}.
 \label{red:period}
\end{align}
\end{proposition}

\begin{proof}
Fix \(a<b\) on the lift and integrate \(\nabla\cdot u=0\) from
\eqref{eq:stokes} over the liquid between the planes \(z=a\) and
\(z=b\). The flux through the two disks is \(Q(b,t)-Q(a,t)\).
By \eqref{red:geometry} and \eqref{red:surface}, the flux through
the lateral surface is \(2\pi\int_a^b hh_t\,dz\).
Thus \(Q_z=-2\pi hh_t\), giving the second identity in
\eqref{red:conservation}. Its integral over a period gives \(S_t=0\).

For the first identity in \eqref{red:conservation}, symmetry of
\(\sigma\) and \eqref{eq:stokes} give
\(\nabla\cdot(\sigma e_z)=e_z\cdot(-\nabla p+
\eta\Delta u+\eta\nabla(\nabla\cdot u))=0\).
The end fluxes of \(\sigma e_z\) are the signed integrals of
\(\sigma_{zz}\) on \(D(a,t)\) and \(D(b,t)\).
By \eqref{red:surface}, its lateral flux is
\(2\pi\gamma[h/w]_a^b\). The divergence theorem therefore gives
\(\mathcal T(b,t)-\mathcal T(a,t)=0\) by \eqref{red:tension}.

The classical solution class requires only continuous boundary values
of \(\sigma\). To apply the divergence theorem with interior
derivatives, first integrate on the slab of radius \((1-\epsilon)h\).
The normals and area elements of its lateral surface converge by
\eqref{red:geometry}, and the continuous boundary values allow passage
to the limit in the fluxes through the surface and the end disks.

The zero mean of \(Q\) from \eqref{eq:stokes} determines its
constant of integration from \(Q_z=-2\pi hh_t\), so \(Q\) is jointly
continuous. To solve \eqref{red:label}, integrate \(s_z=h^2\) from \(z_0\).
The second identity in \eqref{red:conservation} gives
\(s_t=-Q/\pi\) when the function of time in this primitive has
derivative \(-Q(z_0,t)/\pi\). The normalization at \((z_0,t_0)\) then gives
\[
 s(z,t)=\int_{z_0}^z h(\xi,t)^2\,d\xi
             -\frac1\pi\int_{t_0}^t Q(z_0,t')\,dt'.
\]
Conversely, the two derivatives in \eqref{red:label} and the
normalization determine this solution uniquely. The periodicity
and positivity of \(h\) give the stated period shift and bijection.
Differentiating the inverse gives \(z_s=H^{-2}\) and
\(z_t=\bar v\circ z\). By \eqref{red:conservation},
\[
 H_t=(h_t+\bar v h_z)\circ z
       =-\tfrac12 H(\partial_z\bar v)\circ z .
\]
Substituting \eqref{red:error} gives the radius equation. Integrating
\(z_s=H^{-2}\) gives the period formula. Finally use \(ds=h^2\,dz\)
and integrate \((\mathcal T-\gamma h-E)h^{-2}=3\eta\partial_z\bar v\)
over a period to obtain \eqref{red:period}.
\end{proof}

Integrating \eqref{red:surface} with \eqref{red:geometry} over a period
gives
\begin{equation}\label{red:resultant}
 \int_{\Sigma_h}(-\gamma\kappa_h n)\cdot e_z\,dS
   =2\pi\gamma [h/w]_0^L=0 .
\end{equation}
In the augmented problem \eqref{evo:aug} the capillary data are
\(f=d=c=0\) and \(b=-\gamma\kappa_h n\).
Testing \eqref{evo:weak-traction} with \(e_z\) gives
\(\ell|\Omega_h|=-\int_{\Sigma_h} b\cdot e_z\,dS\), hence
\(\ell=0\) by \eqref{red:resultant}.

%% file: similarity.tex
\section{The profile selected by the tension}\label{sim:profile}

Use scalar time $\widehat t=\gamma t/(6\eta)$ and divide $\mathcal T,E$ by
$\gamma$. At fixed volume label \eqref{red:period} reads
\begin{equation}\label{sim:reduced}
 H_{\widehat t}=1-(\mathcal T-E)/H,\qquad
 \mathcal T=\frac{\int (H+E)H^{-4}\,ds}{\int H^{-4}\,ds}.
\end{equation}
At a nondegenerate minimum $s_c$ put $m=H(s_c)$, $E_c=E(s_c)$,
$x=H/m$, $q_b=(\mathcal T-E_c)/m$ and $d\sigma=d\widehat t/m$.
Since $H_s(s_c)=0$, substitution gives
\begin{equation}\label{sim:normalizedlaw}
 (\log m)_\sigma=1-q_b,\qquad
 x_\sigma|_s=u_{q_b}(x)+(E-E_c)/(mx),\qquad u_q=(q-1)x+1-q/x .
\end{equation}
For constant $q>1$ and $E=0$, the coordinate
$Z_q(x)=\sqrt{x-1}(x+c)^{c/2}$, $c=q/(q-1)$,
conjugates the particle law to dilation, since
$Z_q'u_q=\delta(q-1)Z_q$, where $\delta=(1+c)/2$.
Thus $f_\delta(y)=Z_q^{-1}(|y|)$ is stationary in the dilating coordinate.
On this profile \eqref{sim:reduced} requires
\begin{equation}\label{sim:consistency}
 q=J_3/J_4,\qquad J_k=\int_0^\infty f_\delta^{-k}\,dy .
\end{equation}

\begin{proposition}\label{sim:root}
Equation \eqref{sim:consistency} has exactly one solution with finite
moments. It satisfies \(1.42554<q_\infty<1.4257\).
\end{proposition}

\begin{proof}
Since $Z_q(x)\sim x^\delta$, both moments exist precisely for $\delta<3$, equivalently
$q>5/4$, and integration by parts gives $J_k=k\int_1^\infty Z_q(x)x^{-k-1}dx$.
Thus $J_3/J_4$ is $3/4$ times the mean of $x$ under the density proportional
to $Z_qx^{-5}$. Increasing $q$ tilts this measure by a strictly decreasing
function $g$, since $\partial_q\partial_x\log Z_q=c'(q)x/(2(x+c)^2)<0$.
The tilt lowers the mean by the sign of the covariance
$\frac12\mathbb E[(x-y)(g(x)-g(y))]$ for independent samples.
The ratio is continuous by local dominated convergence.

For its signs at the stated $q$ endpoints set $w=c/(1+c)$.
Substitution $r=1-1/x$ in $J_k$ gives the weight
$r^{1/2}(1-r)^{k-1-\delta}(1-wr)^{\delta-1/2}$ with prefactor
$k(1+c)^{c/2}$. Expand the last factor by the uniformly convergent
binomial series. The beta recurrence $B(a,b+1)=bB(a,b)/(a+b)$ gives
$J_3-qJ_4$ the sign of $\sum_{n\ge0}(n+\ell)u_n$, where
\[
 \ell=\tfrac92-\delta-\tfrac43(3-\delta)q,\quad u_0=1,\quad
 \frac{u_{n+1}}{u_n}=
 \frac{w(n+\tfrac12-\delta)(n+\tfrac32)}
 {(n+1)(n+\tfrac{11}2-\delta)}.
\]
Here $2<\delta<5/2$ and $\ell>0$. For $n\ge2$ the terms are positive
and their ratio is less than $w$, since $n+1/2-\delta<n$,
$n(n+1+\ell)\le(n+1)(n+\ell)$ and $3/2<11/2-\delta$.
Set \(S_{12}=\sum_{n<12}(n+\ell)u_n\) and
\(B_{12}=(12+\ell)u_{12}/(1-w)\). The sum is between
\(S_{12}\) and \(S_{12}+B_{12}\). At \(q=71277/50000\),
the recurrence gives \(10^6 S_{12}>9\). At \(q=14257/10000\)
it gives \(10^5 S_{12}<-12\) and \(10^5 B_{12}<5\).
These comparisons are finite rational inequalities from the
displayed recurrence. The opposite signs give existence,
and monotonicity gives uniqueness.
\end{proof}

Write $Z=Z_{q_\infty}$, $f=f_{\delta_0}$, $c=2\delta_0-1$,
$\chi=q_\infty-1$ and $\gamma_0=\delta_0\chi=q_\infty-1/2$.
Then $\beta_0=\delta_0-2$, $\chi_m=\chi/6$ and
$\gamma_0y f'=u_{q_\infty}(f)$. Since $f=1+r^2$ for $r$ the inverse
of $r\mapsto r(1+c+r^2)^{c/2}$, $f$ is even and analytic with
$f''(0)=2(1+c)^{-c}$.

On a fixed closed neck $\mathcal Z$ assume $H>0$ is $C^1_{\widehat t}C^4_s$,
with a unique nondegenerate minimum $s_c$ in its interior and $H_s\ne0$
elsewhere on the arc. Set $\Lambda=\operatorname{sgn}(s-s_c)Z(x)$,
$l^2=mf''(0)/H_{ss}(s_c)$, $l>0$, and $D_\sigma=\Lambda(\sigma,\mathcal Z)$.
On the time interval in question assume the inverse satisfies
\begin{equation}\label{sim:slope}
 \mathcal S=(s(\sigma,\Lambda)-s_c)/l,\qquad
 0<a_1\le\mathcal S_\Lambda\le A_1\quad(\Lambda\in D_\sigma).
\end{equation}
In fact $s_c$ is $C^1$ by nondegeneracy. Taylor's integral formula
factors $x-1$ as $(s-s_c)^2$ times a positive function with continuous
mixed time and space derivative near $s_c$. Hence the signed root has
a local inverse there, with $s(\sigma,0)=s_c$ and $s_\Lambda(\sigma,0)=l$.
Away from $s_c$ regular inversion applies, also across the two endpoints.

Put $p=q_b-q_\infty$ and $b=(\delta_0-1)(f-1)/(f+c)$.
Since $\Lambda f'=(f-1)(f+c)/(\delta_0 f)$, dividing
\eqref{sim:normalizedlaw} by $f'$ gives $\Lambda_\sigma|_s=V+\widetilde W$, with
\[
 V=\gamma_0\Lambda+p\Lambda(1+b),\qquad
 \widetilde W=(E-E_c)/(mff').
\]
The height equation gives $E=H(H_{\widehat t}-1)+\mathcal T$, so the quotient
extends differentiably across the simple zero of $f'$.
Let $M_0,M_1$ be the value and first derivative of
$\widetilde W\mathcal S_\Lambda$ at zero and put
$\mathcal W=\widetilde W\mathcal S_\Lambda-M_0-M_1\mathcal S$.
The inverse label satisfies $s_\sigma=-(V+\widetilde W)s_\Lambda$.
Evaluation and differentiation at zero give
$s_{c,\sigma}=-lM_0$ and $(\log l)_\sigma=-(\gamma_0+p+M_1)$.
Substituting $s=s_c+l\mathcal S$ yields
\begin{equation}\label{sim:inverse}
 \mathcal S_\sigma+V\mathcal S_\Lambda=(\gamma_0+p)\mathcal S-\mathcal W .
\end{equation}

\section{Scalar stability in the signed coordinate}\label{sim:stability}

With $\psi=f^{-3}-q_\infty f^{-4}$,
$j=\int_{\mathbb R} f^{-4}$ and
$\mathfrak E=m^3\int(E-E_c)H^{-4}\,ds$, the period constraint gives
\begin{equation}\label{sim:tension}
 p=\frac{\int (x^{-3}-q_\infty x^{-4})\,ds+\mathfrak E}{\int x^{-4}\,ds}.
\end{equation}
Its linear response to the chart displacement has kernel
\begin{equation}\label{sim:kernel}
 k(v)=j^{-1}\int_{\mathbb R}\Lambda\psi'(\Lambda)b(e^{-\gamma_0 v}\Lambda)\,d\Lambda .
\end{equation}

\begin{lemma}\label{sim:gain-analytic}
For some \(0<\mu\le1/100\) the response satisfies
\(\mathcal K_\mu:=\int_0^\infty e^{\mu v}|k(v)|\,dv<1\).
\end{lemma}
\begin{proof}
By \eqref{sim:consistency} and integration by parts,
\(\Lambda\psi'\,d\Lambda\) has zero mass. Its density in \(x=f\) on
the positive branch is \((4q_\infty-3x)Z(x)x^{-5}\). Subtracting
\(b(e^{-\gamma_0v}Z(4q_\infty/3))\) in \eqref{sim:kernel} gives
\(k\le0\) since \(b\) increases in \(|\Lambda|\).
Use the probability density \(P\propto Zx^{-5}\) from the selection
proof. Its mean is \(t=4q_\infty/3\), and \(j=8\int Zx^{-5}\,dx\).
Consequently \(\mathcal K_0=\tfrac34\operatorname{Cov}(x,w)\), where
\(w(x)=\int_0^\infty b(e^{-\gamma_0v}Z(x))\,dv\).
Changing variable to \(f(e^{-\gamma_0v}Z(x))\), whose speed is
\(-\chi(x-1)(x+c)/x\) at \(x\), gives \(w'(x)=A x/(x+c)^2\),
\(A=(\delta_0-1)/\chi=(c-1)^2/2\). In particular \(w=O(\log x)\)
at infinity, justifying the interchange of integrals above.

Put \(d=3-\delta_0\), \(U=x/(x+c)\), \(G=x(x-1)\).
The logarithmic derivative of \(P\) gives
\((GP)'/P=4-dx-c(c+1)U/2\). Integration against \(1\) and \(w\)
has zero boundary terms since \(GP=O(x^{-d})\) at infinity and
vanishes at one. With \(z=\mathbb E U\) this gives
\[
 z=\frac{2(4-dt)}{c(c+1)}
   =\frac{4(c+3)(c-2)}{3c(c-1)(c+1)}\ge\tfrac13,\qquad
 d\operatorname{Cov}(x,w)\le\mathbb E[G w']=A\mathbb E[(x-1)U^2].
\]
Proposition~\ref{sim:root} gives \(10/3<c<67/20\). The first
inequality follows from \((c-3)(8+c-c^2)\ge0\) on this interval.
The second uses the nonnegative covariance
of the increasing functions \(U,w\). Since \((x+c)U^2=x-cU\),
Jensen gives
\(\mathbb E[(x-1)U^2]\le t-cz-(c+1)z^2\le40/21-10/9-13/27=59/189\).
Now \(3A/(4d)<8/3\) on the same \(c\)-range, so \(\mathcal K_0<5/6\).
For \(0<h<3/\delta_0-1\), \(b(u)\lesssim |u|^h\) and
\(\int|\Lambda|^h|\Lambda\psi'|\,d\Lambda<\infty\) by the profile equation.
Thus \(k(v)=O(e^{-h\gamma_0v})\) and \(\mathcal K_\mu\to\mathcal K_0\)
as \(\mu\downarrow0\).
\end{proof}

Fix this \(\mu\), and put \(\eta_0=3/200,\ a=3\delta_0/20,\ \vartheta=\mu/\gamma_0\).
Let $D_\sigma$ denote the signed image of the fixed neck, with
$[-L_h,L_h]\subset D_0\subset[-L_b,L_b]$, $L_h\ge e^{a+1}$.
Write $\langle y\rangle=(1+y^2)^{1/2}$. Assume $H\ge c_0>0$ off the neck
and the following continuous forcing bounds:
\begin{equation}\label{sim:forcing}
 \begin{aligned}
 |M_0|+|M_1|&\le\epsilon_M e^{-\kappa\sigma},&
 |\mathfrak E|/l&\le\epsilon_Ie^{-\kappa_I\sigma},\\
 |\mathcal W|&\le\epsilon_W e^{-\kappa\sigma}|\Lambda|
       \min(|\Lambda|,1)^\alpha\langle\Lambda\rangle^\theta .
 \end{aligned}
\end{equation}
Here $\vartheta<\alpha<1$, $\vartheta<\theta<\nu=3/\delta_0-1$,
$\kappa>\theta\gamma_0$ and $\kappa_I\ge\mu$. Put
\begin{align}
 a_W&=a_1^{-1}\left(\epsilon_M(1+A_1)/\kappa+
 \frac{2^{\theta/2}\epsilon_W(e^{a+1}L_b)^\theta}{\kappa-\theta\gamma_0}
               \right),\label{sim:edge}\\
 \mathcal D&=d_0+\epsilon_W+\epsilon_I+
       \frac{S m(0)^3}{l(0)c_0^3}+L_h^{\vartheta-\nu},\qquad
 d_0=\sup_{0<|\Lambda|\le L_h}
       \frac{|\mathcal S_\Lambda(0,\Lambda)-1|}{|\Lambda|^\vartheta}.
 \label{sim:small-data}
\end{align}

\begin{proposition}\label{sim:forced}
There are $\eta_p\in(0,3\mu/20]$ depending only on the profile, and
$d_*>0$ depending also on the forcing exponents and slope bounds
$a_1,A_1$, with the following property. Under the chart hypotheses
of \eqref{sim:inverse}, \eqref{sim:slope} and the preceding assumptions,
$\epsilon_M\le\kappa/2$, $a_W<1$, $\mathcal D<d_*$ imply
$|p(\sigma)|\le\Theta\eta_pe^{-\mu\sigma}$ with
$\Theta=(1+\mathcal K_\mu)/2<1$. On the whole half-line,
$\widehat T=\int_0^\infty m\,d\sigma<\infty$ and, with
$\widehat\tau=\widehat T-\widehat t$, there are $s_*$ and $\lambda_L>0$ such that
\[
 m/\widehat\tau\to\chi,\qquad l/\widehat\tau^{\delta_0}\to\lambda_L,\qquad
 |s_c-s_*|=O(le^{-\kappa\sigma}),\qquad H(s_c+ly,\widehat t)/m\to f(y)
\]
locally uniformly in $y$ for the last limit.
\end{proposition}
\begin{proof}
While $|p|\le\eta_pe^{-\mu\sigma}$, a trajectory of $V$ ending at $\Lambda$
satisfies $|\Lambda_r|\le e^ae^{-\gamma_0(\sigma-r)}|\Lambda|$, since
$|1+b|\le\delta_0$. The physical endpoints also feel $\widetilde W$.
For $1\le|\Lambda|\le e^{\gamma_0r+a+1}L_b$, the identity
$\widetilde W=(\mathcal W+M_0+M_1\mathcal S)/\mathcal S'$ and
\eqref{sim:forcing} bound the time integral of
$|\widetilde W/\Lambda|$ there by $a_W$. Integration of the endpoint
logarithm therefore gives
$e^{\gamma_0r-a-a_W}L_h\le|\Lambda_{\pm}(r)|
\le e^{\gamma_0r+a+a_W}L_b$. These strict improvements exclude first exit
through either provisional bound. Thus the $V$-flow of
$[-e^{-2a-a_W}L_h,e^{-2a-a_W}L_h]$ stays inside $D_r$.
Call its image $D'_r$. Both ends have modulus at least
$Y_r=e^{\gamma_0r-3a-1}L_h$.

On $D'_\sigma$ put $F=\mathcal S/\Lambda-1$, with its continuous value
at zero, and let
\[
 B(\sigma,\Lambda)=\int_0^\sigma p(r)b(e^{-\gamma_0(\sigma-r)}\Lambda)\,dr .
\]
This is the linear response along unperturbed trajectories.
Since $|b(u)|+|ub'(u)|\le C\min(1,u^2)$ (indeed $ub'=2b/f$),
substitution $u=e^{-\gamma_0v}|\Lambda|$ bounds $|B|+|\Lambda B_\Lambda|$
by $C\eta_pe^{-\mu\sigma}|\Lambda|^\vartheta$:
the remaining integral is $\gamma_0^{-1}\int_0^\infty\min(1,u^2)u^{-1-\vartheta}\,du$.
Writing $D_V=\partial_\sigma+V\partial_\Lambda$, equation \eqref{sim:inverse} gives
\[
 (D_V+pb)(F+B)=-\mathcal W/\Lambda+
       p\{b B+\Lambda(1+b) B_\Lambda\}.
\]
The integrating factor on any time interval is bounded above and below
since $\int |pb|\le3(\delta_0-1)/20$. The initial term is bounded by
$d_0|\Lambda_0|^\vartheta$ by integration of the initial slope defect.
Along the trajectory,
$e^{-\mu r}|\Lambda_r|^\vartheta\le C e^{-\mu\sigma}|\Lambda|^\vartheta$,
and the quadratic source has the additional factor $|p(r)|$ of
integral at most $\eta_p/\mu$. The forcing is bounded by
$C\epsilon_W e^{-\kappa r}(|\Lambda_r|^\vartheta+|\Lambda_r|^\theta)$:
here $\alpha>\vartheta$, $\theta>\vartheta$ and $\kappa>\theta\gamma_0$.
Integrating yields
\begin{equation}\label{sim:variation}
 |F+B|\le e^{-\mu\sigma}\big(C_0\eta_p^2|\Lambda|^\vartheta+
     C(d_0+\epsilon_W)\langle\Lambda\rangle^\theta\big).
\end{equation}
Here $C_0$ depends only on the profile and $C$ may also use the fixed
slopes and exponents.

For $g=\psi$ or $f^{-4}$, integration of $ds/l=(1+(\Lambda F)')\,d\Lambda$
on $D'_\sigma$ gives $\int g+[g\Lambda F]-\int\Lambda g'F$ there.
By the profile equation, $|g|+|\Lambda g'|\le C_0\langle\Lambda\rangle^{-1-\nu}$.
Thus \eqref{sim:variation} is integrable against $|\Lambda g'|$.
The endpoint terms, the remaining neck, and the omitted tails of $\int g$
cost $C Y_\sigma^{-\nu}$ since $|\mathcal S'|,|F|\le 1+A_1$.
Extending the linear term $\int\Lambda g' B$ to the line costs
$C_0\eta_pe^{-\mu\sigma}Y_\sigma^{\vartheta-\nu}$. For $g=\psi$ the
unperturbed integral vanishes, and the linear term is $j(k*p)(\sigma)$.
Outside the neck $|x^{-3}-q_\infty x^{-4}|\le x^{-3}$ and the integral
divided by $l$ is at most $Sm^3/(lc_0^3)$. The modulation laws give
\[
 m^3/l=(m(0)^3/l(0))
       \exp[-\nu\gamma_0\sigma-2\textstyle\int_0^\sigma p+\int_0^\sigma M_1].
\]
Since $\nu\gamma_0>\mu$ and $\int |M_1|\le1/2$, the exterior and tail
errors in the numerator cost at most $C\mathcal D e^{-\mu\sigma}$.
For the denominator it suffices to retain the integral on $D'_\sigma$.
Consequently \eqref{sim:tension} gives
\[
 e^{\mu\sigma}|p|\le
 \frac{j\mathcal K_\mu\eta_p+C_0\eta_p^2+C\mathcal D}
      {j-C_0\eta_p-C\mathcal D}.
\]
Choose $\eta_p$ small, then $d_*$ small, to make this less than $\Theta\eta_p$.
At time zero both trajectory integrals vanish, so the same comparison
starts with numerator $C\mathcal D$ and denominator $j-C\mathcal D$,
without assuming a bound on $p(0)$. Continuity closes the estimate.

Finally $(\log m)_\sigma=-\chi-p$ and
$(\log l)_\sigma=-\delta_0\chi-p-M_1$ with integrable errors.
Thus $me^{\chi\sigma}$ and $le^{\delta_0\chi\sigma}$ have positive
limits. Integration of $m$ gives $\widehat\tau\sim m/\chi$, and
integration of $s_{c,\sigma}=-lM_0$ gives the claimed drift.
On each compact signed interval $F\to0$ by \eqref{sim:variation}.
The uniform slope bounds pass this convergence to the inverse chart,
which proves the profile limit.
\end{proof}

%% file: stokes-estimates.tex
\section{The closure and the moving windows}\label{red:closure}

Normalize \(\eta=\gamma=1\). Write \(a_j=h^{j-1}\partial_z^jh\),
\(\vartheta=\mathcal T/h\), \(\mathcal D=h\partial_z\) and \(w=(1+h_z^2)^{1/2}\).
One differentiation raises the weight of a monomial by one if \(a_j\)
has weight \(j\), since
\begin{equation}\label{red:jet}
 \mathcal D a_j=(j-1)a_1a_j+a_{j+1},\qquad
 \mathcal D\vartheta=-a_1\vartheta,\qquad
 \mathcal D(w^{-1})=-a_1a_2w^{-3}.
\end{equation}
The second-order closure and its remainder are
\begin{equation}\label{red:closure2}
 E_2^*=\tfrac14\big((3h+\mathcal T)h h_{zz}+(h-3\mathcal T)h_z^2\big),\qquad R=E-E_2^* .
\end{equation}
In volume labels \(h_z=H^2 H_s\), giving
\(4E_2^*=(3H+\mathcal T)H^5H_{ss}+(7H-\mathcal T)H^4H_s^2\).
If a divergence-free comparison field has the same axial tension, let
\(W\) be the velocity difference and \(m_W\) the section mean of \(W_z\).
Applying the divergence theorem as in \eqref{red:conservation} gives
\begin{equation}\label{red:trace}
 E-E_a=-3h^2\partial_z m_W=6h[W_r-h_z(W_z-m_W)]_{r=h}.
\end{equation}

For \(h_0=h(z_0)\), set \(d=|\int_{z_0}^z h^{-1}\,dz|\) on the lift and
\(s_{\nu,k}=\max_{j\le k,\,j\ge1}|a_j|^{1/\min(j,\nu)}\).
Write \(A_{\mu,k}^{(x)}=\sup_{\R}e^{-\mu d/4}(1+|\vartheta|)s_{\nu,k}^x\)
and \(B_k^{(x)}=\sup_{|z-z_0|\le h_0}(1+|\vartheta|)s_{\nu,k}^x\).

\begin{proposition}\label{red:local-closure}
Fix \(4<\nu<5\), \(0<\alpha_5<1\) and \(0<\mu\le\mu_C\), the rate
in \eqref{el:sv-energy}. Suppose \(h>0\) is periodic and \(C^6\),
and \(C^{10}\) on \(|z-z_0|\le h_0\). If \(s_{\nu,6}\) globally and
\(s_{\nu,10}\) on this interval are sufficiently small in terms of
\(\mu,\alpha_5\), then, for \(0\le j\le4\),
\[
 |\mathcal D^j(R/h)(z_0)|\le C\big(\mu^{-1/2}A_{\mu,6}^{(\nu)}
                      + B_{10}^{(\min(4+j,\nu))}\big).
\]
On the concentric half-interval, differences at \(j=4\) gain the
additional factor \((|z-z'|/h_0)^{\alpha_5}\).
\end{proposition}
\begin{proof}
Use the comparison \eqref{el:closure-comparison} of weight five.
Its closure differs from \(E_2^*\) by \(h\) times a polynomial of
weight four. Formula \eqref{red:jet} raises the weight at each step,
including one more derivative for the local H\"older bound.
\end{proof}

\subsection{Derivatives on the radius time scale}\label{red:regularity}\label{win:window-conditions}

Follow \(Z'=\bar v(Z,t)\) through \((z_0,t_0)\). In the frame
\begin{equation}\label{red:window}
 \zeta=(z-Z(t))/h_0,\qquad \tau=(t-t_0)/h_0,\qquad b=h/h_0,
 \qquad h_0=h(z_0,t_0),
\end{equation}
subtract \(Z'e_z\) from the velocity. Set \(r_0=b(0,\tau)\),
\(\widetilde{\mathcal T}=\mathcal T/h_0\), \(e=(\widetilde{\mathcal T}-r_0)/(3r_0^2)\).
The cylinder field \(U=e(-x'/2,\zeta)\) has the prescribed tension
\(\widetilde{\mathcal T}\) at pressure \(r_0^{-1}-e\). The strain bound is
\begin{equation}\label{red:window-energy}
 \int_{|\zeta|<M,\,|x'|<b}|\nabla\widetilde u-\nabla U|^2
                 \le K_E M^3\epsilon^2 .
\end{equation}
\begin{theorem}[Derivatives on moving windows]\label{win:statement}
Consider a positive periodic Stokes evolution on \([0,t_b]\), smooth at
positive times, with \(h\in C([0,t_b];C^{10+\alpha})\), \(0<\alpha<1\).
Give each centre a positive continuous scale \(u\). For fixed
\(A,K,K_E,B_D\ge1\) there are \(M_2,C,\epsilon_0>0\) with the following property.
At every centre, including \(t_0=0\), set \(\epsilon=u(z_0,t_0)\le\epsilon_0\).
On its window \(|\zeta|\le M\), \(-\min(1,t_0/h_0)\le\tau\le0\), suppose
\(M_2\log(1/\epsilon)\le M\le2M_2\log(1/\epsilon)\),
\(A^{-1}\epsilon\le u\le A\epsilon\), and
\begin{enumerate}
\item[(D1)] \(1/2\le b\le2\).
\item[(D2)] \(|\partial_\zeta^j b|\le\epsilon^j\) for \(1\le j\le4\), and the spatial
\(\alpha\)-seminorm of \(\partial_\zeta^4 b\) on pairs at distance at most one is at most \(\epsilon^{4+\alpha}\).
\item[(D3)] \(\widetilde{\mathcal T}\) is measurable with \(|\widetilde{\mathcal T}|\le K\).
\item[(D4)] The strain satisfies \eqref{red:window-energy}.
\end{enumerate}
When \(t_0<h_0\), assume also that
\begin{equation}\label{win:data:initial}
 |\partial_\zeta^j b(\zeta,-t_0/h_0)|\le B_D\epsilon^{4+\alpha}
 \qquad (|\zeta|\le M,\ 5\le j\le11).
\end{equation}
Then
\begin{equation}\label{red:window-output}
 |\partial_\zeta^j b(0,0)|=|a_j(z_0,t_0)|\le C\epsilon^{\min(j,4+\alpha)}
 \qquad(1\le j\le10).
\end{equation}
Only \(\epsilon_0\) depends on \(K_E\).
\end{theorem}

Appendix~\ref{win:section} proves the theorem by applying one derivative
of smoothing to the ninth differentiated equation. Interpolation
controls the intervening orders.

%% file: proof-forcing.tex
\section{Forcing by the Stokes closure}\label{forcing:section}

At a fixed time put \(\delta=\delta_0,\ \omega=3-\delta,\ \varepsilon_N=m^3/l\)
and \(L=\max_{D_\sigma}|\Lambda|\). Write \(X=H/m,\ r=R/H\) in
\(\zeta=(s-s_c)/l\), so \(X\circ\mathcal S=f\).

\begin{proposition}\label{forcing:bounds}
Assume \eqref{sim:slope}, \([-1,1]\subset D_\sigma\),
\(1\le \mathcal T/m\le2\), \(H\ge c_0>0\) off the neck, and
\(|E/H|\le B\varepsilon_N^2X^{2\omega}\) on it. For
\(I=[-1/A_1,1/A_1]\), \(v=\min(1,\varepsilon_N)\), \(0<\alpha<1\), suppose
\(\|X\|_{C^{4,\alpha}(\mathcal S(I))}\le B\) and
\(|\partial_\zeta^j r|\le Bv^{\min(4,4+\alpha-j)}\) there for \(0\le j\le3\).
Then, with constants depending only on \(B,\alpha,a_1,A_1,f\),
\begin{align}
 |M_0|+|M_1|&\le\Psi_M\varepsilon_N^2,\label{forcing:jets}\\
 |\mathcal W|&\le\Psi_W\varepsilon_N^2|\Lambda|\min(|\Lambda|,1)^\alpha
             \langle\Lambda\rangle^{(5-2\delta)/\delta},\label{forcing:modulated}\\
 |\mathfrak E|/l&\le\Psi_I\varepsilon_N^2\langle L\rangle^{\omega/\delta}
    +\varepsilon_N B_{\rm out}.\label{forcing:tension}
\end{align}
Here \(B_{\rm out}=S c_0^{-4}(\sup_{\mathcal Z^c}|E|+|E_c|)\).
\end{proposition}
\begin{proof}
Formula \eqref{red:closure2} expresses \(E_2^*/m\) as \(\varepsilon_N^2\)
times a polynomial in \(X,X',X'',\mathcal T/m\).
Since \(|\Delta r''|\lesssim\min(v^{2+\alpha},v^{1+\alpha}|\Delta\zeta|)
\le v^2|\Delta\zeta|^\alpha\), the full \(E/m=E_2^*/m+Xr\)
has \(C^{2,\alpha}(\mathcal S(I))\) norm \(O(\varepsilon_N^2)\).
For \(g=(X-1)(X+c)^c\), the factor \(g/\zeta^2=\int_0^1(1-t)g''(t\zeta)\,dt\)
has bounded \(C^{2,\alpha}\) norm and is at least \(A_1^{-2}\) by the
slope bounds. Thus \(\Lambda=\zeta\sqrt{g/\zeta^2}\) and its inverse
have bounded \(C^{2,\alpha}\) norm there. For \(U=(E/m)\circ\mathcal S\),
\[
 \widetilde W=\frac{\Lambda}{ff'}\int_0^1 U'(t\Lambda)\,dt,\qquad
 \frac{\Lambda}{ff'}=\delta(f+c)^{c-1}.
\]
Hence \(\widetilde W\mathcal S'\) is \(O(\varepsilon_N^2)\) in \(C^{1,\alpha}(I)\).
Its first two Taylor coefficients give \(M_0,M_1\). Subtracting
\(M_0+M_1\mathcal S\) gives \eqref{forcing:modulated} on \(I\).

On the whole neck \(|E-E_c|/m\lesssim\varepsilon_N^2f^{1+2\omega}\).
Outside \(I\), \(|f'|\asymp f/|\Lambda|\) by the formula for \(Z\).
Division by \(f|f'|\), followed by the same subtractions, proves
\eqref{forcing:modulated} since \(2\omega-1=5-2\delta\).
In \(\mathfrak E/l\) the neck density is \(f^{-4}\mathcal S'(E-E_c)/m\),
bounded by \(C\varepsilon_N^2\langle\Lambda\rangle^{3/\delta-2}\).
Integrate to the endpoints and use \(H\ge c_0\) on the complement.
\end{proof}

%% file: proof-evolution.tex
\section{Graph evolution and continuation}\label{hier:wellposed}

For noninteger \(s>0\), let \(\mathcal O^s\) be the set of positive
profiles in \(c^s(\mathbb T_L)\).

\begin{proposition}\label{hier:lwp}
For \(0<\nu<1\), \(h_0\in\mathcal O^{3+\nu}\), the Stokes graph
problem \eqref{eq:stokes}--\eqref{eq:kinematic} has a unique maximal positive
solution in \(C_t c^{3,\nu}\cap C_t^1 c^{2,\nu}\). It depends locally
analytically on \(h_0\), with common lifetimes on compact sets of data, and
is smooth at positive times. A datum in \(c^{j+3,\nu}\), \(j\ge0\) an integer,
gives a solution in \(C_t c^{j+3,\nu}\cap C_t^1 c^{j+2,\nu}\).
\end{proposition}

\subsection{The augmented traction problem}\label{evo:traction}
Use fields equivariant under horizontal \(O(2)\), set \(N=(1+h_z^2)^{1/2}\),
and adjoin a scalar multiplier \(\ell\) to the Stokes system,
\begin{equation}\label{evo:aug}
 -\eta\Delta u+\nabla p=f+\ell e_z,\quad \operatorname{div}u=d,\quad
 \sigma n=b,\quad \int_{\Omega_h}u_z=c .
\end{equation}

\begin{lemma}\label{evo:augmented}
For \(m\ge0\) an integer, \(0<\nu<1\), and \(0<h\in C^{m+3+\nu}\),
\eqref{evo:aug} has a bounded inverse from data
\((f,d,b,c)\in C^{m+\nu}\times C^{m+1+\nu}\times C^{m+1+\nu}\times\mathbb R\)
to \((u,p,\ell)\in C^{m+2+\nu}\times C^{m+1+\nu}\times\mathbb R\).
The vector \(b\) is prescribed on the wall.
\end{lemma}

\begin{proof}
Set \(F=f-\eta\nabla d\). In the weak stress equation
\begin{equation}\label{evo:weak-traction}
 \int_{\Omega_h}\sigma:\nabla\varphi
 =\int_{\Omega_h}(F+\ell e_z)\cdot\varphi+\int_{\Sigma_h} b\cdot\varphi ,
\end{equation}
the axial test fixes \(\ell|\Omega_h|=-\int F_z-\int b_z\).
Lemma~\ref{an:divergence} lifts the divergence datum. Average this lift over \(O(2)\)
and adjust its axial integral by translation. The only equivariant periodic
rigid fields are axial translations. After subtracting the lift, Korn's
inequality, the boundary estimate of Lemma~\ref{an:trace} and Lax--Milgram solve on the solenoidal
space of zero axial integral. The residual functional on zero-mean-axial
tests vanishes on that space. Composition with the divergence lift of zero
axial integral represents it by an \(L^2\) pressure, including its constant.
The axial test and averaging give the weak equation on all tests. These
bounds and Lemma~\ref{an:stokes} yield the asserted inverse and uniqueness.
The classical class of \eqref{eq:stokes} obeys the weak identity by
integration on the smaller tubes \((1-a)h\) and continuity of the
stress as \(a\downarrow0\).
\end{proof}

Pull back by \(\Phi_h(y,z)=(h(z)y,z)\) on \(B_1\times\mathbb T_L\).
The physical derivatives become \(h^{-1}\partial_{y_i}\) and
\(\partial_z-(h_z/h)y\cdot\nabla_y\), the normal is given by \eqref{red:geometry}, and the volume Jacobian is \(h^2\).
Thus the pulled-back operator and the load \(b=-\gamma\kappa_h n\)
are analytic in \(h\) in the spaces of Lemma~\ref{evo:augmented},
by multiplication and the power series for reciprocal and square root.
The Neumann series gives an analytic inverse. The capillary load has
zero integral in the \(e_z\) direction by \eqref{red:resultant}, hence \(\ell=0\).
The graph velocity \(G(h)=(u_r-h_z u_z)\circ\Phi_h|_{y=e_1}\) is
therefore analytic \(\mathcal O^{m+3+\nu}\to c^{m+2,\nu}\).
Indeed smooth data and their solutions approximate little H\"older data
and solutions by continuity, and the restricted derivatives take values
in the same closed subspaces. Uniqueness gives translation equivariance.

Let \(\mathcal N_h g\) denote the graph velocity for load \(gn\) and
\(f=d=c=0\). The same inverse bounds
\(\mathcal N_h:c^{1,\nu}\to c^{2,\nu}\). Differentiation gives
\begin{equation}\label{hier:mobility}
 DG(h)v=\gamma\mathcal N_h(N^{-3}v'')-u_z|_{r=h}v'+K_hv,\qquad
 K_h:c^{2,\nu}\longrightarrow c^{2,\nu}\ \text{bounded}.
\end{equation}
Indeed \(\kappa_h=(hN)^{-1}-h''N^{-3}\). Its leading variation supplies
the displayed normal load and evaluating on the graph supplies the transport.
All other boundary and divergence data contain at most \(v'\).
The only remaining \(v''\) arises on differentiating the pulled-back
Laplacian and is required only in \(C^\nu\). Applying the inverse
at \(m=0\) gives the bound, with little H\"older range by density.

\subsection{The principal part of the mobility}

For \(h\in\mathcal O^{3+\beta}\), \(0<\beta<1\), define
\(P_hv=\gamma\mathcal N_h(N^{-3}v'')+\gamma(2\eta N)^{-1}|D|v\),
where \(|D|\) has symbol \(|2\pi k/L|\). For every \(e>0\),
\begin{equation}\label{evo:mrem}
 \|P_hv\|_{2+\beta}\le e\|v\|_{3+\beta}+C_{h,e}\|v\|_{3+\beta/2}.
\end{equation}
To prove this, fix \(z_0\), put \(N_0=N(z_0)\), and let \(O\) have
columns \((h'(z_0),1)/N_0\) and \(n_0=(1,-h'(z_0))/N_0\) in the
\((r,z)\) plane. In the coordinates \(Y=(s,a)\),
\[
 a=(r-h(z))/N_0,\qquad s=N_0(z-z_0)+h'(z_0)a ,
\]
the liquid is \(a<0\). At \(P=(h(z_0),z_0)\), \(DY=O^{\mathsf T}\).
On the half-cylinder of period \(N_0 L\) take the mean-zero flat
Stokes field \((U,\Pi)\) with outward normal load
\(N_0^{-3}v''(z_0+s/N_0)\). Reflecting the normal in
\eqref{an:flat-traction} and setting the second tangential frequency
to zero gives a purely normal boundary velocity with
\[
 U_a(N_0(z-z_0),0)=-N_0^{-2}|D|v(z)/(2\eta).
\]
The annular kernel estimates there apply after one-dimensional
periodization. The zero mode of the load vanishes and the nonzero
frequencies are uniformly separated from zero. Thus
\(\|U,\Pi\|_{C^{2+\theta}\times C^{1+\theta}}\le C\|v\|_{3+\theta}\)
for \(\theta=\beta,\beta/2\).

Lift \(O(U\circ Y)\) as a meridian field \(V\), and \(\Pi\circ Y\)
as \(p_V\). Write \(H=\|v\|_{3+\beta}, M=\|v\|_{3+\beta/2}\).
The true solution \((w,p,\ell)\) for load \(N^{-3}v''\) satisfies
\(\|w,p,\ell\|_{C^2\times C^1\times\mathbb R}\le CM\) by
Lemma~\ref{evo:augmented}. On a three-dimensional ball of radius
\(\rho<\min h/2\) about the generator at \(P\), let \(F,d,B\)
be the force \(-\operatorname{div}\sigma\), divergence, and traction
of \((w-V,p-p_V)\). Subtracting the flat equations gives
\[
 [F]_\beta+[\nabla d]_\beta+[\partial_{\tan}B]_\beta
 \le C\rho H+CM,\qquad
 \|F\|_\infty+\|d,B\|_{C^1}\le CM .
\]
Indeed the coefficients of the top derivatives \(\nabla^2U,\nabla\Pi\)
in these three expressions agree at \(P\) with the flat ones by
\(DY(P)=O^{\mathsf T}\) and orthogonal invariance of stress. Their
differences and \(N^{-3}-N_0^{-3}\) multiplying \(v'''\) on the
wall have supremum \(C\rho\) and bounded \(C^\beta\) norms. Leibniz'
rule puts the top seminorm on these fields with coefficient \(C\rho\). Their suprema and all lower terms cost \(CM\). In particular the
additional divergence \(V_r/r\), the cylindrical Laplacian terms of
order at most one and the derivatives of \(e_r\) cost only \(CM\).

Apply \eqref{an:stokes-estimate} on the concentric half-radius ball.
In unit coordinates pressure scales by \(\rho\), and \(F,d,B\) by
\(\rho^2,\rho,\rho\). Dividing the top estimate by \(\rho^{2+\beta}\)
leaves the three seminorms above with uniform coefficients and bounds
the other terms by \(C_\rho M\). The rescaled wall has uniformly bounded
\(C^{2+\beta}\) norm. Evaluating on the graph gives
\(\|Nn\cdot(w-V)\|_{2+\beta}\le C\rho H+C_\rho M\)
on \(|z-z_0|<\rho/(4\sup N)\). As \(Nn\cdot V=(Nn\cdot n_0)U_a\)
there, the remaining coefficient in \(P_h\) is proportional to
\(N^{-1}-(Nn\cdot n_0)N_0^{-2}\). It vanishes at \(z_0\) and is
bounded in \(C^{2+\beta}\), so its product with \(|D|v\) has the
same local bound. Longer pairs use the global \(C^2\) bound \(CM\).
Taking \(\rho\) small proves \eqref{evo:mrem}.

\subsection{Fourier estimates}
Let \(\Delta_j\) be smooth dyadic cutoffs on the line or circle,
with one low-frequency block. At noninteger \(s>0\),
\begin{equation}\label{evo:lp}
 \|v\|_s\asymp\sup_{j\ge0}2^{js}\|\Delta_jv\|_\infty .
\end{equation}
The high kernels annihilate Taylor polynomials. Conversely, for
\(s=k+\beta\) differentiate each block \(k\) times and bound the
increment at distance \(d\le1\) by \(C2^{-j\beta}\min(1,2^jd)\)
times the displayed supremum. Summation gives \(Cd^\beta\).
Truncation and smooth approximation characterize the little space
on the circle by a vanishing dyadic tail. On each enlarged annulus
the multiplier kernel has \(L^1\) norm bounded by the \(H^1\) norm
of the rescaled symbol, by weighted Cauchy--Schwarz and Plancherel. Periodization preserves this bound. Consequently symbols of order
\(r\) with annular bounds \(C2^{jr}\) and bounded low block act
from \(C^{s+r}\) to \(C^s\) at positive noninteger orders.

For a Fourier propagator \(U(t,r)\) with high annular kernel bounds
\(Ce^{-c2^j(t-r)}\) and bounded low kernel on \(0\le r\le t\le T\le1\),
integration of each block gives, for positive noninteger \(s\),
\begin{equation}\label{evo:annular}
 \sup_{t\le T}\left\|U(t,0)x+\int_0^tU(t,r)f(r)\,dr\right\|_{s+1}
 \le C\big(\|x\|_{s+1}+\sup_{r\le T}\|f(r)\|_s\big).
\end{equation}
Indeed the kernel time integral is \(O(2^{-j})\) on the \(j\)th annulus.
Two further bounds, for noninteger \(s,s_0,s_1\) and \(k=\lfloor s\rfloor\), are
\begin{align}
 \|v\|_{(1-\theta)s_0+\theta s_1}
 &\le C\|v\|_{s_0}^{1-\theta}\|v\|_{s_1}^{\theta},
 \quad 0<\theta<1,\quad (1-\theta)s_0+\theta s_1\notin\mathbb Z,\label{evo:lp-int}\\
 \|uv\|_s&\le\|u\|_\infty\|v\|_s+C\|u\|_s\|v\|_{C^k} .\label{evo:prod}
\end{align}
These follow by a geometric mean of the block estimates and by
Leibniz' rule, respectively. For a smooth cutoff \(\psi\),
\begin{equation}\label{evo:comm}
 \|[\psi,|D|]v\|_s\le C_{\psi,s}\|v\|_s .
\end{equation}
In fact \(|D|=H\partial_z\) with \(H\) the bounded multiplier
\(-i\operatorname{sgn}k\). Thus \([\psi,|D|]v=[\psi,H]v'-H(\psi'v)\).
In the first term only frequencies of different signs (including zero)
interact. Both have size at most the shift \(|l|\), so its \(C^{k+1}\)
norm costs \(C\|v\|_\infty\sum_l(1+|l|)^{k+3}|\widehat\psi(l)|\).
For a smooth partition of unity \(\chi_i\) on arcs of length
\(O(\delta)\) about mesh points \(z_i\), with bounded overlap,
\begin{equation}\label{evo:patch}
 \|v\|_s\le C\sup_i\|\chi_i v\|_s .
\end{equation}
Only a bounded number of terms enter at either point of a difference
quotient, so \(C\) is independent of \(\delta\).

\subsection{The linear evolution}

\begin{lemma}\label{evo:cmr}
Fix \(0<\nu<1\), \(h\in\mathcal O^{3+\nu}\), \(q>0\) and \(b_0\in\R\).
Put \(A=qDG(h)+b_0\partial_z\), \(X=c^{2,\nu}\) and \(Y=c^{3,\nu}\).
For \(x\in Y\) and \(f\in C([0,T];X)\), the equation
\(v_t-Av=f,\ v(0)=x\), has a unique solution in
\(C_tY\cap C_t^1X\), with norm at most
\(C(\|x\|_Y+\|f\|_{C_t X})\), uniformly for bounded \(T\).
\end{lemma}

\begin{proof}
By \eqref{hier:mobility} and \eqref{evo:mrem},
\(A=-a|D|+b\partial_z+B\), where \(a=q\gamma/(2\eta N)>0\),
\(b=b_0-qu_z|_{r=h}\), and \(a,b\in X\).
The remainder \(B\) satisfies \eqref{evo:mrem} at exponent \(\nu\),
since the term \(qK_h\) is bounded on \(X\).

For constant coefficients \(a,b\) and \(B=0\), the Fourier
propagator is \(e^{-at|D|}\) followed by translation by \(bt\).
On an annulus of radius \(2^n\) its kernel has \(L^1\) norm
at most \(Ce^{-c2^n t}\), by the rescaled multiplier estimate
in \eqref{evo:lp} applied to the exponential before translation.
The finitely many low modes are bounded for \(0\le t\le1\).
Thus \eqref{evo:annular} bounds the Fourier solution in \(C_tY\),
uniformly for \(a\) in a compact positive interval.
Smooth spatial Fourier cutoffs of \(x,f\) converge in the
data norms, uniformly in time by compactness of the range of \(f\).
The equation then gives convergence of the time derivatives in
\(C_t X\). Uniqueness holds in each Fourier mode.

For variable coefficients interpolate from \(-a_*|D|\) to \(A\),
where \(a_*=\min a\), along the straight segment. Write
\(A_0=-a|D|+b\partial_z\) for the principal part at any point of
this segment, absorbing its parameter into \(a,b,B\).
For a path with zero initial value put \(f=v_t-(A_0+B)v\).
With the mesh in \eqref{evo:patch}, freeze
\(A_j=-a(z_j)|D|+b(z_j)\partial_z\). Then
\[
 (\partial_t-A_j)(\chi_jv)=\chi_j(f+Bv)
              +\chi_j(A_0-A_j)v+[\chi_j,A_j]v .
\]
The coefficients \(\chi_j(a-a(z_j)),\chi_j(b-b(z_j))\)
have supremum \(O(\delta)\) and \(X\) norm at most \(C_\delta\).
By \eqref{evo:prod} the coefficient errors in \(X\) cost
\(C\delta\|v\|_Y+C_\delta\|v\|_{3+\nu/2}\), using the multiplier
bound at \(2+\nu/2\) for the lower derivatives of \(|D|v\).
The commutator costs \(C_\delta\|v\|_X\) by \eqref{evo:comm}.
Apply the constant-coefficient estimate on \([0,T]\), \(T\le1\),
and sum by \eqref{evo:patch}. First choose \(\delta\) to absorb
the coefficient error and then choose the top coefficient in
\eqref{evo:mrem} to absorb \(C_\delta\|Bv\|_X\).
By \eqref{evo:lp-int} the remaining lower norm is bounded by
\(e\|v\|_Y+C_e\|v\|_X\) for every \(e>0\).
Absorbing once more gives
\(\|v\|_{C_tY}\le C(\|f\|_{C_tX}+\|v\|_{C_tX})\), uniformly on
the segment. Since \(v(0)=0\),
\(\|v\|_{C_tX}\le T\|v_t\|_{C_tX}
\le T(C\|v\|_{C_tY}+\|f\|_{C_tX})\).
A fixed sufficiently small \(T\) thus gives the full path estimate.

On the zero-initial path space the operators \(\partial_t-A_0-B\)
vary Lipschitz continuously into \(C_t X\). The uniform estimate
bounds each existing inverse, so a Neumann series extends invertibility
a fixed parameter distance from each such point. The constant case
starts the continuation. Subtract the constant path \(x\) for
general data. Iteration on intervals of the fixed length covers
bounded times, with matching derivatives at joins by the equation.
\end{proof}

\subsection{Existence and smoothing}
To prove Proposition~\ref{hier:lwp}, set \(F(v;q,b)=qG(v)+b\partial_z v\).
At datum \(x>0\) and parameters \(q_0>0,b_0\), freeze
\(A=D_vF(x;q_0,b_0)\). With \(S_T(y,f)\) the inverse from
Lemma~\ref{evo:cmr}, solve \(v=S_T(y,F(v;q,b)-Av)\) on paths in
a small closed \(c^{3,\nu}\)-ball of positive radii about \(x\).
Continuity gives \(\|D_vF-A\|<1/(4\|S_T\|)\) there for nearby
parameters, uniformly for \(T\le1\). At the constant path \(x\)
with reference datum and parameters the image approaches \(x\)
uniformly as \(T\downarrow0\). For small \(T\) and nearby \(y,q,b\)
the map therefore takes the ball into itself and contracts. The equation
gives the second time norm, and the analytic implicit function theorem
gives analytic dependence in both norms, since the path derivative
of the right side has norm below \(1/4\). Linear uniqueness puts
any solution in this fixed point equation near its starting time.
Restart gives uniqueness and maximality, and a finite cover gives a
common lifetime on compact sets of data.

The solution restarted at \(t_0\) with parameters \(q,b\) near \(1,0\)
is \(h(z+bt,t_0+qt)\) by equivariance. For every positive target
time \(t_*\), compactness of its neighboring orbit segment permits
choosing \(t_0<t_*\) so the parameter family covers \(t=t_*-t_0\).
Point evaluation then gives joint analyticity near \((z,t_*)\).
For \(x\in c^{j+3,\nu}\), the translated data \(x(\cdot+s)\)
are \(C^j\) in \(c^{3,\nu}\) by integration of their translated
derivatives and smooth approximation. The analytic solution map
takes this curve to \(h(\cdot+s,t)\) in \(C_t c^{3,\nu}\).
Its distributional \(j\)th derivative at zero gives the higher
initial regularity, and \(h_t=G(h)\) gives the corresponding time derivative.
The pullback of the Stokes solution depends continuously on \(h\)
at each of these orders. Thus its disc integrals and
\eqref{red:error} extend continuously to the initial time.

%% file: proof-bootstrap.tex
\section{Closing the bootstrap and locating the pinch point}\label{asm:bootstrap}

Normalize \(\gamma=\eta=1\). For the derivative estimates we use one
H\"older exponent, \(\alpha_*=1/2\). Put \(\kappa=4+\alpha_*=9/2\)
and \(\omega=3-\delta_0\). On the period
\(L_1/\varepsilon\), Proposition~\ref{boot:data-open} constructs an
open neighbourhood of a similarity neck joined to a positive plateau.
We use the bootstrap form of \cite[Chapter~4]{AlbrittonEtAlVishik}.

\subsection{The bootstrap inequalities}\label{hier:neck}
Let \([0,T_*)\) be the interval of positive existence. The fixed neck
\(\mathcal Z\) is the closed initial sublevel arc at height \(b=c_0\).
On a bootstrap interval it has a unique, interior nondegenerate
minimum, with \(H_s\) of strict sign on either side. Write \(s_c,m,l\)
for the minimum label, height and curvature scale of Section~\ref{sim:profile},
\(E_c=E(s_c,t)\), \(e=E/H\), and
\begin{equation}\label{asm:tension}
 \tau_m=m/\chi_m,\qquad p=(\mathcal T-E_c)/m-q_\infty,\qquad
 \sigma=\int_0^t(6m)^{-1}\,dv .
\end{equation}
Use the profile \(X(\zeta)=H(s_c+l\zeta)/m\), inverse chart
\(\zeta=\mathcal S(\Lambda)\) and scalar constants of
Section~\ref{sim:stability}. Set \(\gamma_c=\omega\chi\),
\(\kappa_T=2\gamma_c\). Let \(\widehat\Lambda\) be the largest
absolute signed coordinate on the neck. Impose the following bounds
with the targets of Section~\ref{boot:order}.

\paragraph{Scalar bounds.}
We require
\begin{equation}\label{boot:bounds-scalar}
 |p|\le\eta_pe^{-\mu\sigma},\qquad
 |e|\le\eta_0,\qquad
 \int_0^\sigma |M_1|\,du\le\frac{\epsilon_M}{\kappa_T},\qquad
 \widehat\Lambda\le e^{\gamma_0\sigma+a+1}\overline\Lambda .
\end{equation}

\paragraph{Neck bounds.}
Require \(1/4\le\mathcal S'\le4\) on the neck. The improved lower and
upper bounds are \(1/2\) and \(2\). With one bound \(V\) for the signed
derivatives and one bound \(x_*\) near the minimum, require
\begin{equation}\label{boot:bounds-neck}
 \begin{aligned}
 |\mathcal S^{(j)}|&\le2V\langle\Lambda\rangle^{1-j}
       &&(2\le j\le4,\ |\Lambda|\ge\Lambda_c),\\
 |X^{(j)}|&\le2x_* &&(j=3,4,\ |\zeta|\le\zeta_c).
 \end{aligned}
\end{equation}
These imply the bounds for the derivatives of \(X\) on the whole neck
by \eqref{sup:shape}.
\paragraph{Bounds on the whole period.}
For the dimensionless derivatives \(a_j=h^{j-1}\partial_z^jh\) set
\[
 \Delta s=\operatorname{dist}_{\mathbb T_S}(s_1,s_2),\qquad
 \overline H=(H(s_1)+H(s_2))/2,\qquad q=4\omega-\delta_0\alpha_* .
\]
At every time require
\begin{align}
 |a_j|&\le2B\varepsilon^j\quad(1\le j\le4),\label{boot:bounds-global}\\
 |a_4(s_1)-a_4(s_2)|&\le
   2\mathcal K\varepsilon^\kappa\overline H^{\,q}
               (\Delta s)^{\alpha_*}\quad(s_1,s_2\in\mathbb T_S).
 \label{hier:natural}
\end{align}
\begin{proposition}[Bootstrap improvement]\label{boot:improvement}
Choose the targets and scales as in Section~\ref{boot:order}, and
take initial data in \(\mathcal U_\varepsilon^s\).
On any bootstrap interval the following estimates hold.
\begin{enumerate}
\item The graded jet and closure estimates \eqref{asm:graded},
\eqref{boot:point} and \eqref{boot:r} hold. In particular \(|e|\le.0025\).
\item The first, third and fourth bounds in \eqref{boot:bounds-scalar}
improve by the respective factors \(\Theta<1\) of Proposition~\ref{sim:forced},
\(1-e^{-\kappa_T\sigma}\), and \(e^{a_W-1}<1\).
Also \(|M_0|+|M_1|\le\epsilon_Me^{-\kappa_T\sigma}\).
\item All the neck and whole-period bounds hold with their undoubled targets.
\end{enumerate}
\end{proposition}

\subsection{Proof of the improvement}\label{boot:improvement-proof}

\begin{proof}[Proof of Proposition~\ref{boot:improvement}]
\textbf{1. Recovering the Stokes closure.}
The minimum law gives \(-\tau_m'=1+p/\chi\) and
\(\mathcal T/m=q_\infty+p+e(s_c,t)\). The stage bound \eqref{boot:data-stage}
gives \(\tau_m(0)<b/4\). Off the neck and at its ends, whenever
\(H\ge b\) the first three inequalities below give \(\mathcal T/H<1/8\) and
hence \(H_t\ge5/48\). Since \(H(0)\ge b\), first exit gives
\(H\ge b+5t/48\). Thus \(m\) is the global minimum and
\begin{equation}\label{boot:t-range}
 .9647\le-\tau_m'\le1.0353,\qquad 1\le \mathcal T/m<3/2,\qquad
 \mathcal T\le .10325\tau_m,\qquad 0<\mathcal T/H<3/2 .
\end{equation}
The endpoint heights grow and \(m\) decreases, so the signed neck
contains its initial interval. Lemma~\ref{boot:envelope} supplies
the local scale \(w=C_\sigma\varepsilon\min(1,H)^\omega\).
Lemma~\ref{boot:closure-recovery} applies Theorem~\ref{win:statement}
on that scale and gives item~1.

\noindent\textbf{2. Scalar estimates.}
Apply \eqref{far:conversion} with the provisional constant \(2\mathcal K\)
to bound \(X\) in \(C^{4,\alpha_*}([-2,2])\).
The envelope gives \(w\lesssim\varepsilon_N X^\omega\) and
\(lw/H^3\lesssim X^{-\delta_0}\), so \eqref{boot:point} and
\eqref{boot:r} give the hypotheses of Proposition~\ref{forcing:bounds}
with the relaxed slopes. On the whole period \(\sup H\le\mathcal H_{\rm out}\)
from Lemma~\ref{boot:envelope}, and \(S\le L_1\mathcal H_{\rm out}^2/\varepsilon\);
thus \(S c_0^{-4}(\sup_{\mathcal Z^c}|E|+|E_c|)\lesssim\varepsilon\).
Since
\((\log\varepsilon_N)_\sigma=-\gamma_c-2p+M_1\),
\begin{equation}\label{boot:epsilon-decay}
 \varepsilon_N\le e_* v e^{-\gamma_c\sigma},\qquad
 v=m(0)^3/l(0),\qquad e_*=e^{4/5}.
\end{equation}
Here \(\int|p|\le3/20\) and \(\int|M_1|\le1/2\).
By \eqref{asm:initialscales} and the endpoint bound,
\(v\langle\widehat\Lambda\rangle^\nu\lesssim
\varepsilon e^{\gamma_c\sigma}\), where
\(\nu=3/\delta_0-1\) and \(\nu\gamma_0=\gamma_c\).
Consequently Proposition~\ref{forcing:bounds} gives the budgets
\eqref{boot:data-budgets} with decay rates \(2\gamma_c\) for the
velocity and modulation, and \(\kappa_I=\gamma_c>\mu\) for the tension error.
Proposition~\ref{sim:forced} and integration of \eqref{forcing:jets}
give item~2.

\noindent\textbf{3. Derivative estimates.}
Appendix~\ref{sup:section} improves the neck bounds by
integrating the differentiated equation along characteristics.
Off the neck the fixed-label derivative equations improve the
pointwise bounds in the short time allowed by \eqref{boot:t-range};
see \eqref{far:outer-threshold}. Lemma~\ref{far:lemma} improves
the fourth-derivative modulus on the whole period. This gives item~3.
\end{proof}

\subsection{Starting and closing the bootstrap}\label{boot:closure}

At time zero the jet bounds \eqref{boot:data-jets} already give
\eqref{asm:graded}. The slope gives comparability of \(w\) on unit
windows and \eqref{boot:weighted} on the lift. Proposition~\ref{red:local-closure}
at \(j=0\) and \eqref{red:closure2} therefore give
\(\|e\|_\infty\le b_e(1+|\mathcal T|/m)\), with
\(b_e=C_{R0}C_\sigma^2\varepsilon^2\le\min(10^{-3},\eta_p/32)\).
By \eqref{red:period}, \(|\mathcal T/m-q_0|\le q_0\|e\|_\infty\) for the
unforced data ratio \(q_0\) of \eqref{boot:data-q}. Since \(q_0<3/2\),
absorption gives \(|\mathcal T|/m\le q_0(1+b_e)/(1-b_eq_0)<2\), whence
\(\|e\|_\infty\le3b_e\) and
\(|p(0)|\le\eta_p/4+(1+q_0)3b_e<\eta_p/2\).
The other initial margins hold by construction.

Lemma~\ref{boot:tc} now starts the bootstrap. If its maximal
endpoint \(t_b\) satisfies \(t_b<T_*\), then \(m(t_b)>0\) and
\(\sigma(t_b)<\infty\). The length and drift equations give limits
\(l(t_b)>0\) and \(s_c(t_b)\), and the exterior gap exceeds \(b-m(0)\)
at positive times. Lemma~\ref{boot:tc-limit} extends the regular
neck chart to \(t_b\). By continuity all provisional bounds hold
there, and Proposition~\ref{boot:improvement} makes them strict.
In \eqref{hier:natural} the quotient extends continuously by zero
at equal labels, since \(a_4\) is Lipschitz and \(\alpha_*<1\).
Thus the bootstrap extends past \(t_b\), a contradiction.

\subsection{The limit at the singular time}\label{boot:limit}

By \eqref{boot:t-range} the time of positive existence satisfies
$T_*\leq\tau_m(0)/.9647$. If $m$ were bounded below, the global
hierarchy would give a uniform $C^4$ bound. Since $\alpha_*<1$,
this family is precompact in the little H\"older continuation
space $c^{3,\alpha_*}$ and all its limit points are positive.
Proposition~\ref{hier:lwp} consequently gives continuation, a
contradiction. Therefore $m\downarrow0$. For $\tau=T_*-t$ we obtain
\begin{equation}\label{asm:tau}
 \tau_m(t)=\int_t^{T_*}(1+p/\chi)\,dv,
 \qquad .9647\tau\leq\tau_m\leq1.0353\tau,
 \qquad \sigma\longrightarrow\infty,
 \qquad m/\tau\longrightarrow\chi_m.
\end{equation}
Here $\sigma\to\infty$ by the upper bound on $m$, and $p\to0$ by
the bootstrap. For any $\alpha\in(0,1)$ the initial datum is in
$c^{3,\alpha}$. Local uniqueness identifies the solutions on
common intervals, and positive-time smoothness continues the same
solution in each class up to $T_*$. The vanishing minimum rules
out a positive extension there.

Proposition~\ref{sim:forced} gives $l/\tau^{\delta_0}\to\lambda_*>0$,
where $\lambda_*=6^{-\delta_0}\lambda_L$, and a limiting label $s_*$
with $|s_c-s_*|=O(l e^{-\kappa_T\sigma})$.
The same proposition gives $X(\zeta,t)\to f(\zeta)$ locally uniformly.

\paragraph{The pinch point and the exterior.}
Put \(r(s)=\operatorname{dist}_{\mathbb T_S}(s,s_*)\).
On the neck, \(X=f(\Lambda)\gtrsim\langle\zeta\rangle^{1/\delta_0}\)
by the inverse-slope bound and \eqref{boot:data-f}. Since
\(l\asymp m^{\delta_0}\) and \(|s_c-s_*|=o(l)\), this yields,
for all late times,
\begin{equation}\label{boot:radius-lower}
 H(s,t)\ge c\big(\tau_m^{\delta_0}+r(s)\big)^{1/\delta_0}.
\end{equation}
Off the neck the same bound follows from \(H\ge b\) and \(r\le S/2\).
The scalar law and \eqref{boot:t-range} bound \(|H_t|\) uniformly.
Equation~\eqref{asm:graded} bounds the first five homogeneous jets.
Proposition~\ref{ext:eulerian-limit} thus gives uniform convergence
of the lift to \(z_\infty\), a positive exterior limit and a bounded
mean velocity there. Let \(z_*=z_\infty(s_*)\).

To locate the profile on its own axial scale, evaluate
\eqref{ext:label-velocity} at the \emph{fixed} label \(s_*\).
Set \(s=s_*+ly\) on the lift \(|y|<S/(2l)\), and write \(X_*=H(s,t)/m\).
After division by \(l/m^3\) the integrand is
\[
 \tfrac16 K_{s_*}(s_*+ly)X_*^{-3}
       \big(1-(\mathcal T/m)/X_*+e(s_*+ly,t)\big).
\]
Extended by zero, it is bounded by
\(C\langle y\rangle^{-3/\delta_0}\) by \eqref{boot:radius-lower}.
This is integrable because \(\delta_0<3\).
Locally \(X_*\to f\) since \((s_c-s_*)/l\to0\). Thus
\(H\to0\) at each fixed \(y\), and \eqref{boot:point} gives \(e\to0\)
there and at \(s_c\). Hence \(\mathcal T/m=q_\infty+p+e(s_c,t)\to q_\infty\).
For \(y\ne0\) the kernel tends to \(\operatorname{sgn} y\).
The limiting integrand is odd, so dominated convergence gives
\(z_t(s_*,t)=o(l/m^3)=o(\tau^{\beta_0-1})\). Integrating to \(T_*\)
gives \(z(s_*,t)-z_*=o(\tau^{\beta_0})\).

Finally, \(z_s=H^{-2}\) gives locally uniformly in \(y\)
\[
 \frac{z(s_*+ly,t)-z_*}{\lambda_*\tau^{\beta_0}}
 =o(1)+\frac{l}{m^2\lambda_*\tau^{\beta_0}}
           \int_0^y X_*(y',t)^{-2}\,dy' \longrightarrow \xi(y).
\]
These increasing maps have inverses converging locally uniformly
because \(\xi\) is strictly increasing and onto. Composing with
\(mX_*/\tau\to\chi_m f\) proves \eqref{eq:eulerian-profile} as the
Eulerian profile at \(z_*\). The exterior smoothing argument in
Section~\ref{ext:smooth-limit} uses \eqref{boot:t-range},
\eqref{boot:eone} and \eqref{asm:graded} to give the claimed
\(C^\infty_{\rm loc}\) convergence.

The dilation $h(z,t)\mapsto a h(z/a,t/a)$ with
$a=\varepsilon L/L_1$ gives period $L$. It is a homeomorphism on
the data space. For surface tension $\gamma$ and viscosity $\eta$
use normalized time $v_\eta t$, where $v_\eta=\gamma/\eta$.
The singular time, point and axial scale become
$(a/v_\eta)T_*$, $az_*$ and
$a^{1-\beta_0}v_\eta^{\beta_0}\lambda_*$, respectively. The minimum
is asymptotic to $\chi_m v_\eta$ times the physical time remaining.

This proves Theorem~\ref{thm:main}.

%% file: proof-analytic-inputs.tex
\section{Divergence and traction estimates}\label{an:section}

\begin{lemma}\label{an:divergence}
If $U\subset\R^3$ of diameter $d$ is star-shaped about every point of a
ball of radius $\rho$, divergence has a linear right inverse
$L^2_0(U)\to H^1_0(U;\R^3)$ of gradient norm $C(d/\rho)^{5/2}$.
The subscript on $L^2$ denotes zero integral. On a fixed positive $C^2$
periodic tube, divergence has a bounded right inverse $L^2\to H^1$.
\end{lemma}

\begin{proof}
Scale the ball to $B_1(0)$ and put $D=d/\rho$. For
$\omega\in C_c^\infty(B_1)$ of integral one and smooth compactly
supported $q$ of integral zero, set
\begin{equation}\label{an:bog-formula}
 \int Bq\cdot v=\int_0^1\iint q(y)\omega(z)(z-y)
                  \cdot v((1-t)y+tz)\,dy\,dz\,dt .
\end{equation}
The segments form a compact subset of $U$. Testing against a gradient
gives $\operatorname{div}Bq=q$ by integration in $t$.
Following \cite[\S\S1--2]{Duran12}, separate each component into products
$g(y)\phi(z)$ with $(g,\phi)=(q,z_i\omega)$ or $(y_iq,\omega)$.
For $t\le1/2$ the Fourier transform of a derivative has integrand
$i\xi_j\widehat\phi(t\xi)\widehat g((1-t)\xi)$. Put
$M=\sup_{\xi\ne0}|\xi|\int_0^\infty|\widehat\phi(t\xi)|\,dt<\infty$.
Weighted Cauchy--Schwarz bounds the squared $L^2$ norm of the integral by
\[
 M\int_0^{1/2}\int |\xi|\,|\widehat\phi(t\xi)|
             |\widehat g((1-t)\xi)|^2\,d\xi\,dt\le CM^2\|g\|_2^2,
\]
using $\zeta=(1-t)\xi$, $s=t/(1-t)$. For $t\ge1/2$ integrate in
$z$ first. The derivative kernel $t^{-4}(\partial_j\phi)((x-(1-t)y)/t)$
has bounded $L^2_x$ norm, giving $C\|g\|_1$. Since $|y_i|\le D$ and
$|U|\le CD^3$, the gradient bound follows. Truncating at $t=\epsilon$
gives compactly supported approximants bounded in $H^1_0$ by Poincar\'e.
Their distributional limit has the same bound. Smooth mean-zero
functions are dense by subtracting a fixed bump of integral one times the integral.
On a cut tube the map $F(y,z)=(h(z)y,z)$ from the straight cylinder
transports this inverse by $v\circ F=DF\,w/\det DF$, where
$\operatorname{div}w=(\det DF)q\circ F$. Testing against a gradient
proves the divergence identity. The $C^2$ map and inverse control the
$H^1$ norm, and the zero values at the ends give periodicity. A multiple of
$(x_1,x_2,0)/2$ lifts the mean.
\end{proof}

\begin{lemma}\label{an:korn}
On such a tube, or a bounded Lipschitz domain with the zero-boundary-value
inverse above, $\|v\|_{H^1}\le C(\|Dv\|_2+\|v\|_2)$. The constant is
uniform on images of a fixed convex cap under uniformly bounded $C^2$
maps with uniformly bounded $C^2$ inverses. On a fixed domain,
$\|v\|_{H^1}\le C\|Dv\|_2$ for $v$ orthogonal in $L^2$ to the rigid velocities.
\end{lemma}

\begin{proof}
Let $g=\partial_jv_i$ and test
$\partial_l g=\partial_lD_{ij}+\partial_jD_{il}-\partial_iD_{jl}$
against the divergence lift with zero boundary values of $g-\langle g\rangle$,
on the cut domain for a periodic tube. Integration by parts gives
$\|g-\langle g\rangle\|_2\le C\|Dv\|_2$. For a test function $\psi$
of integral one,
$\langle g\rangle=-\int v_i\partial_j\psi-\int(g-\langle g\rangle)\psi$.
Transport the lift as above and $\psi$ as a density for uniformity.
If the second inequality failed, unit $H^1$ fields with strain tending
to zero would converge along a subsequence in $L^2$ to a rigid field
by the derivative identity. Orthogonality and the first bound give a contradiction.
\end{proof}

\begin{lemma}\label{an:trace}
On a fixed $C^1$ chart, including the lateral wall of a tube segment,
$H^1$ functions have boundary values bounded in $L^2$.
\end{lemma}

\begin{proof}
In flattened collar coordinates cut off in the inward direction $s$.
Integration of $\partial_s|v|^2$ gives the bound
$2\|v\|_2\|\partial_s v\|_2$ for the squared boundary norm. Use the chart
Jacobians and density, extending across the ends for a segment.
\end{proof}

\begin{lemma}\label{an:bessel}
For $\nu=0,1$, $0<\delta<\pi/2$ and $|\arg z|\le\pi/2-\delta$,
\[
 I_\nu(z)=\frac{e^z}{\sqrt{2\pi z}}
    \left(1+\frac{1/8-\nu/2}{z}+O_\delta(|z|^{-2})\right)
 \quad(|z|\to\infty)
\]
with principal square root.
\end{lemma}

\begin{proof}
Extract the $\nu$th Fourier coefficient of $e^{z\cos\theta}$ by its
power series. Substitution $t=1-\cos\theta$ gives
$I_\nu(z)=e^z\pi^{-1}\int_0^2 e^{-zt}(1-\nu t)/\sqrt{t(2-t)}\,dt$.
On $[0,1]$ the factor $(1-\nu t)/\sqrt{2-t}$ equals
$2^{-1/2}(1+(1/4-\nu)t+O(t^2))$. Integrate the first two terms by
$\int_0^\infty e^{-zt}t^{s-1}\,dt=\Gamma(s)z^{-s}$. Since
$\Re z\ge|z|\sin\delta$, the remainder integral is $O_\delta(|z|^{-5/2})$
and the tails beyond one are exponentially small.
\end{proof}

\begin{lemma}\label{an:stokes}
Fix $\eta>0$, $0<\beta<1$ and an integer $m\ge-1$. Set $k=m+1$,
$j=\max(2,k+1)$, $Y_m=C^{m,\beta}$ for $m\ge0$, and $Y_{-1}=L^\infty$.
Take $V=Q=U$ for a fixed positive periodic $C^{j,\beta}$ tube $U$, or
$V=U\cap B_r$, $Q=U\cap B_R$ for concentric balls $0<r<R$ in an
interior or $C^{j,\beta}$ boundary chart. Suppose $(u,p)\in H^1(Q)\times L^2(Q)$
has divergence $d$ and, for tests supported away from artificial boundaries,
\[
 \int_Q S:\nabla v=\int_Q f\cdot v+\int_{\partial U\cap\overline Q} b\cdot v,
 \qquad S=2\eta D(u)-pI+\Phi .
\]
Then, with data norms on $Q$ and its physical boundary,
\begin{equation}\label{an:stokes-estimate}
 \|u\|_{C^{k+1,\beta}(\overline V)}+\|p\|_{C^{k,\beta}(\overline V)}
 \le C\big(\|f\|_{Y_m}+\|\Phi,d,b\|_{C^{k,\beta}}+\|u,p\|_{L^2(Q)}\big).
\end{equation}
Tuple norms are sums. Local constants depend only on $m,\beta,\eta,r,R$
and the graph bound. At $m\ge0$, little H\"older charts and data give
little H\"older solutions at the stated orders.
\end{lemma}

\begin{proof}
\emph{Flat domains.}
Start with smooth fields and data supported in a fixed ball of $\R^3$
or of $y=x_3\ge0$. Extend half-space volume data at order $a+\beta$ by
$\sum_{i=1}^{a+1}\lambda_i v(x',-iy)$, where
$\sum_i\lambda_i(-i)^n=1$ for $0\le n\le a$. Matching jets preserves
the norm. Single reflection suffices for bounded data.
For $F=f+\operatorname{div}\Phi+\eta\nabla d$ and $e=\xi/|\xi|$,
Fourier transformation of $-\eta\Delta v+\nabla\pi=F$, $\operatorname{div}v=d$ gives
\begin{equation}\label{an:flat-volume}
 \widehat v=\frac{(I-e\otimes e)\widehat F}{\eta|\xi|^2}
               -\frac{i\xi\widehat d}{|\xi|^2},\qquad
 \widehat\pi=\eta\widehat d-\frac{i\xi\cdot\widehat F}{|\xi|^2}.
\end{equation}
On $(f,\Phi,d)$ the velocity orders are $(-2,-1,-1)$ and the pressure
orders $(-1,0,0)$. At frequency $2^n$ the annular kernel of order $a$
is bounded by $C_N2^{(3+a)n}(1+2^n|x|)^{-N}$ by scaling and integration
by parts. Vanishing moments gain $2^{-(l+\beta)n}$ against a
$C^{l,\beta}$ Taylor remainder. Thus for $n\ge0$ the blocks of
$(\nabla^{k+1}v,\nabla^k\pi)$ are $O(2^{-\beta n})$ in supremum norm
per unit data norm, including the $O(2^{-n})$ bounded force contribution
at $k=0$. One more derivative costs $2^n$, so splitting increments at
$2^n|\Delta x|=1$ gives $C^\beta$. Low blocks sum by the kernel
supremum and compact support. Summing the kernel bound off zero gives
$C|x|^{-3-a}$ for $a=-2,-1,0$. Hence $v=O(|x|^{-1})$ and
$\nabla v,\pi=O(|x|^{-2})$ at infinity.

The residual traction $G=b-(2\eta D(v)-\pi I+\Phi)(-e_3)$ on the
plane therefore has bounded $C^{k,\beta},L^{6/5},L^2$ norms. A normal
cutoff tending to the half-space indicator gives this boundary value
in the weak equation by continuity of the stress. For $t=|\xi|>0$,
$\omega=\xi/t$, the homogeneous traction correction has tangential modes
\begin{equation}\label{an:flat-traction}
 \begin{aligned}
 \widehat w&=(A+yB)e^{-ty},& \widehat q&=ce^{-ty},\\
 A'&=(I-\omega\otimes\omega/2)\widehat G'/(\eta t),
 &A_3&=\widehat G_3/(2\eta t),\\
 c&=\widehat G_3-i\omega\cdot\widehat G',& B&=c(-i\omega,1)/(2\eta).
 \end{aligned}
\end{equation}
Primes denote tangential components. Momentum fixes $B$, divergence
gives $c=2\eta(tA_3-i\xi\cdot A')$, and the two traction equations give
$\widehat G'=\eta t(I+\omega\otimes\omega)A'$, $\widehat G_3=2\eta tA_3$.
For $l$ derivatives the annular kernel $L^1$ bounds are
$C_l2^{(l-1)n}e^{-c_12^ny}$ for $w$ and $C_l2^{ln}e^{-c_12^ny}$
for $q$, since rescaled frequency derivatives introduce only polynomial
factors in $2^ny$. The preceding increment split applies in all
directions. For $n<0$, Young's inequality on the plane gives
$\|G_n\|_\infty\le C2^{5n/3}\|G\|_{6/5}$, summable even at order $-1$.
The annuli reconstruct $G$ since $G\in L^2$.

Plancherel and normal integration bound
$\|\nabla w_n,q_n\|_2+\|w_n\|_6\le C2^{-n/2}\|G_n\|_2$
with a slightly enlarged data block. For the $L^6$ term use the
velocity factor $2^{-n}$, planar Bernstein $2^{2n/3}$ and normal
integration $2^{-n/6}$. The series sums by
$\|G_n\|_2\le C\min(2^{2n/3}\|G\|_{6/5},\|G\|_2)$.
Subtracting the constructed fields leaves a homogeneous pair $(V,P)$
with $V\in L^6$, $\nabla V,P\in L^2$. Test with $\chi_R^2V$, with
$\chi_R$ cutting off across $A_R=B_{2R}\setminus B_R$ and
$|\nabla\chi_R|\le C/R$. The error is at most
$C\|DV,P\|_{L^2(A_R)}\|V\|_{L^6(A_R)}\to0$. Thus $V$ is rigid and
$P$ constant, both zero by integrability.

\emph{Localization.}
Rotate to the tangent plane, scale by $\lambda$ and flatten by
$\Theta(y)=(y',y_3+a(\lambda y')/\lambda)$. The scaling factors for
$(p,f,\Phi,d,b)$ are $(\lambda,\lambda^2,\lambda,\lambda,\lambda)$.
On a fixed box $J=(D\Theta)^{-1}$ satisfies
$\|J-I\|_{C^{k,\beta}}\le C\lambda$ since $\nabla a(0)=0$ and $j\ge\max(2,k+1)$.
The transformed stress and divergence are
$(2\eta\operatorname{sym}(\nabla u J)-pI+\Phi\circ\Theta)J^{\mathsf T}$
and $\operatorname{tr}(\nabla u J)$, with unit volume Jacobian and
the surface Jacobian on $b$. Their solution-dependent errors in the
flux and divergence norms are $O(\lambda)\|\nabla u,p\|_{C^{k,\beta}}$,
absorbed by the flat estimate for supported pairs.

On nested half-boxes $Q_s=(-s,s)^2\times(0,s)$, $1\le s<t\le2$,
cut off to $Q_t$ by $\chi=1$ on $Q_s$. In physical coordinates
$(\chi u,\chi p)$ has total stress $\chi S$ with flux
$\chi\Phi-2\eta\operatorname{sym}(u\otimes\nabla\chi)$, force
$\chi f-S\nabla\chi$, divergence $\chi d+u\cdot\nabla\chi$ and
traction $\chi b$. Thus with $X_s$ the top norm and $Y_s$ its
$C^{k+1}\times C^k$ part, $X_s\le C(t-s)^{-N}(D+Y_t)$ for data norm
$D$ on $Q_2$. Indeed the force uses only $Y_m$ of the stress.
Finite reflection across the box faces followed by convolution at
scale $l$ gives $Y_t\le Cl^\beta X_t+Cl^{-A}\|u,p\|_2$ by the
H\"older increments and Cauchy--Schwarz on the kernel derivatives.
Choose $Cl^\beta(t-s)^{-N}=\theta$ and iterate on $s_i=2-2^{-i}$.
The resulting geometric series converges for $\theta 2^{N(1+A/\beta)}<1$,
and the smooth remainder $\theta^iX_2$ vanishes. Interior boxes use
the full-space bound. The graph norm and $R-r$ give a uniform box
size. Nearby pairs lie in a common box and separated pairs use the
supremum.

\emph{Weak solutions.}
Use a fixed smooth convex cap whose flat face contains the larger
patch. Apply the graph shear, cut off beyond the patch, and extend a
localized pair by zero using the preceding cutoff identity. In the
interior use the undeformed cap. Add $\rho u$ to momentum with smooth
$\rho\ge0$ supported off the target and positive on an open set.
Lemmas~\ref{an:divergence}--\ref{an:korn} give a bounded mixed inverse
$(H^1)^*\times L^2\to H^1\times L^2$. Indeed the Piola lift and an
affine field realize every divergence. Compactness gives shifted Korn
coercivity since a rigid field vanishing on $\{\rho>0\}$ is zero.
Lax--Milgram on solenoidal fields and testing against the lift recover
velocity and pressure.

On smooth caps with smooth data, cutoff tangential translations
$(y',y_3)\mapsto(y'+h\zeta(y),y_3)$ in flattened coordinates preserve
the domain for small $h$. Pulled-back mixed operators and data depend
smoothly on $h$ in norm by the Jacobian formulas. Differentiating the
inverse on $\{\zeta=1\}$ gives all tangential derivatives in
$H^1\times L^2$. Interior translations give all derivatives there.
At a boundary graph $N=(-\nabla a,1)$ the differentiated divergence
and momentum equations for pullbacks $U,P$ give
\[
 N\cdot\partial_3^2U=\partial_3(d\circ\Theta)-\sum_{i=1}^2\partial_i\partial_3 U_i,
 \qquad -\eta|N|^2\partial_3^2U+N\partial_3P=K .
\]
Here $K$ uses smooth data, at most one normal velocity derivative
and only tangential pressure derivatives. Dotting with $N$ recovers
$\partial_3P$, then $\partial_3^2U$. Normal differentiation and
induction give all higher derivatives in $L^2$, hence smoothness.

On the fixed cap the localized shifted data are $L^2$ in all four
slots and agree with the original data near the target. Cut off there,
reflect and mollify the inner data with uniform stated norms, including
the bounded force at $m=-1$. Approximate the outer data in $L^2$ by
smooth data supported off a smaller box. Mollify the graph with
uniform $C^{j,\beta}$ bounds and convergence in $C^2$, keeping the
shift zero on that box. The pulled-back operators converge in norm
by the Jacobian formulas. The right sides converge in the mixed data
space by the boundary estimate of Lemma~\ref{an:trace}. Inversion gives strong $H^1\times L^2$
convergence, while the local smooth estimate gives compactness through
the top integer orders. Its H\"older quotients pass to the weak limit.
A cover, lifted locally on periodic tubes, gives \eqref{an:stokes-estimate}.

For little H\"older charts and data at $m\ge0$, mollification converges
in their full norms. On common flattened boxes apply the estimate for
one graph to differences of approximants. The additional flux and
divergence are coefficient differences times solution factors uniformly
bounded on a larger box. These vanish in $C^{k,\beta}$ and the remainder
in $L^2$. The smooth pullbacks therefore converge in the top norms.
The chain rule and smooth approximation of the chart give the
little H\"older conclusion in physical coordinates.
\end{proof}

%% file: proof-elliptic.tex
\section{The instantaneous closure estimates}\label{el:section}

\subsection{Comparison at fixed tension}\label{el:ansatz}

Work in the units \(\gamma=\eta=1\). Put \(\rho=r/h\),
\(\langle v\rangle=2\int_0^1v(\rho)\rho\,d\rho\),
\(\iota=(1+a_1^2)^{-1/2}\) and \(\vartheta=\mathcal T/h\).
For \(X=h^d\widehat X(\rho,z)\), axial differentiation at fixed \(r\) gives
\(h^{1-d}\partial_zX=Z_d\widehat X\), where
\(Z_d=\mathcal D+da_1-a_1\rho\partial_\rho\) raises jet weight by one
by \eqref{red:jet}.

Write the comparison velocity as \(u_{a,z}=U(z)+v(\rho,z)\),
\(\langle v\rangle=0\), and \(u_{a,r}=L\). Set
\[
 b=hU',\quad B=b+Z_0v,\quad
 L=-\rho^{-1}\int_0^\rho yB(y)\,dy,\qquad
 P=hp_a=2\langle B\rangle+2\iota-\vartheta+\Pi,\quad\langle\Pi\rangle=0 .
\]
The integral enforces divergence zero and \(P\) gives the axial tension \(\mathcal T\)
by \eqref{red:tension}. Write \(f=\operatorname{div}\sigma_a\),
\(g=\sigma_a n+\kappa_h n\), where \(\sigma_a=2D(u_a)-p_a I\).
Since \(B=h\partial_z u_{a,z}\), the two momentum components and radial
wall traction are
\begin{align*}
 F_r=h^2 f_r&=\partial_\rho(\partial_\rho+1/\rho)L
                       +Z_{-1}Z_0 L-\partial_\rho P,\\
 F_z=h^2 f_z&=(\partial_\rho+1/\rho)\partial_\rho v+Z_{-1}(B-P),\\
 H=hg_r/\iota&=\big[-P+2\partial_\rho L-a_1(Z_0L+\partial_\rho v)\big]_{\rho=1}
                   +\iota-a_2\iota^3 .
\end{align*}
Differentiating the exact axial tension gives
\(\langle F_z\rangle=2hg_z/\iota\), by the sectional balance in \eqref{red:tension} and the identity \eqref{red:surface}, which gives
\((h\iota)'=hh'\kappa_h\). Thus cancelling the volume residual also
cancels axial traction.

For \(M=3,5\) start with \(b=v=\Pi=0\) and cancel the terms of
weights \(n=0,\ldots,M-1\) in order. Write \([\cdot]_n\) for the
homogeneous part, Taylor expanding \(\iota\) at \(a_1=0\).
Only \(F_r,H\) have even weights and only \(F_z\) has odd weights,
by the following recursion.
At even \(n\), add to \(\Pi\) the mean-zero primitive of \([F_r]_n\)
in \(\rho\). Recompute \(H\) and add \([H]_n/3\) to \(b\).
Indeed a change \(c\) in \(b\) changes \(L\) by \(-c\rho/2\),
\(P\) by \(2c\), and hence \(H\) by \(-3c\) at this weight,
without changing \([F_r]_n\). At odd \(n\), add the mean-zero
polynomial \(v_n\) with
\[
 v_n'(\rho)=-\rho^{-1}\int_0^\rho y[F_z]_n(y)\,dy .
\]
Its radial Laplacian cancels \([F_z]_n\). Its contributions to \(B,L,P,H\) have higher weight. The radial fields \(L,F_r\) are
odd in \(\rho\), and \(v,B,P,F_z\) are even, so all radial primitives
are regular at the axis. These operations are affine in \(\vartheta\).

The first three steps give
\[
 b_0=(\vartheta-1)/3,\qquad
 v_1=(4\vartheta-5)a_1(\rho^2-1/2)/12,\qquad
 -3b_2=((3+\vartheta)a_2+(1-3\vartheta)a_1^2)/4 .
\]
The mean is \(U\), so \(E^{(M)}/h=\vartheta-1-3b\) is exactly
\(E_2^*/h\) at \(M=3\) and differs from it by a weight-four
polynomial at \(M=5\). The actual pressure retains \(2\iota\)
unexpanded. All coefficients are periodic and integrating \(U'=b/h\)
produces at most an axial translation per period.

The polynomials \(b,\Pi\) end at weight \(M-1\), and \(v\) at \(M-2\). Thus \(B,L\) involve jets through \(M-1\), the wall stresses through
\(M\), and the bulk residuals through \(M+1\). For \(s=s_{\nu,M+1}\le1\),
a monomial of weight \(w\) has size at most \(s^{\min(w,\nu)}\), since
\(\sum\min(j,\nu)\ge\min(\sum j,\nu)\) over its factors.
Taylor's formula bounds the omitted terms in powers of \(\iota\)
by \(C|a_1|^{2\lceil M/2\rceil}\). Consequently, with
\(\mathfrak a=h\|f\|_{L^2(D(z))}\), \(\mathfrak b=h|g|_{r=h}\),
\begin{equation}\label{el:residual-bound}
 \mathfrak a+\mathfrak b\le C(1+|\vartheta|)s^{\min(M,\nu)} .
\end{equation}
Here \(D(z)\) is the section disk. At \(M=3\) the weight-zero
gradient is \(qL_0\), where \(q=b_0/h\) and
\(L_0=\operatorname{diag}(-1/2,-1/2,1)\), since
\([L]_0=-b_0\rho/2\). The remaining normalized gradient terms have
positive weight and jet index at most three, whence
\begin{equation}\label{el:grad-ansatz}
 h|\nabla u_a-qL_0|\le C(1+|\vartheta|)s_{2,4},
 \qquad h^2q'=a_1(1-2\vartheta)/3
\end{equation}
when \(s_{2,4}\le1\).

\subsection{Strain, pressure and axial screening}\label{el:sv}

Write \(S(c)\) for the tube slab \(|z-c|<h_c=h(c)\). For
\(\delta=\max(\|h_z\|_\infty,\|hh_{zz}\|_\infty)\le1/40\) and
an axisymmetric swirl-free field \(w\) with axial mean \(w_S\) there,
\begin{equation}\label{el:kornlocal}
 h_c^{-1}\|w-w_S e_z\|_2+\|\nabla w\|_2\le C\|Dw\|_2 .
\end{equation}
Scale to \(h_c=1\). The maps \((y',z)\mapsto(h(z)y',z)\) and their
inverses have uniform \(C^2\) bounds, so the divergence lift and Korn
bound of Lemmas~\ref{an:divergence} and~\ref{an:korn} are uniform.
If the claimed estimate failed, a mean-subtracted sequence of unit \(H^1\) norm and vanishing
strain would, after pullback, converge weakly in \(H^1\) and strongly
in \(L^2\) along a subsequence of maps converging in \(C^1\). Its limit
on the limiting slab is rigid, hence an axial translation by symmetry,
and zero by its mean. The uniform Korn bound contradicts normalization.
The same proof gives a constant depending on \(K\) on any unit slab
with \(9/10\le h\le11/10\) and \(\|h\|_{C^2}\le K\).

On \(S_a=\{|x'|<h(z),\ |z|<a\}\), \(1/2\le a\le3/2\), with
\(9/10\le h\le11/10\) and \(|h'|\le1/40\), a weak traction pair
with body force \(F\) and lateral traction \(G\) satisfies
\begin{equation}\label{el:pressure}
 \|p\|_2\le C(\|Dw\|_2+\|F\|_2+\|G\|_{L^2(\partial_{\rm lat}S_a)}) .
\end{equation}
To see star-shapedness about \(B_{1/4}\), observe that at fraction \(t\)
toward \(x\) the radius is at least \(h(x_z)-2(1-t)/40\), exceeding
\(th(x_z)+(1-t)/4\) for \(t<1\). A smooth axial bump \(\zeta\) of integral
one in \((-1/4,1/4)\) gives \(v_0=(x',0)\zeta/(2\pi h^2)\) with divergence
of integral one. For any \(b\in L^2\), lift \(b-(\int b)\operatorname{div}v_0\)
by Lemma~\ref{an:divergence} and add \((\int b)v_0\). The resulting
lift has zero values on the end disks and \(H^1\) norm \(C\|b\|_2\). Test with the
lift of \(p\), using the lateral boundary estimate and symmetry averaging.

For \(W=u-u_a\), \(p=p_u-p_a\) put \(S=2D(W)-pI\).
Equality in \eqref{red:tension} gives \(\int_{D(z)}S_{zz}=0\). In the weak error identity
\(\int S:\nabla\varphi=\int f\cdot\varphi-\int_{\Sigma_h}g\cdot\varphi\),
test with \(\psi V\), where \(V=W-az e_z\) is periodic after subtracting
the axial drift. On the periodic lift take
\(\psi=e^{-\mu d(z,z_0)}\), \(0<\mu\le1/400\), by using its periodization
on one period. The weight and derivative have summable translates since
\(h\) is positive and bounded. Then
\[
 2\int\psi|DW|^2=\int\psi f\cdot V-\int_{\Sigma_h}\psi g\cdot V
                     -\int\psi' S e_z\cdot V .
\]
The first two terms together permit subtraction of any axial function
from \(V\) by \(\langle F_z\rangle=2hg_z/\iota\). The last permits the same
subtraction by zero axial tension, which also cancels the derivative of the drift.

Tile the line by successive intervals \(I_j\) of length \(h_j=h(z_j)\)
centered at \(z_j\), matching endpoints via the increasing bijections
\(z\mapsto z\pm h(z)/2\). The doubled intervals containing \(z\) have \(h_j\asymp h(z)\), with disjoint inner
intervals inside \((z-Ch(z),z+Ch(z))\), so their number is bounded.
Let \(X_j=\|DW\|_{L^2(S(z_j))}\) and
\(Y_j^2=\int_{2I_j}(\mathfrak a^2+\mathfrak b^2)\,dz\).
Subtract the slab axial mean from \(W\) on \(I_j\). Its volume and wall
norms are bounded by \(Ch_jX_j\) and \(Ch_j^{1/2}X_j\), by
\eqref{el:kornlocal} and the scaled boundary estimate. Rescaling \eqref{el:pressure}
gives \(\|p\|_{L^2(S(z_j))}\le C(X_j+Y_j)\), since
\(h_j\|f\|_2+h_j^{1/2}\|g\|_{L^2(\partial_{\rm lat}S(z_j))}\le CY_j\).
Thus the contribution of \(I_j\) is bounded by
\(C\sup_{I_j}\psi[X_jY_j+\mu X_j(X_j+Y_j)]\), using \(h|\psi'|\le\mu\psi\).
The ratio of the maximum and minimum weights on a doubled tile is bounded by \(e^{2\mu/(1-\delta)}\).
Summation and Cauchy--Schwarz give \(2I\le C_0\mu I+C_1\sqrt{IJ}\), where
\begin{equation}\label{el:sv-energy}
 I=\int\psi|DW|^2\le C_1^2J,\qquad
 J=\int\psi(\mathfrak a^2+\mathfrak b^2)\,dz,\qquad
 0<\mu\le\mu_C=\min(1/400,(1+C_0)^{-1}).
\end{equation}
If \(4\delta\le\mu\), then \(h/h_0\le e^{\delta d}\),
\(h_0=h(z_0)\). Taking out the squared weighted supremum and integrating
in signed natural distance \(\int_{z_0}^z h^{-1}\), with remaining
decay at least \(\mu/2-\delta\ge\mu/4\), gives
\begin{equation}\label{el:local-energy}
 h_0^{-1}\int_{S(z_0)}|DW|^2
 \le C\mu^{-1}\sup_z\big[e^{-\mu d(z,z_0)/4}(\mathfrak a+\mathfrak b)\big]^2 .
\end{equation}
Indeed the weight is bounded below on \(S(z_0)\) since \(d\le1/(1-\delta)\).

\paragraph{Window energy.}
Suppose \(\rho_*/2\le h\le2\rho_*\) on \(|z-z_c|<M\rho_*\),
\(M\ge1\), and \(s_{2,4}\le1\) on the period. Write \(W_M\) for this
window, \(\Psi_M=\sup_{W_M}(1+|\vartheta|)s_{2,4}\), and
\[
 \mathcal E_M=\sup_{|z_0-z_c|<(M+2.01)\rho_*}\ 
   \sup_z e^{-\mu d(z,z_0)/4}(1+|\vartheta|)s_{2,4}^2 .
\]
Use the cubic comparison and \(4\delta\le\mu\le\mu_C\). Every inner tile
meeting the window has \(h_j\le2\rho_*/(1-\delta/2)<2.01\rho_*\).
Its centre therefore enters \(\mathcal E_M\), and their disjoint lengths
sum to at most \(2(M+2.01)\rho_*\). By \eqref{el:kornlocal},
\eqref{el:local-energy} and \eqref{el:residual-bound} with \(\nu=2\),
the integral of \(|\nabla W|^2\) is at most
\(C(M+3)\rho_*\mu^{-1}\mathcal E_M^2\).
The radius bounds and \eqref{el:grad-ansatz} give
\(\rho_*|q-q(z_c)|\le CM\Psi_M\) and
\(\rho_*|\nabla u_a-qL_0|\le C\Psi_M\). Thus
\begin{equation}\label{el:window-energy}
 \rho_*^{-1}\int_{W_M}|\nabla u-q(z_c)L_0|^2
 \le C\big(M^3\Psi_M^2+(M+3)\mu^{-1}\mathcal E_M^2\big).
\end{equation}

\subsection{Local closure}\label{el:c5}

\begin{lemma}\label{el:c51}
On \(S_1\) let \(9/10\le h\le11/10\), \(s\ge1\) integral, \(0<\beta<1\),
and \(\|h\|_{C^{\max(2,s),\beta}}\le K\). Suppose the swirl-free
axisymmetric weak solution has body force \(F\), divergence \(q\), and
total traction \(g=(2D(W)-pI+\Phi)n\), with the flux \(\Phi\) included
in the weak stress. Then
\begin{equation}\label{el:c5-estimate}
 \|\nabla W,p\|_{C^{s-1,\beta}(S_{1/2})}
 \le C_{s,\beta,K}\big(\|DW\|_{L^2(S_1)}+\|F\|_Y
                            +\|\Phi,q,g\|_{C^{s-1,\beta}}\big),
\end{equation}
where \(Y=L^\infty\) for \(s=1\) and \(Y=C^{s-2,\beta}\) otherwise.
Traction norms use the lateral polar components.
\end{lemma}
\begin{proof}
Average the vector and tensor data equivariantly over \(O(2)\) and
the polar traction components around each circle. This preserves
the bounds and the weak identity on symmetric tests. Averaging tests
gives the full weak identity. Subtract the axial mean. The unit-slab Korn bound gives
\(\|W\|_{H^1}\le C_K\|DW\|_2\). For the pressure test of
\eqref{el:pressure} transport the zero-mean divergence lift from
the fixed cylinder by Piola. Its norm is controlled by
\(K\), and the additional stress contributes at most
\(C_K\|\Phi\|_2\) to the pressure bound.
Lemma~\ref{an:stokes} at \(m=s-2\) now applies on interior balls
and side charts \(x_1=(h(z)^2-x_2^2)^{1/2}\) after horizontal rotation.
They cover \(S_{1/2}\) with uniform smaller radii, controlling larger
separations by the supremum.
\end{proof}

For the quintic comparison put \(M=5\), \(m=3\). Scale the slab \(S(z_0)\) by \(h_0\), writing \(\xi=(z-z_0)/h_0\),
\(\widetilde h=h/h_0\). The residuals acquire factors \(h_0^2,h_0\).
Radial parity makes the bulk terms Cartesian polynomials on a fixed
larger disk. Their axial coefficients and the wall coefficients are
sums of \((h_0/h)^d G\), with \(G\) of weight at least \(M\) in the
Taylor expansion and affine in \(\vartheta\). Each
\(\partial_\xi\) replaces \(G\) by \((\mathcal D-da_1)G\) and \(d\)
by \(d+1\), gaining weight and using at most one further jet.
Suprema through orders \(m+1\) in volume and \(m+2\) on the wall
therefore bound the \(C^{m,\alpha},C^{m+1,\alpha}\) data norms by
\(CB_{M+m+2}^{(\min(M,\nu))}(z_0)\). The chart derivatives obey
\(\partial_\xi^j\widetilde h=(h_0/h)^{j-1}a_j\), so the same
hypotheses control its \(C^{m+2,\alpha}\) norm. Apply
\eqref{el:c5-estimate} with \eqref{el:local-energy} and
\eqref{el:residual-bound}. Subtract \(W(0,z_0)\), an axial translation,
and integrate the gradient along a radius and the axis to bound the
subtracted field. Composing with
\(\xi\mapsto(\widetilde h(\xi)y,\xi)\), \(|y|\le1\),
controls both its boundary value on the lateral surface and its disk average. Thus \eqref{red:trace}
gives on \(|\xi|<1/2\)
\begin{equation}\label{el:closure-comparison}
 \left\|(E-E^{(M)})/h\right\|_{C^{m+1,\alpha}(d\xi)}
 \le C\left(\mu^{-1/2}A_{\mu,M+1}^{(\min(M,\nu))}(z_0)
                   + B_{M+m+2}^{(\min(M,\nu))}(z_0)\right).
\end{equation}
The iterates of \(\mathcal D=\widetilde h\partial_\xi\) through order
\(m+1\) have bounded Lipschitz coefficients, giving the same bound for
the homogeneous derivatives and their top H\"older quotient.

%% file: proof-window.tex
\section{The local derivative estimates}\label{win:section}

\subsection{The graph velocity at fixed tension}

Fix \(R\in[1/2,2]\), \(|\mathcal T|\le K\) and the corresponding strain
\(e=(\mathcal T-R)/(3R^2)\). For a graph \(h=R+w\) straight outside
\([-M,M]\), let \(u\) be the capillary velocity with \(D(u-U),p-P_U\in L^2\),
where \((U,P_U)\) is the stretching solution of Section~\ref{red:regularity}. With \(m_u\) the section mean of \(u_z\) and boundary values
evaluated on \(r=h(\zeta)\), put
\begin{equation}\label{win:operator}
 \mathcal V(h)=u_r-h'(u_z-m_u),\qquad
 \mathcal V_1(h)=\mathcal V(h)+eh/2 .
\end{equation}
Constant background stress and uniqueness modulo axial translations
make \(\mathcal V\) translation equivariant, and \(\mathcal V_1(R)=0\).
Disc integration of divergence gives \(m_u'=-2\mathcal V(h)/h\).
Hence in the frame with \(m_u(0)=0\) the graph velocity is
\begin{equation}\label{win:frame}
 G_{\rm fr}(h)=\mathcal V(h)-e\zeta h'+\beta_h h',\qquad
 \beta_h(\zeta)=\int_0^\zeta (2\mathcal V_1(h)/h)(z)\,dz .
\end{equation}
Differentiating axial translations gives the chain rule
\begin{equation}\label{win:partitions}
 \partial_\zeta^j\mathcal V(h)=\sum_{\pi}D^{|\pi|}\mathcal V(h)
                   [h^{(|B|)}]_{B\in\pi},
\end{equation}
summed over partitions of \(\{1,\ldots,j\}\).

\begin{proposition}\label{win:operator-estimates}
Fix \(0<\sigma<1\), an integer \(k\ge1\), and \(M\ge1\). Let \(I_d\) have
radius \(d\) and write \(\|\cdot\|_a=\|\cdot\|_{C^a(\mathbb R)}\).
For \(w\) and directions supported in \([-M,M]\) with
\(\|w\|_{2+\sigma}\le r_M/4\), \(r_M=c_0(1+M)^{-3/2}\), the following hold with
\(P_*=C_*(1+M)^{p_*}\) and constants depending only on \(K,k,\sigma\).
\begin{enumerate}
\item[(a)] \(\mathcal V\) is analytic into \(C^{1+\sigma}\), with
\(\|D^m\mathcal V(h)[f_i]\|_{1+\sigma}\le P_*\prod_i\|f_i\|_{2+\sigma}\)
for \(1\le m\le k+2\). Its cylinder derivative is the multiplier
\(A_{R,e}=R^{-1}\Omega(RD)+e(B_e(RD)-1/2)\) of \eqref{win:lin:radial-symbol}.
\item[(b)] For \(w\in C^{3+\sigma}\), \(\|(D\mathcal V(h)-A_{R,e})f\|_\sigma\le
 P_*\|w\|_{3+\sigma}\|f\|_{1+\sigma}\) for smooth \(f\).
\item[(c)] For \(1\le m\le k+2\), if one direction vanishes on \(I_d\), then
\(\|D^m\mathcal V(h)[f_i]\|_{C^\sigma(I_{d/2})}
 \le P_*e^{-c_*d}\prod_i\|f_i\|_{2+\sigma}\).
\end{enumerate}
\end{proposition}

\subsection{Stokes estimates on a long tube}\label{win:lin:tubes}

Normalize the cylinder radius to one. Assume \(.9\le h\le1.1\),
\(|h'|,|hh''|\le1/40\), and use \(O(2)\)-equivariant fields.

\begin{lemma}\label{win:lin:decay}
For a homogeneous Stokes pair with zero traction and zero axial tension
on \([a,b]\), let \(E(d)\) denote its strain energy on
\([a+d,b-d]\). Then \(E(d)\le\theta^{\lfloor(d-1)/3\rfloor}E(0)\)
for \(1\le d\le(b-a)/2\), with absolute \(0<\theta<1\).
\end{lemma}
\begin{proof}
Test with \(\chi w\), where \(\chi\) rises linearly from zero to one
on \([a+d,a+d+1]\) and falls on the reflected ramp.
The resulting error is \(-\int\chi'(2Dw-qI)e_z\cdot w\).
Zero axial tension permits subtracting an independent axial translation
on each ramp. The slab Korn and pressure estimates
\eqref{el:kornlocal}, \eqref{el:pressure} bound this error by
\(C(E(d-1)-E(d+2))\), using the one-unit enlargements of the ramps.
The left side dominates \(2E(d+2)\). Iterate from \(d=2\) in steps
of three and use monotonicity. For radius \(R\) measure lengths in units of \(R\).
\end{proof}

Consider square-integrable data on the infinite tube, with body
and lateral loads \(F,G\) supported
in \(|z|\le M\), \(M\ge1\), with \(\int F_z+\int G_z=0\).
For divergence \(d\) and flux load \(-\int\Psi:\nabla v\) on a test field \(v\), the solution with \(w\in H^1_{\rm loc}\) and \(Dw,q\in L^2\)
is unique modulo axial translations and satisfies
\begin{equation}\label{win:lin:energy-inverse}
 \|\nabla w\|_2+\|q\|_2\le C\big((1+M)(\|F\|_2+\|G\|_2)
                                  +\|d\|_2+\|\Psi\|_2\big).
\end{equation}
Indeed the mean translations on overlapping unit-scale slabs spaced by
\(1/2\) differ by at most the two local strain norms times \(C\)
by \eqref{el:kornlocal}. Telescoping by Cauchy--Schwarz and summing
local Korn and boundary-value estimates gives a global gradient bound by strain
and bounds the bulk and wall norms on \([-M,M]\) by
\(C(1+M)\|Dw\|_2\) after subtracting the central translation.
The strain quotient is complete by local \(H^1\) convergence.
Summing the end-zero lifts of \eqref{el:pressure} on disjoint unit
slabs and averaging under \(O(2)\) gives a bounded divergence inverse.
Lift \(d\), apply Riesz representation on the solenoidal quotient to
the compatible load, and compose the residual with that inverse to
recover \(q\in L^2\). For uniqueness the homogeneous axial tension
is constant by testing with \(\varphi(z)e_z\) and square integrable, hence zero.
Lemma~\ref{win:lin:decay} on expanding intervals gives zero strain,
and \eqref{el:pressure} gives zero pressure.

\begin{lemma}\label{win:lin:inf}
If \(h=1\) outside \([-M,M]\), the unique capillary solution
normalized by \(m_u(0)=0\) with \(D(u-U),p-P_U\in L^2\), where
\(U=e(-re_r/2+ze_z),\ P_U=1-e,\ e=(\mathcal T-1)/3\), has axial tension \(\mathcal T\) and
\begin{equation}\label{win:lin:infenergy}
 \|D(u-U)\|_2\le C(1+M)^{3/2}(1+|\mathcal T|)\|h-1\|_{C^2}.
\end{equation}
\end{lemma}
\begin{proof}
The residual traction is \((1-\kappa)n-3en_ze_z\). Its axial integral
is \(2\pi[-h^2/2+h/(1+h'^2)^{1/2}+3eh^2/2]_{-M}^M=0\).
Its supremum is \(O((1+|\mathcal T|)\|h-1\|_{C^2})\).
Apply \eqref{win:lin:energy-inverse}. On the straight ends the
difference of the constant tension from \(\mathcal T\) belongs to \(L^2(dz)\).
\end{proof}

\subsection{The cylindrical multipliers}\label{win:lin:symbol}

For unit radial displacement of frequency \(x>0\), varying normal and
curvature gives traction \((1-x^2,3eix)\) at radius one.
Writing \(I_j=I_j(xr)\), the amplitudes of \(u_r,u_z,p\) that are
regular at \(r=0\) are
\[
 CI_1+PrI_0/2,\quad i(C+P/x)I_0+iPrI_1/2,\quad PI_0 .
\]
Substitution using \(I_0'=I_1,\ I_1'=I_0-I_1/(xr)\) verifies
momentum and divergence. At \(r=1\) the traction equations have
rows \((2(xI_0-I_1),xI_1)\), \((2xI_1,xI_0+I_1)\) and right side
\((1-x^2,3ex)\). Solving gives boundary value of the radial component \(\Omega+eB_e\), where
\begin{equation}\label{win:lin:radial-symbol}
 \mathcal B=x^2(I_0^2-I_1^2)-I_1^2,\quad
 \Omega=\frac{(1-x^2)I_1^2}{2\mathcal B},\quad
 B_e=\frac{3x(x(I_0^2-I_1^2)-I_0I_1)}{2\mathcal B}.
\end{equation}
Scaling the displacement by \(1/R\), the frequency and strain by
\(R\), and adding the variation \(-e/2\) of the boundary value of the base velocity gives
\(A=m(D)\), \(m(k)=R^{-1}\Omega(Rk)+e(B_e(Rk)-1/2)\).

The ratio \(u=I_1/I_0\) is the mean of \(\cos\theta\) under density
proportional to \(e^{x\cos\theta}\) by Lemma~\ref{an:bessel}.
Its derivative is the variance, so \(0<u'<1\).
Since \(u(0)=0\) and \(u'=1-u/x-u^2\),
\(\mathcal B/I_0^2=x^2u'+u(x-u)>0\).
The even symbols extend across zero by their
series, with \(\mathcal B/x^2\to3/4,\ \Omega(0)=1/6,\ B_e(0)=1\).

\begin{lemma}\label{win:lin:kernel}\label{win:multiplier}
Uniformly for \(1/2\le R\le2,\ |e|\le K_e\), the kernel of \(A\)
satisfies \(|K^{(j)}(z)|\le C_j|z|^{-2-j}e^{-c_4|z|}\) off zero.
For \(0<\sigma<1\), \(A:C_b^{1+\sigma}\to C_b^\sigma\), and
\begin{equation}\label{win:lin:comm}
 \|[\chi,A]f\|_{C^\sigma}\le C\|\chi'\|_{C^2}\|f\|_{C^\sigma}.
\end{equation}
For \(f\) vanishing within distance \(d\) of \(\operatorname{supp}\chi\)
the right side may be replaced by
\(C\|\chi\|_{C^1}(1+d^{-2})e^{-c_4d}\|f\|_\infty\).
\end{lemma}
\begin{proof}
With \(c=e^k/\sqrt{2\pi k}\), Lemma~\ref{an:bessel} gives
\(\mathcal B/c^2=k+O(1)\) and
\((k(I_0^2-I_1^2)-I_0I_1)/c^2=O(k^{-1})\) in the right sector
\(|\arg k|\le\pi/4\). Thus \(\Omega+k/2=O(1),\ B_e=O(k^{-1})\).
Evenness covers the left sector. Compactness and real-axis positivity
give a common holomorphic strip. Cauchy's estimate in sector discs
there gives \(\partial_k^l(m\pm k/2)=O(\langle\Re k\rangle^{-l})\)
on the respective half-strips. Hence \(\partial_k^{j+2}(k^jm)\in L^1\)
uniformly on narrower horizontal lines, since differentiation kills
the leading polynomial. Shifting its Fourier inversion by
\(ic_4\operatorname{sgn}z\) bounds \(z^{j+2}K^{(j)}\) as claimed.
Integrating \(K,K'\) outside \(|z|<d\) bounds \(Af\) in \(C^1\) on intervals at distance \(d\) from the support, giving the distant-support estimate. The dyadic estimate
\eqref{evo:lp} on the line gives the mapping property and bounds
\((im')(D)\) on \(C_b^\sigma\). In the commutator expand
\(\chi(x)-\chi(x-z)=z\chi'(x)+z^2r(x,z)\).
The first term gives \(\chi'(im')(D)f\). For the second integrate
using \(z^2K\in L^1\) and \(\sup_z\|r(\cdot,z)\|_{C^1}\le C\|\chi'\|_{C^2}\).
\end{proof}

\begin{lemma}\label{win:lin:evolution}
On \(J\subset[-1,0]\) ending at zero let \(R,e\) be measurable in
the above ranges. Set \(\lambda(s)=\exp\int_0^se\),
\(\Theta_sf(y)=f(\lambda(s)y)\). In this coordinate
\(A(s)-e(s)z\partial_z\) becomes \(A_y(s)=\Theta_sA(s)\Theta_s^{-1}\), whose propagator has symbol
\(\mu_{s,r}(k)=\exp\int_r^s m_v(k/\lambda(v))\,dv\).
It preserves bounded \(C^\sigma,C^{1+\sigma}\) norms uniformly and
for bounded spatially \(C^\sigma\), pointwise time-measurable forcing,
\begin{equation}\label{win:lin:maxreg}
 \Big\|\int_{s'}^s\mu_{s,r}(D)F(r)\,dr\Big\|_{1+\sigma}
 \le C\sup_J\|F\|_\sigma .
\end{equation}
\end{lemma}
\begin{proof}
Since \(\lambda'=e\lambda\) a.e., transport cancels and dilation
preserves the kernel bounds with fixed losses. On \(|k|\asymp N=2^j\),
\(|\mu|+N|\partial_k\mu|\le C(1+N(s-r))e^{-cN(s-r)}\).
Thus \eqref{evo:annular} gives uniform block bounds and gains
\(N^{-1}\) upon integration, with bounded low block on \(J\).
The band convolutions are measurable by Fourier inversion and
joint measurability of \(F\), and summable since \(\sigma>0\).
\end{proof}

\subsection{Comparison at fixed axial tension}\label{win:lin:replace}

\begin{lemma}\label{win:lin:localization}
Assume (D1)--(D4), \(M>20\) and \(\epsilon M\) sufficiently small.
Use the coordinates \(s=\tau,\zeta\) of \eqref{red:window} and a smooth cutoff \(\chi\) supported in \((-1,1)\), equal to one on
\([-1/2,1/2]\). Set \(R=b(0,s)\), \(\chi_M=\chi(\cdot/M)\) and \(b^\sharp=R+\chi_M(b-R)\). Let \(u^\sharp\)
be the solution of Lemma~\ref{win:lin:inf} for this graph at axial tension
\(\widetilde{\mathcal T}\), and \(d=\widetilde u-u^\sharp\), both velocities
normalized to central section mean zero. On \(|\zeta|\le M/4\),
\begin{equation}\label{win:lin:remeq}
 b_s=G_{\rm fr}(b^\sharp)+\mathrm{Rem},\qquad
 \mathrm{Rem}=(d_r-b'd_z)|_{r=b} .
\end{equation}
For \(4\le m\le9\), \(0<\sigma\le\alpha\), \(0<\rho\le M/4-5\),
assume \(\|b\|_{C^{m+1+\sigma}([-\rho-4,\rho+4])}\le L\). Then
\begin{equation}\label{win:lin:rem}
 \|\mathrm{Rem},m_d\|_{C^{m+\sigma}([-\rho,\rho])}
 \le C_{m,\sigma}(L)(1+K)(1+K_E)M^{7/2}e^{-c_1M}\epsilon,
 \qquad c_1=\tfrac1{48}\log(1/\theta).
\end{equation}
\end{lemma}

\begin{proof}
By (D2), \(|b-R|\le M\epsilon\) and the cutoff product gives
\(\|b^\sharp-R\|_{3+\sigma}\le C M\epsilon\). Scaling by
\(R\in[1/2,2]\), \eqref{win:lin:infenergy} and (D4) bound the strain
norm of \(d\) on \(|\zeta|<M/2\) by \(C(1+K)(1+K_E)M^{5/2}\epsilon\).
Here the graphs and tensions agree, so \(d\) has homogeneous traction
and zero axial tension, and subtracting graph velocities gives
\eqref{win:lin:remeq}. Lemma~\ref{win:lin:decay} adds the factor
\(Ce^{-c_1M}\) on \(|\zeta|<M/4\), since the discarded width is at
least \(M/8\) in radius units and strain is measured in \(L^2\).

On segments scaled by their central radius the profile is within
\(4\epsilon\) of one in \(C^1\). Their half-lengths are at most two.
Thus \eqref{el:c5-estimate} bounds \(\nabla d\) in \(C^{m-1+\sigma}\)
on each inner half-segment centred in \([-\rho,\rho]\) by
\(Q=C_{m,\sigma}(L)(1+K)(1+K_E)M^{5/2}e^{-c_1M}\epsilon\).
The central axial mean vanishes and \(d_r=0\) on the axis.
Integration along radii and the axis gives \(\|d\|_\infty\le CMQ\).
Composing with \((y,\zeta)\mapsto(b(\zeta)y,\zeta)\) and averaging
on the unit disc bounds \(m_d\) by \(CMQ\) in \(C^{m+\sigma}\).
The same bound holds for the boundary values and their product with \(b'\).
Pairs less than \(1/4\) apart share an inner segment, and larger
separations use the supremum.
\end{proof}

\subsection{Proof of Proposition~\ref{win:operator-estimates}}\label{win:pstar:proof}

Pull the disturbance \((u-U,p-P_U)\) back to \(B_R\times\mathbb R\) by
\(\Theta(y',z)=(hy'/R,z)\), obtaining \((V,Q)\). Put \(J=(D\Theta)^{-1}\),
\(N=\sqrt{1+h'^2}\) and \(S_U=\operatorname{diag}(-1/R,-1/R,-1/R+3e)\).
The transformed divergence, weak stress and wall load are respectively
\[
 \operatorname{tr}(\nabla VJ),\qquad
 (h/R)^2(2\operatorname{sym}(\nabla VJ)-QI)J^t,\qquad
 (hN/R)(-\kappa_h I-S_U)n .
\]
Its axial integral vanishes since \(\kappa_h h h'=(h/N)'\) and \(h=R\) at both ends.
For compatible flux, divergence and wall data supported in \(|z|\le M+1\),
\eqref{win:lin:energy-inverse} and Lemma~\ref{el:c51} on overlapping
unit-scale slabs bound \(X=\|(\nabla V,Q)\|_{L^2\cap C^\sigma}\) by
\(C(1+M)^{3/2}\) times their \(C^\sigma\) norms. The support costs
\(O(\sqrt{1+M})\) in \(L^2\). The boundary value
\(V_r-h'(V_z-m_V)\) costs \(CX\) in \(C^{1+\sigma}\) by radial integration
and differentiation on the fixed cylinder.

A graph increment \(v\) adds flux and divergence of size
\(C\|v\|_{2+\sigma}X\). The coefficients and load are analytic in
\(v,v',v''\) near zero. The Neumann series bounds the inverse by
\(2C(1+M)^{3/2}\) on \(\|v\|_{2+\sigma}<r_M\) with support in
\([-M-1,M+1]\), for \(c_0\) small. Cauchy estimates on the half ball
bound the derivatives of \(\mathcal V\) through order \(k+3\) by
a polynomial \(P(M)\) in \(1+M\), which may increase below.
At the cylinder the linearized tractions \((g''+g/R^2,3eg')\) give
\(D\mathcal V(R)=A_{R,e}\) by \eqref{win:lin:radial-symbol}.
Fourier transformation of the energy solution away from zero is justified
by \(\nabla V,Q\in L^2\) and mode uniqueness by the strain test.
Disc Poincar\'e and the boundary estimate give \(V_r(R)\in L^2(dz)\), excluding a
zero-frequency discrepancy with the order-one multiplier applied to \(g\).

For \(B=D\mathcal V(h)-A_{R,e}\), integrating the second derivative along
\([R,h]\) gives \(\|BG\|_{1+\sigma}\le P(M)\|w\|_{2+\sigma}\|G\|_{2+\sigma}\). Write \(g=G'+b\) with
\(b=(\int g)M^{-1}\phi(z/M)\) for a smooth unit-integral bump on
\((-1,1)\). The compact primitive \(G=\int_{-\infty}^z(g-b)\) satisfies
\(\|G\|_{2+\sigma}+\|b\|_{2+\sigma}\le C(1+M)\|g\|_{1+\sigma}\).
Translation equivariance gives
\(BG'=(BG)'-D^2\mathcal V(h)[w',G]\), proving (b). The support margin
permits translation and mollification. Mollify \(w\) in \(C^{2+\sigma}\)
with its \(C^{3+\sigma}\) bound preserved.

Profiles agreeing on \(I_d\) at fixed \(R,\mathcal T\) give a homogeneous Stokes
difference there with zero axial tension and strain bounded by \(P(M)\),
since their capillary section terms agree and the background cancels.
Lemma~\ref{win:lin:decay}, then local pressure and traction estimates,
bound the difference of their boundary values on \(I_{d/2}\) by \(P(M)e^{-cd}\) in
\(C^{1+\sigma}\). For bounded \(d\) use the global bound.
In the \(m\)-fold forward difference in unit directions, pair vertices
differing in the remote direction. Take \(t=(r_M/(4m))e^{-cd/(m+1)}\),
so the parameter cube lies in the half ball. After division by \(t^m\),
the vertex sum costs \(2^mP(M)t^{-m}e^{-cd}\). Integration over the
cube bounds the error from replacing this difference by the mixed
derivative by \(C_mP(M)t\), using order \(m+1\). Both bounds have decay
\(e^{-cd/(m+1)}\) with polynomial factors in \(1+M\), proving (c).

\subsection{Proof of Theorem~\ref{win:statement}}\label{win:induction}

Put \(\sigma=\alpha/2\), \(\kappa=4+\alpha\), and write \(\|\cdot\|_r\)
for the spatial \(C^r\) norm. For \(c=(z,t)\), let \(\rho=h(c)\),
\(u=u(c)\), and \(b_c(x)=h(z+\rho x,t)/\rho\). Set
\[
 \mathcal N(T)=\sup_{t\le T,z}\max_{5\le i\le10}
     u^{-\kappa}\|b_c^{(i)}\|_{C^\sigma([-1,1])}.
\]
Positivity, compactness and continuity into \(C^{10+\alpha}\) give
continuity of \(\mathcal N\) by interpolation after rescaling.
The initial bounds through order eleven give \(\mathcal N(0)\le CB_D\).

Assume \(\mathcal N(T)\le B\). On each backward window ending by \(T\),
(D2) and recentering give
\begin{equation}\label{win:indhyp}
 \|b^{(i)}\|_{C^\sigma([-M,M])}\le C(1+B)u^{\min(i,\kappa)}
 \quad(1\le i\le10).
\end{equation}
Indeed the radii and parameters are comparable by hypothesis, and pairs
at separation at most \(1/2\) fit the unit chart at their first point.
Use supremum bounds for larger separations. On each interval of radius two
in the window subtract the degree-four Taylor polynomial of \(b\) at its
centre. By (D2) and integration the remainder is bounded by \(Cu^\kappa\) in
\(C^{4+\sigma}\). After a cutoff supported there and equal to one on the concentric unit interval
its \(C^{10+\sigma}\) norm is at most \(C(1+B)u^\kappa\).
Dyadic interpolation by \eqref{evo:lp} and the same pair covering give
\[
 \|b^{(4+k)}\|_{C^\sigma([-M/2,M/2])}
       \le Cu^\kappa(1+B)^{k/6},\qquad 1\le k\le5 .
\]

Write \(h^\sharp=R+\chi_M(b-R)\), \(v=\partial^9h^\sharp\),
\(P=D\mathcal V(h^\sharp)-A_{R,e}\), \(U=\mathcal V_1(h^\sharp)\),
and \(\beta=\beta_{h^\sharp}\), with \(\partial=\partial_\zeta\).
By \eqref{win:frame} and \eqref{win:lin:remeq}, on \(|\zeta|<M/4\),
\[
 v_s=(A_{R,e}-e\zeta\partial)v-9ev+H,\qquad
 H=Pv+\beta\partial v+F+\partial^9\mathrm{Rem}.
\]
The terms in \(F\) are the multiblock partitions of \eqref{win:partitions}
and the nine Leibniz terms \(\binom9i\beta^{(i)}\partial^{10-i}h^\sharp\),
where \(\beta'=2U/h^\sharp\).

On any fixed central interval we obtain, for constants \(p,c>0\)
independent of \(B,K_E\),
\[
 \|H\|_\sigma\le C(B)(1+K_E)(1+M)^p(u^{\kappa+1}+e^{-cM}).
\]
The cutoff satisfies \(\|h^\sharp-R\|_{3+\sigma}\le CMu\), which is
at most \(r_M/4\) for small \(u\) since \(M=O(\log(1/u))\).
Proposition~\ref{win:operator-estimates} with \(k=7\) covers the order-nine
partitions, and (b) bounds \(P\) by \(CP_*Mu\) on \(C^{1+\sigma}\to C^\sigma\).
Its argument \(\chi_M\partial^9 b\) has norm at most \(CBu^\kappa\).
The remaining cutoff terms
are remote, bounded in \(C^{2+\sigma}\) by \eqref{win:indhyp} since their
orders are at most eight. Apply part (c) and the off-support bound for
\(A_{R,e}\). Since \(\mathcal V_1(R)=0\), part (a) gives
\(\|U\|_\sigma\le CP_*Mu\), hence the same local bound for
\(\beta=\int_0^\zeta 2U/h^\sharp\). Equation~\eqref{win:lin:rem} at order nine applies since
\eqref{win:indhyp} bounds \(b\) in \(C^{10+\sigma}\) on the comparison window.

For \(F\) use \(U=\mathcal V(h^\sharp)+(e/2)h^\sharp\),
\eqref{win:partitions} and Leibniz' rule on reciprocal factors.
Split each direction in the shape derivative, of order \(l\le8\), with a cutoff supported
in \(|\zeta|<M/4\) and equal to one through \(M/8\).
Part (c) controls any remote contribution, since the global norms of the directions
through \(C^{2+\sigma}\) are bounded by \(C(B)\).
Each localized direction is bounded by \(C(B)u^{\min(l,\kappa)}\) in that norm by
\eqref{win:indhyp}. Positive orders sum to nine. With two or more factors
their truncated orders sum to at least \(\kappa+1\). A lone ninth derivative
is multiplied by undifferentiated \(U\). This proves the claim.

Dilate by \(\Theta_s\) from Lemma~\ref{win:lin:evolution}. Let
\(Z=\psi\varphi\Theta_sv\), where \(\varphi\) equals one on \([-1,1]\)
and vanishes outside \([-2,2]\). Take \(\psi=1\) if \(t_0<h_0\). Otherwise take a smooth \(\psi\)
vanishing near \(s=-1\) and equal to one near zero.
Then
\[
 Z_s-A_yZ=(\psi'-9e\psi)\varphi\Theta_sv+
 \psi[\varphi,A_y]\Theta_s v+\psi\varphi\Theta_s H .
\]
For the commutator use \eqref{win:lin:comm} with the same inner cutoff.
Interpolation bounds its inner contribution by \(Cu^\kappa(1+B)^{5/6}\),
the outer by \(C(B)e^{-cM}\) since the dilation is bounded in both directions.
Choose \(M_2\) so \((1+M)^pe^{-cM}=O(u^6)\). After fixing \(B\),
small \(\sup u\) then bounds the entire right side by
\(Cu^\kappa(1+(1+B)^{5/6})\), with \(C\) independent of \(B,K_E\).

On interior times the compactly supported \(Z\) is Lipschitz in \(L^1\)
and its forcing is measurable by smoothness and the Lipschitz dilation.
Testing against \(\mu_{s,r}(D)\phi\) with smooth compact Fourier support
gives Duhamel's formula by the backward multiplier equation, evenness and
density. Continuity at the initial time in \(C^{1+\sigma}\) follows by
interpolation from \(C_tC^{10+\alpha}\) after dilation. Its norm is zero
for the time cutoff and at most \(CB_Du^\kappa\) otherwise by
\eqref{win:data:initial}. Thus \eqref{win:lin:maxreg} bounds the tenth
derivative where \(\varphi=1\) at \(s=0\), when \(\lambda=1\).
Together with interpolation this gives
\(\mathcal N(T)\le C(1+B_D+(1+B)^{5/6})\).
Choose \(B\) making this less than \(B/2\), then choose the smallness
threshold. Continuity excludes first contact and proves \eqref{red:window-output}.

%% file: proof-famp.tex
\section{The closure at short separations}\label{famp:section}

\subsection{The frozen evolution}

At unit radius and tension ratio \(0\le\theta\le3/2\) the strain is
\((\theta-1)/3\). Proposition~\ref{win:operator-estimates} gives the
linearized closure
\begin{equation}\label{famp:kernel-symbol}
 \mathcal P_\theta=6D\mathcal V(1)-\theta=-\Psi_\theta(D),\qquad
 \Psi_\theta=1-6\Omega+2(\theta-1)(1-B_e).
\end{equation}

\begin{lemma}\label{famp:propagator}
On a finite time interval let \(0\le\theta\le3/2\) and \(r>0\) be
bounded measurable functions, and let \(a\ge0\) be integrable.
The propagator of \(\partial_t f=-a(t)\Psi_{\theta(t)}(r(t)D)f\)
has \(L^\infty(\mathbb R)\) operator norm bounded by an absolute constant.
\end{lemma}
\begin{proof}
Put \(x=|\xi|>0\), \(v=xI_0(x)/I_1(x)\). The Bessel series give
\(v\ge2\), since \(xI_0-2I_1\) has nonnegative coefficients.
Substitution in \eqref{win:lin:radial-symbol} gives
\[
 \frac{\mathcal B}{I_1^2}\Psi_\theta
 =(v-2)\big((2-\theta)v+1+\theta\big)+(1+\theta)x^2 .
\]
At zero \(v=2+O(x^2)\) and \(\mathcal B/I_1^2\to3\). At infinity
Lemma~\ref{win:lin:kernel} gives \(\Psi_\theta=3x+O(1)\) and
\(\Psi'_\theta=O(1)\). By even analyticity at zero, positivity of
\(\mathcal B\) and compactness,
\[
 c\phi(x)\le\Psi_\theta(x)\le C\phi(x),\qquad
 |x\Psi'_\theta(x)|\le C\phi(x),\qquad \phi(x)=\min(x^2,x).
\]

Between two times set \(Y(k)=\int a\phi(rk)\,dt\) for \(k\ge0\).
If \(\int a=0\) the propagator is the identity. Otherwise \(Y\)
increases continuously from zero to infinity. Choose \(k_0\) with
\(Y(k_0)=1\). Scaling \(\phi\) puts \(Y(k_0 y)\) between
\(\min(y,y^2)\) and \(\max(y,y^2)\) for \(y>0\). The even multiplier
\(m(y)=\exp[-\int a\Psi_\theta(rk_0y)\,dt]\) therefore satisfies
\[
 |m|\le e^{-cY(k_0y)},\qquad
 |m'|\le Cy^{-1}Y(k_0y)e^{-cY(k_0y)} .
\]
These bounds give \(\|m\|_{H^1(\mathbb R)}\le C\), uniformly in all
coefficients. Plancherel and Cauchy--Schwarz with weight \(1+x^2\)
give \(\|\mathcal F^{-1}m\|_1\le C\), unchanged by rescaling.
The Fourier evolution formula holds for bounded distributional solutions
by testing backward with smooth compactly supported Fourier data.
The symbol is smooth also at frequency zero.
\end{proof}

The kernel \(K_\theta\) of \(\mathcal P_\theta\) away from zero is
even and satisfies \(|K_\theta(w)|\le C|w|^{-2}e^{-c_4|w|}\) by
Lemma~\ref{win:lin:kernel}. Consequently
\begin{equation}\label{famp:kernel-difference}
 \mathcal P_\theta f(x)=\tfrac12\int_{\mathbb R}
 [f(x+w)+f(x-w)-2f(x)]K_\theta(w)\,dw
\end{equation}
for smooth functions of polynomial growth with polynomially bounded
derivatives. Indeed the two kernels agree off zero. The difference
of their symbols is therefore a polynomial, even and of at most
linear growth by the kernel bound. Both symbols vanish at zero.

\subsection{The closure at a pair of labels}\label{famp:frame}\label{famp:freezing}

At a smooth time use scalar units and write \(e=E/H\).
In the frame \(x=(z-z(s_1))/H_1\), \(H_1=H(s_1)\), put
\(h(x)=h_{\rm phys}(z)/H_1\), \(\theta=\mathcal T/H_1\),
\(\mathcal D=H^3\partial_s=h\partial_x\).
Then \(h(0)=1\) and \(a_j=h^{j-1}\partial_x^jh\).
Write \(u=C_D'\bar\sigma(s_1)\) with
\(\bar\sigma=C_\sigma\varepsilon\min(1,H)^\omega\), and take
\begin{equation}\label{famp:fr-param}
 M_2\log(1/u)\le M_D\le2M_2\log(1/u),\qquad
 N=M_D/16,\qquad |\tau|\le N/8 .
\end{equation}

\begin{lemma}\label{famp:freeze}
Assume the global hypotheses of Lemma~\ref{boot:frame-slice} and
\eqref{asm:graded} through order seven, with \(\kappa=4+\alpha\).
Choose \(M_2\) sufficiently large and \(\varepsilon\) sufficiently small.
With \(\Delta f=f(0)-f(\tau)\) and \(P=(1+M_D)^{p_*+1}\),
\begin{equation}\label{famp:freeze-bd}
 \left|H_1\Delta(H^{-1}\mathcal D^4e)-\Delta\mathcal P_\theta a_4\right|
 \le C(1+C_D)\big(Pu^5|\tau|+u^7|\tau|^\alpha\big).
\end{equation}
\end{lemma}
\begin{proof}
On \(I_{4M_D+4}=[-4M_D-4,4M_D+4]\), Lemma~\ref{boot:frame-slice}
gives the frame bounds since \(M_Du=o(1)\). There \(1/2\le h\le2\),
\(0<\theta<3/2\), and
\begin{equation}\label{famp:graded}
 |h^{(j)}|\le Cu^j\quad(1\le j\le4),\qquad
 |h^{(j)}|\le CC_Du^\kappa\quad(5\le j\le7).
\end{equation}
Put \(b=1+\chi(x/M_D)(h-1)\) and
\(G(b)=\theta/b-1+6\mathcal V(b)\) at the prescribed tension.
The cutoff gives \(\|b-1\|_{2+\alpha}\le CM_Du\le r_{M_D}/4\) for
small \(u\) since \(M_D=O(\log(1/u))\). The segment \([1,b]\) stays in this ball.
The section-mean identity \eqref{win:operator} yields on \(I_{N/4}\)
\begin{equation}\label{famp:loc}
 e=G(b)+6(\mathrm{Rem}+h'm_d),\qquad
 \|e-G(b)\|_{C^{4+\alpha}(I_{N/4})}\le u^7 .
\end{equation}
Indeed \eqref{famp:graded} bounds the \(C^{5+\alpha}\) geometry for
\eqref{win:lin:rem} at \(m=4\). Its bound on both remainder terms is
\(C(C_D)M_D^{7/2}e^{-c_1M_D}u\).

Write \(B=h^{-1}(h\partial_x)^4=h^3\partial_x^4+
\sum_{j=1}^3 c_j\partial_x^j\), so \(Be=(H_1/H)\mathcal D^4 e\)
and \(a_4=h^3h^{(4)}\). Each \(c_j\) has derivative weight
\(4-j\), hence \(|c_j|+u^{-1}|c_j'|\le Cu^{4-j}\).
In the partition formula \eqref{win:partitions} for \(G(b)\),
split each direction \(b^{(i)}\) with \(\chi_N=\chi(x/N)\).
For \(1\le i\le4\) the inner part has \(C^{2+\alpha}\) norm
\(O(u^i)\) by \eqref{famp:graded} and \(C_Du^\alpha\le1\).
The global norms of these directions are \(O(M_Du)\) by the cutoff product rule.
Any direction supported outside the inner interval gains \(e^{-c_*N/2}\) on \(I_{N/4}\)
by Proposition~\ref{win:operator-estimates}(c), also valid
for the pointwise reciprocal. Choose \(M_2\) so that this gain
and \(e^{-c_4N/4}\) from Lemma~\ref{win:lin:kernel} are at most
\(u^{10}\), and \(c_1M_2\ge8\).

Thus every partition of total order \(j\le5\) with block sizes
at most four is \(O(Pu^j)\) by part (a) with \(k=3\).
For \(j=4\), all partitions except the single block still have this
property after one differentiation. Leibniz' rule consequently gives
\[
 \big|\partial_x\{BG(b)-h^3 DG(b)[b^{(4)}]\}\big|\le CPu^5 .
\]
For \(v=\chi_N h^{(4)}\) define
\(L(b)v=b^3DG(b)v-\mathcal P_\theta(b^3v)\).
Since \(DG(1)=\mathcal P_\theta\), we have \(L(1)=0\).
Integrating its derivative on \([1,b]\) and using part (a) and the
product rule bounds \(\|L(b)v\|_{1+\alpha}\) by
\(C(1+M_D)^{p_*}\|b-1\|_{2+\alpha}\|v\|_{2+\alpha}\le CPu^5\).
The contribution of \(b^{(4)}-v\) is \(O(u^8)\) in \(C^\alpha(I_{N/4})\).
Also \((1-\chi_N)a_4\) vanishes on \(I_{N/2}\) and is bounded by
\(Cu^4\langle x\rangle^4\) on the lift, since \(h\le1+C|x|\)
and \(\bar\sigma(x)/\bar\sigma(0)\le\max(1,h)^\omega\).
The exponential kernel and derivative bound of Lemma~\ref{win:lin:kernel}
therefore give \(\|\mathcal P_\theta((1-\chi_N)a_4)\|_{C^1(I_{N/8})}
\le Cu^8\). Taking increments and applying \eqref{famp:loc} proves
\eqref{famp:freeze-bd}.
\end{proof}

%% file: proof-far.tex
\section{The fourth derivative at fixed label separations}\label{far:section}

Use scalar time \(t=t_{\rm phys}/6\), so \(H_t=G=1-\theta+e\) with
\(\theta=\mathcal T/H\), \(e=E/H\). Put \(b=\varepsilon H^\omega\),
\(\omega=3-\delta_0\), \(\alpha=\alpha_*\), \(\kappa=4+\alpha\) and
\(q=4\omega-\delta_0\alpha\in(1,3)\).
The chart bounds and \(Z(X)\asymp X^{\delta_0}\) for \(X\ge2\) give
\begin{equation}\label{far:shape}
 \langle\zeta\rangle\asymp X^{\delta_0},\qquad
 m^{\delta_0}/l\asymp\varepsilon,\qquad
 b\asymp\varepsilon_{\rm env}=m^3X^3/(l\langle\zeta\rangle)
 \quad\text{on the neck}.
\end{equation}

\paragraph{The material equation.}
Write \(D=H^3\partial_s\) and \(q_j=H\partial_t a_j\).
Using \(D\log H=a_1\), \(D\theta=-\theta a_1\),
\(Da_j=(j-1)a_1a_j+a_{j+1}\) and \([\partial_t,D]=3(G/H)D\) gives
\[
 q_1=2Ga_1+DG,\qquad q_{j+1}=3GDa_j+Dq_j-ja_1q_j-(j-1)q_1a_j.
\]
The coefficient of \(a_j\) starts at \(2G+\theta\) and increases by
\(3G\) at each step. The leading closure derivative has coefficient one. Thus
\begin{equation}\label{far:flow}
 q_4=c_4a_4+P+D^4e,\qquad c_4=11-10\theta+11e,
\end{equation}
where \(P\) has weight four with \(a_i,D^ie\) of weight \(i\) and
\(\theta\) of weight zero, uses indices at most three and is affine
in the closure derivatives, including \(e\).

The pointwise bounds \(|a_j|\le U_j b^j\), \(1\le j\le4\), have
coefficients independent of the global and higher-derivative targets.
On the neck this follows from \eqref{boot:label-jets},
\eqref{sup:shape} and \eqref{far:shape}.
Off the neck \(H\ge c_0\), and the provisional jets and
\eqref{sup:forcing-env} give \(|q_j|\le P_{\rm out}\varepsilon^j\).
Integrating over \(t\le m(0)/(\chi-\eta_0)\) gives
\begin{equation}\label{far:outer-threshold}
 |a_j|\le(B_d+1)\varepsilon^j
 \qquad\text{if}\qquad m(0)P_{\rm out}\le c_0(\chi-\eta_0).
\end{equation}
Only this stage restriction uses \(P_{\rm out}\).

\begin{lemma}\label{far:lemma}
For two labels write \(\ell=\operatorname{dist}_{\mathbb T_S}(s_1,s_2)\),
\(\bar H=(H_1+H_2)/2\) and \(N_{12}=\varepsilon^\kappa\bar H^q\ell^\alpha\).
Under the bootstrap estimates, for sufficiently small \(\varepsilon\),
\begin{equation}\label{far:conclusion}
 |a_4(s_1)-a_4(s_2)|\le K N_{12}.
\end{equation}
The constant \(K\) depends only on the initial modulus and the pointwise
coefficients \(U_j\) through order four.
\end{lemma}
\begin{proof}
Put \(W=\exp[-32(1-m/H)]\) and maximize
\(\Phi=W_1|\Delta a_4|/N_{12}\) over ordered label pairs,
where \(\Delta v=v(s_1)-v(s_2)\). The diagonal value zero gives
continuity up to initial time by Lemma~\ref{boot:tc} and \(\alpha<1\).
Choose a small fixed \(c>0\) in terms of \(U_1\).
If \(\varepsilon\ell\ge c\bar H^{\delta_0}\), then \(\Phi\le C_0\)
by \(|a_4|\le U_4 b^4\) and \(q+\delta_0\alpha=4\omega\).
Otherwise \(|\partial_s H^{\delta_0}|\le\delta_0U_1\varepsilon\)
on the shorter arc gives, with \(d=\ell/H_1^3\),
\begin{equation}\label{far:arc}
 |H/H_1-1|\le .01,\qquad N_{12}\asymp b_1^\kappa d^\alpha,
 \qquad b_1d\le Cc .
\end{equation}

In the clock \(d\tau=dt/H_1\), the coefficient of \(\Phi\) from
\(c_4\) and the weights is at most \(-1\) on these arcs.
Indeed for the denominator \(\varepsilon^\kappa H_1^q\ell^\alpha\)
that coefficient is, with \(u=m/H_1\), \(q_{\mathrm{tot}}=\mathcal T/m=1+\chi+p+e_c\),
\[
 (11-q)(1+e_1)-(10-q)q_{\mathrm{tot}}u
 -32\big[\chi+p+(1+e_1)u-q_{\mathrm{tot}}u^2\big].
\]
It is convex in \(u\in[0,1]\). At zero it is at most
\(10-32(.4105)+o(1)\), and at one it is
\(1-(10-q)(\chi+p)+o(1)\le1-7(.4105)+o(1)\).
Here \(\|e\|_\infty=O(\varepsilon^2)\).
Replacing \(H_1^q\) by \(\bar H^q\) changes the coefficient by
\(q[G_1-(G_1+G_2)/(1+H_2/H_1)]\), of absolute value below \(.1\)
by \eqref{far:arc} and \(0<\theta\le3/2\).

In \eqref{far:flow} the terms \(\Delta(H_1P/H)\) and
\(a_4(s_2)\Delta(H_1c_4/H)\) cost at most \((C_1+o(1))b_1^5 d\).
Indeed \(D\) adds one weight to every jet factor. By \eqref{sup:forcing-env},
\(D^ie\) and its first derivative gain an extra
\(O((\sup b)^\alpha)\) on their weights for \(i\le3\), whereas
the other factors use only \(U_1,\ldots,U_4\).
By \eqref{far:arc}, \(b_1^5 d/N_{12}\le C\).
Lastly \(|D^4e|\le C_e b^\kappa\) gives
\begin{equation}\label{far:lowerneck}
 H_1|\Delta(H^{-1}D^4e)|/N_{12}\le1\qquad(d>M)
\end{equation}
for \(M\) large in terms of \(C_e\).
Choose a level \(L\) larger than the initial maximum, \(C_0\) and
the total additive bound just obtained for \(d>M\), with unit margin.
Thus \(L\) is independent of the higher-derivative constants.
At a first contact with \(L\) a fixed maximizing pair has nonnegative
time derivative, so it satisfies \eqref{far:arc} and \(d\le M\).
Also \(|Da_4|\le Cb^\kappa\) by the fifth-jet bound, giving
\(L\le C d^{1-\alpha}\). Thus \(d\) stays bounded away from zero
after the higher-derivative constants are fixed.

\paragraph{Evolution on the cylinder scale.}
Fix all the targets above and suppose that first contacts occur for
a sequence \(\varepsilon\downarrow0\). We follow each pair of labels
backwards. On the scale of one local radius the limiting equation
has coefficients independent of position. Its bounded evolution
will contradict the size of the increment at the final time.
Use the subscript \(*\) for the terminal height \(H_*\) at the first
label, and put \(y=(s-s_1)/H_*^3\), \(b_*=\varepsilon H_*^\omega\).
Take a subsequence with the signed terminal separation
\(d_*=(s_2-s_1)/H_*^3\to d_0\ne0\) on the shorter lift.
End the clock at zero and restrict it backwards to a fixed length
\(T_0>\log(2C_{\rm prop})\), where \(C_{\rm prop}\ge1\) is the bound of
Lemma~\ref{famp:propagator}, or to the initial time if reached sooner.
On this interval \(r=(H_1/H_*)^3\) is bounded above and away from zero
since \((\log r)_\tau=3G_1\). Both \(r\) and \(m/H_1\) are uniformly
Lipschitz. For \(f(y)=[a_4(y)-a_4(0)]/b_*^\kappa\) form
\[
 V(y)=\frac{W_1 b_*^\kappa}{\varepsilon^\kappa H_1^q\ell^\alpha}
              [f(y)-f(y+d_*)].
\]
The prefactor and its clock derivative are bounded, and the prefactor
is bounded away from zero. On bounded \(y\)-intervals \(H/H_1\to1\)
uniformly by the bound on \(\partial_s H^{\delta_0}\).
The first-contact bound therefore gives \(|V|\le L+o(1)\) locally,
with \(|V(0,0)|\to L\).

To pass to the limit it suffices to control two spatial derivatives
locally and the growth of the increment on the full line.
On bounded intervals \(f\) has uniformly bounded spatial derivatives through
order three by the jet bounds through order seven.
Its clock derivative is bounded there by \eqref{far:flow} and
\(|D^4e|\le C b^\kappa\). Indeed after subtracting the equation at
zero the linear term is a bounded multiple of \(f\), and the lower
differences are \(O(b_*^{5-\kappa}|y|)\) in this normalization. On the entire lift,
\[
 (H/H_*)^{\delta_0}\le C(1+b_*|y|),\qquad
 |\partial_y f|\le C(H/H_*)^{\omega\kappa-3};
\]
the latter exponent is positive. Thus the centered profiles have a
uniform polynomial bound. Passing to a subsequence gives local uniform
limits for \(f,V,r,m/H_1\), also for their spatial derivatives through
order two for \(f,V\) by interpolation. The lower time endpoints
converge; constant extension there gives the same compactness at the
endpoint.

In this limit \(V\) satisfies, in distributions,
\begin{equation}\label{far:rate}
 V_\tau=c(\tau)V-\Psi_{\theta(\tau)}(r(\tau)D_y)V,
 \qquad c\le-1,\qquad \|V\|_\infty\le L .
\end{equation}
To see this, on each bounded \(y\)-interval use \eqref{famp:freeze-bd}
at the labels \(y,y+d_*\). The frame separation is bounded, and the
error divided by \(b_*^\kappa\) tends to zero since \(5>\kappa\).
The Eulerian frame coordinate \(x\) at \(y\) maps to
\(y+(H(y)/H_*)^3\int_0^x h(w)^2dw\), with \(h\) the scaled radius.
This tends locally to \(y+rx\), uniformly in time, and grows at most
cubically in \(x\) by the global slope bound. In the symmetric kernel
formula \eqref{famp:kernel-difference}, the uniform local second
derivative bound controls the contribution of \(|w|<a\) by \(Ca\). Meanwhile,
the polynomial growth and exponential decay control \(|w|>A\)
uniformly as \(A\to\infty\). On the intervening annulus the
coordinate maps and profiles converge uniformly. Thus the frozen term
has the spatial limit in \eqref{far:rate} because the increment commutes
with the limiting convolution. The ratios \(H_1/H(y)\) converge
locally to one. The remaining lower differences vanish as above.
Take weak-* limits of the bounded scalar reaction and tension ratio
\(\mathcal T/H_1\). The former retains the upper bound \(-1\). The symbol
is affine in \(\mathcal T/H_1\), so this weak limit suffices in the convolution
against the strongly converging profiles. This proves \eqref{far:rate}.

Pass to a subsequence in which all histories reach time zero or all
have length \(T_0\). In the first case \eqref{boot:data-jets} and \eqref{red:jet} give \(|Da_4|\le Cb^5\)
initially, so the initial limit of \(V\) is zero. If the history lengths
tend to zero, the clock Lipschitz bound already contradicts contact.
In the second case the past
endpoint lies at \(\tau=-T_0\). Lemma~\ref{famp:propagator} and
\eqref{far:rate} give respectively zero or
\(\sup_y|V(y,0)|\le C_{\rm prop}e^{-T_0}L<L\) at terminal time.
Both contradict contact. Thus \eqref{far:conclusion} holds with
\(K=e^{32}L\), since \(W\ge e^{-32}\).
\end{proof}

On a natural arc of length \(d\le4\),
\(|D\log H|\le C\varepsilon\) gives \(H\asymp H_1\) and
\(\ell\le C H_1^3d\), hence \(|\Delta a_4|\le CK b_1^\kappa d^\alpha\).
On \(|\zeta|\le2\), \eqref{boot:label-jets} gives
\(a_4=(m^3/l)^4X^{11}(X^{(4)}+P_0)\), where \(P_0\) uses derivatives
through three and has bounded first derivative. Here \(X\asymp1\) and
\(\ell\le l|\Delta\zeta|\). Since \(q+\delta_0\kappa=12\),
\eqref{far:shape} gives \(N_{12}\le C(m^3/l)^4|\Delta\zeta|^\alpha\).
Taking a difference therefore yields
\begin{equation}\label{far:conversion}
 [X^{(4)}]_{\alpha,[-2,2]}\le C(K+1).
\end{equation}
Both conversions also hold with the provisional pair target.

%% file: proof-hierarchy.tex
\section{Derivative bounds along volume labels}\label{sup:section}\label{sup:targets}

On a bootstrap interval use the coordinates of Section~\ref{hier:neck}
and set \(X_j=\partial_\zeta^j X\), \(q=\mathcal T/m\), \(\alpha=\alpha_*\).
We first express the shape bounds in terms of the two derivative
bounds \(x_*\) and \(V\) from \eqref{boot:bounds-neck}.

The relaxed bounds imply, for any fixed
\(x_*,V,0<\zeta_c\le1\) and \(\Lambda_c=\zeta_c/16\),
\begin{equation}\label{sup:shape}
 |X_j|\le C_j X\langle\zeta\rangle^{-j}\qquad(1\le j\le4).
\end{equation}
On \(|\zeta|\le\zeta_c\), integrate from \(X_1(0)=0\), \(X_2(0)=f''(0)\).
Elsewhere \(|\Lambda|\ge\Lambda_c\) because \(\mathcal S(0)=0\) and
\(1/4\le\mathcal S'\le4\). Write \(h=\langle\Lambda\rangle\asymp\langle\zeta\rangle\).
The derivatives through order four at zero of
\([\mathcal S(\Lambda+hy)-\mathcal S(\Lambda)]/h\) are bounded, the
first from below by \(1/4\). Differentiate its inverse and compose
with \(f(\Lambda+hy)/f(\Lambda)\), using \eqref{boot:data-f}.

\paragraph{The forcing.}
On the neck \(w\lesssim v=\varepsilon_N X^\omega\lesssim\varepsilon\) and
\(lw/H^3\lesssim X^{-\delta_0}\) by Lemma~\ref{boot:envelope}. Thus the ordinary label estimate \eqref{sup:forcing-env} for \(e=E/H\) gives
\begin{equation}\label{sup:window-remainder}
 |\partial_\zeta^j e|\le C v^{\min(2,\kappa-j)}X^{-j\delta_0} \qquad(0\le j\le4).
\end{equation}
In particular all four derivatives and the value of \(e\) are
\(O(\varepsilon_N^\alpha)\) on a fixed core, with \(e(0)=O(\varepsilon_N^2)\).

\paragraph{The core.}
By Lemma~\ref{boot:tc}, \(H\in C_tC_s^{10}\cap C_t^1C_s^8\) and
\(s_c,m,l\in C^1\). This also permits four differentiations on
the signed branches up to their physical endpoints. A dot denotes
\(d/d\sigma\) at fixed label. The modulation laws preceding \eqref{sim:inverse} give
\[
 \dot\zeta=a\zeta+M_0,\qquad
 \dot X=u_q(X)-e(0)X+e,\qquad a=\gamma_0+p+M_1,
 \quad u_q(x)=(q-1)x+1-q/x .
\]
Choose \(x_*=4(1+12f''(0)^2+\max_{j=3,4}\|f^{(j)}\|_{\infty,[-1,1]})\).
For \(j=3,4\), differentiation gives
\[
 \dot X_j=(u_q'(X)-e(0)-ja)X_j+G_j+\partial_\zeta^j e,
 \qquad G_j=\partial_\zeta^j u_q(X)-u_q'(X)X_j .
\]
As \(\zeta_c\downarrow0\), the relaxed bound \(|X_3|\le2x_*\)
gives \(X_1\to0\) and \(X_2\to f''(0)\) uniformly on
\(|\zeta|\le\zeta_c\). By the chain rule \(G_3=o(1)\) and
\(G_4=3u_q''(1)f''(0)^2+o(1)\), uniformly for \(1\le q\le2\) by \eqref{boot:t-range}.
Since \(|u_q''(1)|\le4\), fix \(\zeta_c\) so that \(|G_j|\le x_*/4\).
The coefficient of \(X_j\) is at most
\(-(j-2)(\gamma_0+p)+e(0)-jM_1<-1/2\),
using \(X\ge1\), \(q=q_\infty+p+e(0)\) and \eqref{forcing:jets}
for small slenderness. Then \(|\partial_\zeta^j e|\le x_*/4\) and
\(a\zeta+M_0\) points out at both core endpoints. Integration back
to time zero gives \(|X_j|\le x_*\) by the initial bounds.

Put \(P=(X-1)(X+c)^c\), so \(P''(0)=2\) and \(\|P\|_{C^4}\le C(x_*)\)
on the core. The square root in \eqref{boot:chart-quotient} and
\(P'(\zeta)/\zeta=\int_0^1P''(t\zeta)dt\) give
\(\Lambda'=1+O_{x_*}(\zeta_c)\). Shrink \(\zeta_c\) so that
\(|\mathcal S'-1|\le1/20\) on \(|\Lambda|\le\Lambda_c\), which lies
in the core. At its two ends the derivatives through order four of
\(\pm\sqrt P\) and its inverse are bounded in terms of \(x_*,\Lambda_c\),
since \(P=\Lambda_c^2>0\) there.

\paragraph{The signed branches.}\label{sup:signed}
Put \(d=\delta_0\), \(h=\langle\Lambda\rangle\), \(g=\Lambda(1+b)\) and
\(W=(f\,e\circ\mathcal S-e(0))/(ff')\).
Fix \(|\Lambda|\ge\Lambda_c\) in the chart and put \(F=f(\Lambda)\).
Evaluate functions at \(\Lambda+hy\), holding \(h,F\) fixed.
The \(y\)-derivatives at zero of \(f/F\), \(g/h\) and \(F^2/(hff')\)
are bounded through order four.
Indeed \(\Lambda f'=P(f)=(f-1)(f+c)/(df)\), so
\(\Lambda\partial_\Lambda\) acts on rational functions of \(f\) by
\(P\partial_f\), preserving their degree bound at infinity.
Use \(g/\Lambda=1+(d-1)(f-1)/(f+c)\),
\(1/(ff')=\Lambda/(fP(f))\), and smoothness on compact cut intervals.
The relaxed bounds control the positive-order derivatives of
\(\mathcal S/h\) in this scale. Since \(h\asymp f^d\),
\eqref{sup:window-remainder} and the chain rule bound the derivatives
of \(e\circ\mathcal S\), including its value, by \(C v^\alpha\).
Thus, with \(v=\varepsilon_N f^{3-d}\),
\[
 D_W:=\sup_{\rm cut}\max_{0\le i\le4}
        h^{i-1}|W^{(i)}|\le C\sup_{\rm cut}(v^\alpha/f)
        \le C\varepsilon_N^\alpha .
\]
Here \(|e(0)|\le C\varepsilon_N^2\), and \((3-d)\alpha<1\).
Equations \eqref{forcing:jets} and \eqref{boot:epsilon-decay} make
\(\int(|M_1|+D_W)\,d\sigma\) arbitrarily small after the targets are fixed.

Along each fixed label, \(\dot\Lambda=U=\gamma_0\Lambda+pg+W\) and
\(\dot{\mathcal S}=(\gamma_0+p+M_1)\mathcal S+M_0\).
For \(V_k=h^{k-1}\mathcal S^{(k)}\), differentiation gives
\[
 \dot V_k=\bigl(\gamma_0+p+M_1-kU'+(k-1)\Lambda U/h^2\bigr)V_k
 -\sum_{j=2}^k\binom kj h^{j-1}U^{(j)}V_{k+1-j}.
\]
Integrate from time zero or the last meeting with \(|\Lambda|=\Lambda_c\).
The two physical edges themselves follow this law.
As \(g'=1+(d-1)(f-1)(f+2)/(f(f+c))\in[1,d]\),
\(|\tfrac{d}{d\sigma}\log V_1|\le(d-1)|p|+|M_1|+D_W\).
Initial and core slopes therefore give
\(|\log V_1|\le\log(3/2)+3(d-1)/20+1/20<\log2\)
for sufficiently small slenderness.
For \(N=\max_{1\le k\le4}|V_k|\) the dilation contributes
\(-(k-1)\gamma_0/h^2\) on the diagonal. The other coefficients give
\(D^+N\le(C_f|p|+|M_1|+20D_W)N\), with \(C_f\) depending only
on the profile since \(g\) is smooth through zero.
One signed target is therefore \(e^{3C_f/20+1}\) times the
maximum of the initial and core-entry bounds for \(N\), fixed by the
data and \(\Lambda_c\) since \(h^{k-1}<2\) at entry.

%% file: proof-bootstrap-support.tex
\subsection{An open set of initial profiles}\label{boot:data-class}

\begin{proposition}\label{boot:data-open}
Fix \(s>23/2\). For all sufficiently small initial heights \(m>0\) and then
all sufficiently small \(\varepsilon>0\), there is a nonempty open set
\(\mathcal U_\varepsilon^s\subset H^s(\mathbb T_{L_1/\varepsilon})\)
of positive profiles satisfying the initial estimates below. The jet and
scale constants are independent of both small parameters.
\end{proposition}

\begin{proof}
Write \(\delta=\delta_0\), \(\omega=3-\delta\). The profile equation
\(\zeta f'=fP(1/f)\), with \(P\) polynomial, bounds every
\((\zeta\partial_\zeta)^kf\) by \(C_k f\), by induction. Thus
\begin{equation}\label{boot:data-f}
 f^\delta\asymp\langle\zeta\rangle,\qquad
 D_k:=\sup_\zeta\langle\zeta\rangle^k |f^{(k)}|/f<\infty .
\end{equation}
On the unit label circle \(-1/2\le x\le1/2\), choose a smooth nondecreasing
\(\phi\) on \([0,1/2]\), equal to the identity on \([0,1/8]\) and
constant on \([1/4,1/2]\). Put
\begin{equation}\label{asm:model}
 G(x)=m f(\phi(|x|)/m^\delta),\quad
 S=\frac{L_1}{\varepsilon\int_{\mathbb T_1}G^{-2}dx},\qquad
 z(x)=S\int_0^xG^{-2}dy,\quad h_\natural(z(x))=G(x).
\end{equation}
Evenness of \(f\) makes the profile smooth at zero. Its volume label is
\(s=Sx\), since \(ds=h_\natural^2dz\), and its Eulerian period is
\(L_1/\varepsilon\). For any such profile let \(m_0=H_0(s_0)\) at its minimum
and \(l_0^2=m_0 f''(0)/H_0''(s_0)\). For the model \(s_0=0\), \(m_0=m\).
Since \(G^\delta\asymp m^\delta+|x|\) and \(2/\delta<1\),
\(\int G^{-2}dx\asymp1\) uniformly. On \(|x|\le1/8\) the label profile is
\begin{equation}\label{asm:initialscales}
 H_0(s)=m f(s/l_0),\qquad l_0=S m^\delta,\qquad
 c_\lambda\varepsilon<m^\delta/l_0=1/S<C_\lambda\varepsilon
\end{equation}
with fixed strict margins. Fix \(0<c_0\le1\) below the uniform lower bound
of \(G\) on \(|x|\ge1/16\). Then \(\{H_0<c_0\}\) is one arc in
\(|s|<S/16\), with transversal ends and a unique nondegenerate minimum.
The signed inverse is the identity there, \(X_0=f\), and its endpoint
moduli \(L_h=L_b=\Lambda_h=\bar\Lambda=Z(c_0/m)\asymp m^{-\delta}\) exceed
\(\max(e^{a+1},8)\) at small stage.

Equation~\eqref{boot:data-f} gives \(|\partial_x^iG|\le C_iG^{1-i\delta}\)
on the inner arc and on its complement, where \(G\asymp1\) and all
scaled derivatives of \(f\) are bounded. As \(\partial_z=S^{-1}G^2\partial_x\),
\(a_j=h^{j-1}\partial_z^j h\) is \(S^{-j}\) times a sum of products of \(3j\) factors
of \(G\) and its derivatives, of total order \(j\). Thus the model obeys
\(|a_j|\le C_j(\varepsilon\min(1,h)^\omega)^j\) through order eleven.
Fix \(B_d>2\max_{1\le j\le11} C_j\). Throughout the open set we retain
\begin{equation}\label{boot:data-jets}
 |a_j|<B_d(\varepsilon w_0)^{b_j},\qquad w_0=\min(1,h_0)^\omega,
 \qquad b_j=j\ (1\le j\le5),\quad b_j=\kappa\ (6\le j\le11).
\end{equation}
In natural distance \(d=\min_{\rm arcs}\int|dz|/h\),
\(D=h\partial_z=H^3\partial_s\). Thus \eqref{red:jet} gives \(|\partial_sH_0^\delta|\lesssim\varepsilon\) and
\(|\partial_sa_4|\lesssim\varepsilon^5 H_0^{5\omega-3}\).
For two labels let \(\lambda\) be their shorter separation and \(\bar H\)
their mean height. If \(\varepsilon\lambda\le\bar H^\delta\), the first
bound gives \(H_0\lesssim\bar H\) along that arc. Integrating the second,
using \(5\omega-3>0\), gives
\begin{equation}\label{boot:data-Da}
 |\Delta a_4|\le K_{\rm init}\varepsilon^\kappa\bar H^{4\omega-\delta\alpha_*}
 \lambda^{\alpha_*} .
\end{equation}
For larger separations add the endpoint jet bounds. In both cases
\(K_{\rm init}\) depends only on \(B_d\) and the exponents.

For the model, \(\int H_0^{-k}ds=l_0m^{-k}\int_{-L_h}^{L_h}f^{-k}d\zeta
+O(Sc_0^{-k})\) for \(k=3,4\). The relative errors vanish as
\(m\to0\) since \(\delta<3\), and \eqref{sim:consistency} yields
\begin{equation}\label{boot:data-q}
 q_0=\frac{\int H_0^{-3}ds}{m_0\int H_0^{-4}ds},\qquad |q_0-q_\infty|<\eta_p/4 .
\end{equation}
Set \(v=m_0^3/l_0=\varepsilon_{N,0}\), \(\nu=3/\delta-1\),
\(\theta_W=(5-2\delta)/\delta\), \(\kappa_I=\gamma_c=\omega\chi\), \(\kappa_T=2\gamma_c\),
\(e_*=e^{4/5}\) and \(\mathcal H_{\rm out}=c_0+B_dL_1/2+1\).
Use the relaxed slope interval \([1/4,4]\) and set
\begin{equation}\label{boot:data-budgets}
 \epsilon_M=\epsilon_W=C_Fv^2,\qquad \epsilon_I=C_F\varepsilon v .
\end{equation}
A single \(C_F\) suffices in Proposition~\ref{forcing:bounds}, since
\(vL_h^\nu\lesssim m_0^\delta/l_0\lesssim\varepsilon\)
by \(\delta\nu=\omega\), and \(S\varepsilon^2\lesssim\varepsilon\)
by the upper height and period. Fix \(C_F\) before the initial height.
For the model \(Sv=m^\omega\) and \(v^2 L_h^{\theta_W}=O(\varepsilon^2m)\).
Since \(d_0=0\) for the model,
\eqref{sim:edge}--\eqref{sim:small-data} with \((\kappa_T,\theta_W)\) give
\(a_W<1,\ \epsilon_M<\kappa_T/2,\ \mathcal D<d_*\) uniformly for
\(\varepsilon\le1\) at small stage. Choose the initial height below the threshold of
Section~\ref{boot:order} with a strict margin, so every nearby datum satisfies
\begin{equation}\label{boot:data-stage}
 m_0<\bar m.
\end{equation}

Finally \(H^s\hookrightarrow C^{11}\), so the normalized label map \(s/S\),
its inverse and the label profile vary continuously through eleven derivatives.
Strict convexity near the minimum, monotonicity with nonzero derivative
elsewhere on the model neck, the transversal crossings and the exterior
height gap persist. The minimum and curvature scale vary continuously.
Each perturbed endpoint has height \(c_0\), so
\(L_h=L_b=\Lambda_h=\bar\Lambda=Z(c_0/m_0)\) there as well.
The integral in
\eqref{boot:chart-quotient} gives continuous inverse derivatives through
order four on the moving neck. The slope defect defining \(d_0\) extends
uniformly by zero at the origin since \(\mathcal S_0'(0)=1\),
\(\mathcal S_0''\) is locally bounded and \(\vartheta<1\).
Shrinking the neighborhood preserves all strict bounds, including
\(c_\lambda\varepsilon<m_0^\delta/l_0<C_\lambda\varepsilon\),
\(\overline{\mathcal Z}\subset\{|s-s_0|<S/8\}\), \(2/3<\mathcal S'_0<3/2\),
\(\langle\Lambda\rangle^{j-1}|\mathcal S_0^{(j)}|<1/2\) for \(2\le j\le4\),
and \(\|X_0^{(j)}\|_{\infty,[-1,1]}<
\|f^{(j)}\|_{\infty,[-1,1]}+1/2\) for \(j=3,4\).
\end{proof}

\subsection{From four derivatives to the Stokes closure}\label{boot:windows}

\begin{lemma}\label{boot:envelope}
For \(w=C_\sigma\varepsilon\min(1,H)^\omega\) one has
\begin{align}
 |a_j|&\le w^j\quad(1\le j\le4),\label{boot:eone}\\
 |\Delta(w^{-1})|&\le\omega d,\label{boot:etwo}\\
 |\Delta a_4|&\le C_4 w(s_1)^\kappa d^{\alpha_*}\quad(d\le2).\label{boot:efour}
\end{align}
On the neck \(w\lesssim\varepsilon_N X^\omega\asymp\varepsilon H^\omega\).
The constants are uniform in \(\bar m,\varepsilon\).
\end{lemma}
\begin{proof}
Integrating \(\partial_\sigma\log(m^{\delta_0}/l)=-(\delta_0-1)p+M_1\)
costs at most \(3(\delta_0-1)/20+1/2\), so \eqref{asm:initialscales} gives
\(m^{\delta_0}/l\asymp\varepsilon\). Since
\(|\mathcal S(\Lambda)|\asymp|\Lambda|\), \eqref{boot:data-f} gives
\(X^{\delta_0}\asymp\langle\zeta\rangle\), hence
\(H^3/(l\langle\zeta\rangle)\asymp\varepsilon_N X^\omega\asymp\varepsilon H^\omega\).
Inserting the relaxed shape bounds \eqref{sup:shape} in
\begin{equation}\label{boot:label-jets}
 a_j=\varepsilon_N^j X^{j-1}(X^2\partial_\zeta)^jX
\end{equation}
gives \(|a_j|\lesssim (H^3/(l\langle\zeta\rangle))^j\) through order four.
Globally \(H\le\mathcal H_{\rm out}\) by \eqref{boot:data-jets}, \(6H_t\le1+\eta_0\)
and \(t\le1.04\tau_m(0)\). Off the neck \(H\ge b\), so the relaxed
global bounds complete \eqref{boot:eone} on choosing \(C_\sigma\).
The inequality \(|\mathcal D\log w|\le\omega|a_1|\le\omega w\) gives
\eqref{boot:etwo} and, for \(20\omega C_\sigma\varepsilon\le\mu_C\),
\begin{equation}\label{boot:weighted}
 e^{-\mu_C d(s,s_0)/4}w(s)^x\le w(s_0)^x\qquad(0<x\le5).
\end{equation}
For \(d\le2\), \(|\mathcal D\log H|=|a_1|\) gives \(H\asymp H(s_1)\)
along the arc and \(\Delta s\lesssim H(s_1)^3d\).
Thus \eqref{hier:natural} yields \eqref{boot:efour}
since \(q+3\alpha_*=\omega\kappa\).
\end{proof}

\begin{lemma}[Bounds on a time slice]\label{boot:frame-slice}
Suppose \(0<\mathcal T/h<3/2,\ |a_1|\le w,\ |a_j|\le Cw^j\) through order
four and \eqref{boot:efour} holds for \(d\le1\), with
\(w=C_\sigma\varepsilon\min(1,h)^\omega\).
Put \(w_\rho=C_\sigma\varepsilon\min(1,\rho)^\omega\).
If \(3/4\le h(Z)/\rho\le5/4\), \(M\ge2\), \((M+3)w_\rho\le1/8\),
then (D1), (D2), (D4) hold for \(b(x)=h(Z+\rho x)/\rho\) on
\(|x|\le M\) with \(\epsilon_D=C_D'w_\rho\) and uniform
\(C_D'\ge3,K_E\) for sufficiently small \(\varepsilon\).
\end{lemma}
\begin{proof}
Until \(b\) exits \([1/2,2]\), \(|b'|\le2^\omega w_\rho\).
Since \(2^\omega/8<1/4\), the band holds through \(M+3\) in both
directions. Now \(b^{(j)}=b^{1-j}a_j\). For \(|\Delta x|\le1\)
the natural arc has length at most \(2|\Delta x|\).
Splitting once if needed, differencing \(b^{-3}a_4\) costs
\(C(w_\rho^\kappa|\Delta x|^{\alpha_*}+w_\rho^5|\Delta x|)\),
giving (D2). Globally \(s_{2,4}\lesssim w\) and the slope and
scaled curvature are small. Equation~\eqref{boot:weighted}, valid
here by \(|a_1|\le w\), gives \(\mathcal E_M\lesssim w_\rho^2\)
at tile centres within \(M+2.01\). The rescaled energy
\eqref{el:window-energy} is therefore
\(O(M^3w_\rho^2+(M+3)\mu_C^{-1}w_\rho^4)\), giving (D4).
\end{proof}

\begin{lemma}\label{boot:closure-recovery}
Under the bootstrap bounds, \eqref{boot:t-range} and \(H\ge b+5t/48\)
off \(\mathcal Z\), put \(L_j=H^{3j}\partial_s^j\), \(D=H^3\partial_s\),
\(r=R/H\). The thresholds of Section~\ref{boot:order} give
\begin{align}
 s_{\kappa,10}&\le C_5w,\label{asm:graded}\\
 |e|&\le C_{R0}(1+\sup|\mathcal T/H|)w^2\le .0025,\label{boot:point}\\
 |L_j r|+|D^j r|&\le\Psi_R w^{\min(4+j,\kappa)},\label{boot:r}\\
 |L_j e|+|D^j e|&\le C w^{\min(2+j,\kappa)}
 \qquad (0\le j\le4).\label{sup:forcing-env}
\end{align}
The fourth-order remainder bound also holds for the local natural
\(\alpha_*\)-H\"older seminorm after scaling by the central \(H^{12}\).
\end{lemma}
\begin{proof}
In \eqref{red:window}, put \(\rho=h(z_0,t_0)\), \(u=C_D'w_\rho\),
\(M=2M_2\log(1/u)\). The scalar law and relaxed \(|e|\le\eta_0\) give \(|H_t|<1/4\), so on
the previous \(\min(t_0,\rho)\) units of time the central radius
lies in \([3\rho/4,5\rho/4]\) and \(\mathcal T/\rho<2\).
As \(u\log(1/u)\to0\), Lemma~\ref{boot:frame-slice} gives the
window hypotheses simultaneously at every centre, with scale ratios
in \([2^{-\omega},2^\omega]\). On an initial face \eqref{boot:data-jets} gives
\(|b^{(j)}|=b^{1-j}|a_j(h_0)|\le B_Du^\kappa\) for \(5\le j\le11\).
Proposition~\ref{hier:lwp} and \(H^s\hookrightarrow C^{11}\subset
c^{10,\alpha_*}\) give time continuity in the latter space, also after
translation by smooth approximation. Theorem~\ref{win:statement}
gives \eqref{asm:graded} at positive times, and \eqref{boot:data-jets} gives it
at zero. Thus \(|a_j|\le C_Dw^\kappa,\ C_D=C_5^\kappa\)
for \(5\le j\le10\).

In Proposition~\ref{red:local-closure} take \(\nu=\kappa,\mu=\mu_C,\alpha_5=\alpha_*\).
Equation~\eqref{boot:weighted} controls the screened terms and \(w\le
2^\omega w_\rho\) on the local window. The weight-five comparison gives
the stated natural derivatives of the remainder. Each \(D\) raises
weight by one in the explicit \(E_2^*/H\) of \eqref{red:closure2},
whose weight is two. A monomial of weight \(k\) costs
\(O(w^{\min(k,\kappa)})\) by \eqref{asm:graded}. Adding the remainder
proves the natural bounds on \(e\), including \eqref{boot:point} by
\(C_{R0}C_\sigma^2\varepsilon^2\le10^{-3}\). Since
\(L_{j+1}=(D-3ja_1)L_j\), the coefficient of \(D^i\) in \(L_j\)
has weight \(j-i\), giving the ordinary label bounds.
Differencing this expansion gives the local modulus using
the next derivative for \(i<4\) and the proposition's modulus for \(i=4\),
where \(d\asymp|\Delta z|/\rho\) on the half window. Freezing \(H^{12}\) at the centre costs a ratio with natural derivative \(O(w)\).
\end{proof}

\subsection{Continuity at the bootstrap endpoints}

\begin{lemma}\label{boot:tc}
The level-seven positive evolution of Proposition~\ref{hier:lwp} has
\(\mathcal T\in C_t\), \(\widehat E,\widehat R\in C_tC_s^8\) and
\(H\in C_tC_s^{10}\cap C_t^1C_s^8\), including time zero.
A unique nondegenerate minimum persists locally with \(s_c,m,l\in C^1\).
If it lies inside the closed neck and \(H_s\ne0\) elsewhere there,
the signed chart and inverse vary continuously in \(C^4\).
The scalars \(E_c,p,M_0,M_1\) and the bootstrap suprema are continuous.
\end{lemma}
\begin{proof}
On the fixed cylinder Lemma~\ref{evo:augmented} gives continuous
velocity and pressure in \(C^{9+\alpha}\times C^{8+\alpha}\).
Disc averaging gives \(\bar v\in C_t C^{9+\alpha}\), and
\eqref{red:tension} gives continuous axial tension, and
\eqref{red:error} and \eqref{red:closure2} give \(E,R\in C_t C^8\).
The positive inverse lift has \(z_s=h^{-2}\circ z\), \(z_t=\bar v\circ z\),
hence \(z\in C_tC_s^{11}\cap C_t^1C_s^9\) by differentiation.
Composition and \(6H_t=1-(\mathcal T-\widehat E)/H\) give the claimed orders.
Convexity near the minimum, the height gap away from it and the
implicit function theorem for \(H_s=0\) give persistence and \(C^1\) dependence,
one-sided at zero.

For \(P=(X-1)(X+c)^c\), Taylor integration gives
\begin{equation}\label{boot:chart-quotient}
 \Lambda=\zeta\sqrt{\int_0^1(1-v)P''(v\zeta)\,dv}.
\end{equation}
The integral equals one at zero. Positive slope then gives the
\(C^4\) inverse by differentiation, up to both edges.
The divided difference in Proposition~\ref{forcing:bounds} gives
continuous modulation jets. Parametrize each moving interval linearly.
The quotient in \eqref{hier:natural} extends continuously by zero
on the fixed diagonal since \(H>0\), \(a_4\) is locally uniformly
Lipschitz, and \(\alpha_*<1\). Compactness gives continuity of the maxima.
\end{proof}

\begin{lemma}\label{boot:tc-limit}
The chart and its slope bounds extend to a time \(t_b\) of positive
evolution if \(s_c\to s_b\), \(l\to l_b>0\), \(a\le\mathcal S'\le A\) with
\(a>0\), and \(H\ge m+g\) off the neck interior for some \(g>0\).
\end{lemma}
\begin{proof}
Continuity and the gap put the limiting minimum \(s_b\) in the interior.
For each neck label the signed square root converges, including at
\(s_b\) since \(|\Lambda|\le |s-s_c|/(al)\).
Passing \((s'-s)/(Al)\le\Lambda(s')-\Lambda(s)\le(s'-s)/(al)\)
to the limit for \(s<s'\) gives strict monotonicity and both slope
bounds wherever the chart is differentiable. Thus \(H=m f(\Lambda)\)
has a unique minimum, with curvature \(m(t_b)f''(0)/l_b^2>0\) by
normalization. Formula \eqref{boot:chart-quotient} gives differentiability
also there.
\end{proof}

\subsection{Choice of constants}\label{boot:order}

Fix the model constants \(B_d,c_0,c_\lambda,C_\lambda,K_{\rm init}\).
Appendix~\ref{sup:section} fixes \(x_*,\Lambda_c,V\) in that order from
the profile and the initial bounds. With the relaxed targets,
\eqref{sup:shape} and \eqref{boot:label-jets} give
\(|a_j|\le B_{\rm n}\varepsilon^j\) on the neck independently of
the global target. Take \(B\ge\max(B_{\rm n},B_d+1,1)\).
The pointwise coefficients used in Lemma~\ref{far:lemma} depend only
on these shape bounds, \(B_d,c_0\) and the upper height.
They fix the pair target \(\mathcal K\) before the moving windows
determine \(C_\sigma,C_D',C_5\), the closure constants and \(C_F\).
Choose the logarithmic radius in Section~\ref{famp:frame} for its
exponential tails, and the separation \(M\) by \eqref{far:lowerneck}.

Take \(\bar m\le\chi_m c_0/4\) with
\(P_{\rm out}\bar m\le c_0(\chi-\eta_0)\) in \eqref{far:outer-threshold};
this is where the exterior estimate uses the higher-order constants.
Proposition~\ref{boot:data-open} now chooses the model height.
Finally take \(\varepsilon\) small enough for
\(20\omega C_\sigma\varepsilon\le\mu_C\),
\(C_{R0}C_\sigma^2\varepsilon^2\le\min(10^{-3},\eta_p/32)\)
and the traction and window thresholds.
Here \(\varepsilon_N\lesssim\varepsilon\) and
\(u=C_D'w\le u_*=C_D'C_\sigma\varepsilon\).
By \eqref{boot:epsilon-decay} the signed forcing has arbitrarily
small time integral. At fixed \(M\) the local comparison errors in
Section~\ref{far:section} tend uniformly to zero as \(u_*\downarrow0\).

%% file: proof-exterior.tex
\section{Exterior estimates}\label{ext:outer}

We use physical time with \(\gamma=\eta=1\).
Set \(G=H^{-3}H_t\). Differentiating \(z_s=H^{-2}\) gives
\((z_t)_s=-2G\), so \(\int_{\mathbb T_S}G\,ds=0\). The axial
normalization gives
\(\int_{\mathbb T_S}z_t\,ds=\int_0^L h^2\bar v\,dz
=\pi^{-1}\int_{\Omega_h}u_z\,dx=0\).
Integration by parts over \([s_0,s_0+S]\) gives
\begin{equation}\label{ext:label-velocity}
 z_t(s_0,t)=\int_{\mathbb T_S}K_{s_0}(s)G(s,t)\,ds,\qquad
 K_{s_0}(s)=1-2(s-s_0)/S\quad(s_0\le s<s_0+S),
\end{equation}
where \(K_{s_0}\) is extended periodically.

\begin{proposition}\label{ext:eulerian-limit}
Suppose a positive solution in volume labels on \([0,T_*)\), \(T_*<\infty\),
has \(|H_t|+H\le C\) near \(T_*\). Assume that for all such times,
for some fixed label \(s_*\), \(p>2\), and \(c>0\),
\[
 H(s,t)\ge c\,\operatorname{dist}_{\mathbb T_S}(s,s_*)^{1/p}.
\]
If \(a_j\), \(1\le j\le5\), are uniformly bounded on compact label arcs
off \(s_*\) near \(T_*\), the lifts \(z(t)\) converge uniformly to a
strictly increasing lift \(z_\infty\). The profiles converge in
\(C^4_{\rm loc}\) to a positive \(C^{4,\alpha}_{\rm loc}\) limit off
\(z_*=z_\infty(s_*)\) for every \(0<\alpha<1\), and \(\bar v\) is
bounded on compact subsets there.
\end{proposition}
\begin{proof}
Write \(x\in[-S/2,S/2)\) for the signed distance from \(s_*\).
The bound on \(H_t\) gives uniform convergence to \(H_\infty\), positive
off \(s_*\). Since \(2/p<1\), dominated convergence with majorant
\(c^{-2}|x|^{-2/p}\) gives \(z_s=H^{-2}\to H_\infty^{-2}\) in \(L^1\).
The mean of the lift over a fixed period is constant by axial
normalization. Thus its primitives converge uniformly, and
\(z_s\ge C^{-2}\) gives a strictly increasing limit with period shift
\(L\) and uniformly convergent inverses.

Each compact Eulerian arc off \(z_*\) therefore pulls back, for all
late times, into a compact label set off \(s_*\). There the radius
has a positive lower bound. Hence \(h=H\circ z^{-1}\) converges
uniformly and \(\partial_z^jh=h^{1-j}a_j\) is bounded through order
five. Compactness on slightly larger arcs gives convergence in
\(C^4\) with locally Lipschitz fourth derivative of the limit.

For a label \(s_0\) in such a compact set, subtract
\(K_{s_0}(s_*)\) in \eqref{ext:label-velocity}, since \(\int G=0\).
Near \(s_*\) the kernel difference is \(-2x/S\), uniformly for
these labels, and \(|G|\le C'|x|^{-3/p}\). The product is integrable
because \(1-3/p>-1\). Elsewhere it is bounded. This bounds
\(z_t=\bar v\circ z\) and proves the velocity assertion.
\end{proof}

\subsection{Smoothing away from the pinch point}\label{ext:smooth-limit}

On each compact Eulerian arc \(I_0\) off \(z_*\), Proposition~\ref{ext:eulerian-limit}
bounds \(h,h^{-1},\bar v\) near \(T_*\). By \eqref{asm:graded},
\(\partial_z^ih=h^{1-i}a_i\) is bounded there through order ten.
We prove a local gain of one derivative which can be iterated at this
same slenderness.

\paragraph{Local bounds for the Stokes field.}
At \(z_0\in I_0\) put \(\rho=h(z_0,t)\). By \eqref{boot:eone},
\(s_{2,4}\le w\le C_\sigma\varepsilon\le\mu_C/4\), which bounds
the slope and scaled curvature. On \(|z-z_0|\le2\rho\) we have
\(|h/\rho-1|\le1/100\) by the slope bound. With \(M=2,\mu=\mu_C\)
and \(0<\mathcal T/h<3/2\), both amplitudes in \eqref{el:window-energy}
are bounded. The constant strain there has size \(O(\rho^{-1})\),
and the volume is at most \(16\pi\rho^3\). Hence
\(\int_{|z-z_0|<2\rho}|\nabla u|^2\le C\rho\), integrating over the tube.
Rescale the slab \(|z-z_0|<\rho\) to unit radius. Its graph satisfies
the hypotheses of \eqref{el:pressure}, and its traction is bounded
since \(\rho|\kappa_h|\lesssim1+|a_2|\). This bounds \(p\) in
\(L^2\) on the slab, uniformly since \(c\le\rho\le C\).
A finite cover by intervals of radius \(\min(c/2,L/4)\) gives these
bounds over \(I_0\). Disk Poincar\'e with sectional mean
\((0,0,\bar v)\) also bounds \(u\) in \(L^2\) there.

\paragraph{Localization of the graph equation.}
Fix \(0<\alpha<1\) and put \(X_i=c^{2+i,\alpha}(\mathbb T_L)\)
for \(i=0,1\). Suppose that \(h\) is uniformly bounded in
\(C^{j+2+\alpha}(I_a)\) for \(t\ge t_a\), \(I_a\subset I_0\),
\(j\ge3\). On a smaller arc extend it to the positive periodic
profile \(f=c+\chi(h-c)\), with \(0\le\chi\le1\) smooth, supported
in the interior of \(I_a\), equal to one on a neighborhood of the
desired output arc \(I_b\Subset I_a\). All such \(f(t)\) and their
translates lie in the compact \(X_1\)-closure of profiles with these
common \(C^{j+2+\alpha}\) and lower radius bounds. The analytic
Stokes inverse of Section~\ref{evo:traction} thus bounds \(u[f],p[f]\)
in \(L^2\). The estimates of Lemma~\ref{evo:cmr} for \(DG(f)\) on
intervals of length at most one have a common constant \(C_0\).
A small perturbation in \(\mathcal L(X_1,X_0)\) is absorbed in that
estimate, and finitely many neighborhoods cover the compact set.

Near each meridian point the surface is the graph
\(x_1=(h(z)^2-x_2^2)^{1/2}\) on balls of uniform radius within
the buffer, since \(h\ge c\). Lemma~\ref{an:stokes} at order \(j-1\)
bounds \(G(h)=u_1-h_z u_3\) in \(C^{j+1+\alpha}\) on
\(\operatorname{supp}\chi\), using the \(L^2\) bounds above and
capillary traction in \(C^{j+\alpha}\). Thus \(f_t\) is bounded in
\(X_1\). Where \(f=h\), the difference of their Stokes fields has
zero traction. The same lemma at order \(j\) gives the values on the meridian
\(W=(u[h]-u[f])(h(z),0,z)\) a uniform \(C^{j+2+\alpha}\) bound
on a neighborhood of \(I_b\). There
\[
 h_t=G(f)+W_1-W_3 h_z .
\]

\paragraph{Differentiation by a local shift.}
For a smooth cutoff \(\psi\) set \(Z_a(z)=z+a\psi(z)\).
The map \(\mathcal F(a,v)=G(v\circ Z_a^{-1})\circ Z_a\)
is analytic from a neighborhood of each \((0,f)\) in
\(\mathbb R\times X_1\) into \(X_0\). Indeed, pull back the Stokes
problem by \((y,z)\mapsto(v(z)y,Z_a(z))\). Its physical derivatives are
\(v^{-1}\nabla_y\) and \((Z_a')^{-1}(\partial_z-(v'/v)y\cdot\nabla_y)\).
The surface slope is \(v'/Z_a'\), the axial volume weight is
\(v^2 Z_a'\), and the values on the meridian are evaluated at \(y=e_1\).
These formulas give analytic coefficients, curvature and output
in the spaces of Section~\ref{evo:traction}, with \(v>0\),
\(Z_a'>0\). The inverse at \(a=0\) persists by its Neumann series.
Its derivatives to each fixed order are uniformly bounded near
the compact family above for translates of one fixed cutoff
(the translation parameter also ranges over a compact circle).

For smooth \(f\), differentiate
\(\mathcal F(a,f\circ Z_a)=G(f)\circ Z_a\) \(j\) times at zero.
In the term with \(j\) derivatives on one argument we obtain
\[
 \psi^j\partial_z^j G(f)=DG(f)y+R,\qquad
 y=\psi^j\partial_z^j f,\qquad \|R\|_{X_0}\le C_\psi .
\]
Every other argument is \(\psi^i\partial_z^i f\), \(i\le j-1\),
bounded in \(X_1\) by the induction hypothesis. This also covers
terms differentiated explicitly in \(a\).

\paragraph{Removing the drift.}
For \(z_c\in I_b\) take a translate \(\psi\) supported in
\(|z-z_c|<\ell/2\), equal to one in \(|z-z_c|<\ell/4\).
Set \(d_0(t)=W_3(z_c,t)\), and extend \(W_3-d_0\) from
\(\operatorname{supp}\psi\) by a smooth cutoff supported in
\(|z-z_c|<\ell\), calling the result \(F\). Then
\(\|F\|_\infty\le C\ell\) and \(\|F\|_{X_0}\le C_\ell\).
Differentiating the local graph equation gives on the whole circle
\[
 y_t=DG(f)y-(d_0+F)y_z+g,\qquad
 \|g\|_{X_0}+\|y\|_{X_0}\le C_\ell .
\]
Indeed the differentiated transport products outside the leading
term contain at most \(j\) derivatives of \(h\) and \(W_3\).
The cutoff derivative, \(\psi^j\partial_z^j W_1\), and \(R\)
have the same bound.

On \(J=[t-d,t]\) denote translation by \(-\int_s^t d_0(v)\,dv\)
at time \(s\) by a tilde. It cancels \(d_0\partial_z\).
Since \(G\) commutes with translations and \(f_t,f_z,d_0\) are
bounded in \(X_1,X_1,\mathbb R\), respectively,
\(\|DG(\tilde f)-DG(f(t))\|_{X_1\to X_0}\le Cd\) for small \(d\),
by analyticity on the compact family. Multiply \(\tilde y\) by
a time cutoff zero at \(t-d\), one at \(t\), with derivative at
most \(2/d\), to obtain \(Y\). By \eqref{evo:prod} and interpolation,
\[
 \|\tilde F Y_z\|_{X_0}
 \le(C\ell+\nu C_\ell)\|Y\|_{X_1}+C_{\ell,\nu}\|Y\|_{X_0}
 \quad(\nu>0),
\]
using \(\|Y\|_{C^3}\le\nu\|Y\|_{X_1}+C_\nu\|Y\|_{X_0}\).
Apply Lemma~\ref{evo:cmr} with \(DG(f(t))\) and zero initial value.
Choose \(\ell,\nu,d\) successively so that
\(C_0(C\ell+\nu C_\ell+Cd)<1/2\). Absorption bounds
\(\|Y\|_{C(J;X_1)}\) uniformly in \(t,z_c\), since the forcing
and cutoff derivative cost at most \(C_\ell(1+2/d)\).
At \(t\) this bounds \(\partial_z^jh\) in \(X_1\) locally where
\(\psi=1\). Finitely many such intervals give \(C^{j+3+\alpha}(I_b)\)
after any prescribed delay by decreasing \(d\).
Start at \(j=3\) and iterate on nested arcs with positive delays.
On each compact exterior arc, compactness in \(C^k\) now follows
from the \(C^{k+1}\) bound, and uniform convergence identifies the
limit for every \(k\).